\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Realization and global rigidity of CAT(-1) Cauchy surfaces in anti-de Sitter (2+1)-spacetimes with massive particles},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremtwo}{Theorem 2}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}
\newtheorem*{definition*}{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\AdS}{\mathrm{AdS}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\sltwo}{\mathfrak{sl}_2(\R)}
\newcommand{\Mtwo}{M_2(\R)}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}
\newcommand{\GH}{\mathrm{GH}}
\newcommand{\CC}{\mathrm{CC}}
\newcommand{\QD}{\mathrm{QD}}
\newcommand{\Haus}{\mathcal{H}}
\newcommand{\Leb}{\mathcal{L}}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\Euc}{\mathrm{Euc}}
\newcommand{\Mink}{\mathrm{Mink}}
\newcommand{\Riem}{\mathrm{Riem}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ct}{\mathrm{ct}}
\newcommand{\sys}{\mathrm{sys}}
\newcommand{\len}{\mathrm{len}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\axis}{\mathrm{axis}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\jump}{\mathrm{jump}}
\newcommand{\Cantor}{\mathrm{Cantor}}
\newcommand{\spdom}{\mathrm{sp}}
\newcommand{\amb}{\mathrm{amb}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\adm}{\mathrm{adm}}
\newcommand{\harm}{\mathrm{harm}}
\newcommand{\refm}{\mathrm{ref}}
\newcommand{\Fermi}{\mathrm{Fermi}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\III}{\mathrm{III}}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\SignedArea}{SignedArea}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Verts}{Vert}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\avg}{avg}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\arccosh}{arccosh}
\DeclareMathOperator{\arcsinh}{arcsinh}
\DeclareMathOperator{\arctanh}{arctanh}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Ad}{Ad}

\title[CAT(-1) Cauchy surfaces in AdS (2+1)-spacetimes with particles]{Realization and global rigidity of $\CAT(-1)$ Cauchy surfaces in anti-de Sitter $(2+1)$-spacetimes with massive particles}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
We consider convex globally hyperbolic maximal compact anti-de Sitter spacetimes of dimension $2+1$ that contain finitely many massive particles, that is, cone singularities of angle less than $\pi$ along timelike lines. Such a spacetime is determined by a pair of hyperbolic cone-metrics, its left and right metrics. On the Cauchy surface we prescribe a length metric of bounded integral curvature that is locally $\CAT(-1)$ away from the particles and has cone angles at least those of the particles. All metrics and spacetimes are marked. We prove that, for each left metric, exactly one right metric gives a spacetime containing a future-convex Cauchy surface with the prescribed metric, and that this surface is unique. The right metric depends on the left one through a homeomorphism of Teichm\"uller space. Any two prescribed metrics are also realized in a common spacetime, one by a future-convex and the other by a past-convex Cauchy surface.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Main results}\label{sec:intro-main}
Let $S$ be a closed oriented smooth surface of genus $g\ge 0$, and let $P=\{p_1,\dots,p_n\}\subset S$ be a set of $n\ge 1$ marked points. We fix cone angles $\theta=(\theta_1,\dots,\theta_n)\in(0,\pi)^n$ for the particles and assume the hyperbolic Gauss--Bonnet condition
\[
2\pi(2g-2)+\sum_{j=1}^n (2\pi-\theta_j)=-2\pi\chi(S,\theta)>0,
\qquad
\chi(S,\theta):=2-2g-\sum_{j=1}^n\Bigl(1-\frac{\theta_j}{2\pi}\Bigr)<0.
\]
This covers $g=0, n\ge 3$ (with $\theta_1+\theta_2+\theta_3<2\pi$ when $(g,n)=(0,3)$), $g=1, n\ge 1$, and $g\ge 2, n\ge 1$. These data are fixed in the whole paper, except that Section~\ref{sec:bv} and parts of Section~\ref{sec:local} also allow angles in $[\pi,2\pi)$.

Markings, marked isometries and isotopies are always understood relative to $P$, that is, they fix every $p_j$. The same convention applies to convergence: when metrics on $S$ converge after pullback by homeomorphisms, these homeomorphisms are isotopic to $\id_S$ relative to $P$. Only the groups $\Isom^+$ and $\Mod^+$ in Theorem~\ref{thm:main1}(3) contain maps that permute the points of $P$.

Write $S^\circ:=S\setminus P$ and $\Gamma:=\pi_1(S^\circ,x_0)$, which is a free group of rank $2g+n-1$. Let $\Teich_{S,n,\theta}$ denote the Teichm\"uller space of marked hyperbolic cone-metrics on $(S,P)$ with cone angle $\theta_j$ at $p_j$, modulo orientation-preserving homeomorphisms fixing $P$ pointwise and isotopic to $\id_S$ relative to $P$. It is a cell of real dimension $6g-6+2n$, which is a point when $(g,n)=(0,3)$.

Let $\GH_{S,n,\theta}$ denote the space of marked convex globally hyperbolic maximal compact (GHMC) anti-de Sitter $(2+1)$-spacetimes homeomorphic to $S\times\R$ with massive timelike particles $L_j=\{p_j\}\times\R$ of cone angle $\theta_j$~\cite[Defs.~1.3 and~2.5]{BS09}. Bonsante and Schlenker~\cite[Thm.~1.4]{BS09} extended the parameterization of Mess to this setting. Every $M\in\GH_{S,n,\theta}$ is determined, up to marked isometry fixing $\Sing(M):=\bigcup_{j=1}^n L_j$, by its left and right metrics $(h_L,h_R)\in\Teich_{S,n,\theta}\times\Teich_{S,n,\theta}$, and every pair occurs. We write $M=M(h_L,h_R)$ and abbreviate $\Sing:=\Sing(M)$.

\begin{definition*}
Let $\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$ be the space of intrinsic length metrics $d$ on $S$ inducing the surface topology such that:
\begin{enumerate}[label=(\arabic*)]
\item $(S,d)$ is an Alexandrov surface of bounded integral curvature~\cite{AZ67};
\item $(S\setminus P,d)$ is locally $\CAT(-1)$;
\item at every $p_j\in P$, the intrinsic cone angle
\[
\alpha_j(d):=\lim_{r\to 0^+}\frac{\len_d(\partial B_r^d(p_j))}{\sinh r}
\]
exists as a finite number satisfying $\alpha_j(d)\in[\theta_j,\infty)$.
\end{enumerate}
\end{definition*}

By Gauss--Bonnet for surfaces of bounded integral curvature~\cite{AZ67}, every $d\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$ satisfies $\sum_{j=1}^n(\alpha_j(d)-\theta_j)<-2\pi\chi(S,\theta)=\Area(h_L)$, since $\Area_d(S)>0$ and the curvature measure on $S\setminus P$ is at most $-dA_d$. The space $\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$ contains all smooth metrics of variable curvature $K\le -1$ on $S\setminus P$ with cone angles $\theta_j$ at $P$. It also contains the hyperbolic cone-metrics with angles $\alpha_j\ge\theta_j$ at $P$ and $\beta_k>2\pi$ at a finite set $V\subset S\setminus P$, and all $\CAT(-1)$ cone-metrics with angles $\alpha_j\ge\theta_j$ at $P$.

\begin{definition*}
A \emph{future-convex spacelike Cauchy surface} $\Sigma\subset M\in\GH_{S,n,\theta}$ is the past boundary $\Sigma=\partial_- K^+$ of a closed locally future-convex subset $K^+\subset M$ intersecting every inextendible causal curve (including curves following segments of $L_j$~\cite[\S2]{BS09}) in a single closed ray $[t_0,\infty)$, such that $\Sigma$ admits a strictly spacelike supporting plane at every point $x\in\Sigma$, with compact subdifferential $G(p_j)\subset\Hy^2$ in the local model $\AdS^3_{\theta_j}$ at each particle intersection $x\in\Sigma\cap L_j$.
\end{definition*}

By Theorem~\ref{thm:strict-sp}, the condition that the supporting planes are strictly spacelike holds automatically for every closed achronal locally future-convex Cauchy surface in $M$. By Propositions~\ref{prop:gb-particle} and~\ref{prop:bic-perim}, $\Sigma$ is orthogonal to $L_j$ in the sense of~\cite[\S2]{BS09} and~\cite[Def.~2.3]{CS20} if and only if $\alpha_j(d_\Sigma)=\theta_j$. Past-convex spacelike Cauchy surfaces are defined symmetrically. A marked realization of $d$ is an orientation-preserving isometry $(S,P,d)\to(\Sigma,P_\Sigma,d_\Sigma)$ that fixes $P$ pointwise and lies in the isotopy class of the Cauchy-surface marking of $M$.

The results hold for all length metrics in $\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$, with no lower curvature bound, for Cauchy surfaces in any position relative to the particles, and for all angles $\theta$ as above, whether or not the holonomy of $M$ is discrete.

We now describe earlier results, beginning with the non-singular case ($n=0$, $g\ge 2$). Mess~\cite{Mes07} parameterized GHMC $\AdS^3$ spacetimes by $\Teich(S_g)\times\Teich(S_g)$. For Fuchsian spacetimes ($h_L=h_R$), Fillastre~\cite{Fil11} realized polyhedral metrics, and Labeni~\cite{Lab22} proved existence for all $\CAT(-1)$ metrics; uniqueness is proved in~\cite[Theorem~3]{TomL}. For smooth metrics with $K<-1$ in general spacetimes, Tamburelli~\cite{Tam18} proved existence both with prescribed left holonomy and for pairs of metrics. Uniqueness is due to Chen and Schlenker~\cite{CS25} when the left holonomy is prescribed, and to Prosanov, Schlenker, and Smith~\cite{PSS26} for pairs. Diallo~\cite{Dia13} proved paired existence for the boundary of the convex core ($K\equiv -1$), and Prosanov~\cite{Pro25} proved existence and local rigidity results for polyhedral surfaces. For all $\CAT(-1)$ metrics, existence and uniqueness with prescribed left holonomy, uniqueness for polyhedral metrics, and paired existence were proved in~\cite{Tom26}. The present paper extends those results to spacetimes with particles.

For massive particles of angles less than $\pi$, Bonsante and Schlenker~\cite{BS09} proved the Mess parameterization, the singular earthquake theorem, and the realization of hyperbolic cone-metrics on $\partial\CC(M)$ with prescribed left metric. Toulisse~\cite{Tou16} proved existence and uniqueness of maximal spacelike surfaces orthogonal to the particles. Chen and Tamburelli~\cite{CT19} proved existence and uniqueness of a foliation by surfaces of constant mean curvature orthogonal to the particles, and Chen and Schlenker~\cite{CS20} proved that the complement of the convex core has a unique foliation by surfaces of constant Gauss curvature $K<-1$ orthogonal to the particles. The landslide theorem~\cite[Lem.~5.6 and Thm.~5.8]{CS20} and polar duality~\cite[Thm.~1.2 and Prop.~2.7]{CS20} also cover the realization of constant-curvature metrics with prescribed left metric and of self-dual constant pairs $(K,-K/(1+K))$. For metrics of variable curvature $K<-1$, polyhedral metrics and general $\CAT(-1)$ metrics, realization and rigidity with particles remained open. Paired existence was open even for the hyperbolic boundary metrics of the convex core~\cite[\S3.3, Question~3.3]{BBD12}. In flat spacetimes with particles, existence and uniqueness for general metrics of non-positive curvature are proved in~\cite[Theorems~A and~B]{TomM}, both for one metric with prescribed linear holonomy and for pairs of metrics.

Our first theorem concerns one prescribed metric and a prescribed left metric.

\begin{theoremone}\headlabel{1}{thm:main1}
Let $S$ be a closed oriented surface of genus $g\ge 0$, let $P=\{p_1,\dots,p_n\}$ ($n\ge 1$), and let $\theta=(\theta_1,\dots,\theta_n)\in(0,\pi)^n$ satisfy $\chi(S,\theta)<0$. Fix any $h_L\in\Teich_{S,n,\theta}$ and any $d\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$.
\begin{enumerate}[label=(\arabic*)]
\item There exist a unique right metric $h_R\in\Teich_{S,n,\theta}$ and a unique future-convex spacelike Cauchy surface $\Sigma\subset M(h_L,h_R)$ marked isometric to $(S,d)$ relative to $P$. Moreover, $\Sigma$ meets $L_j$ orthogonally in the sense of~\cite[Def.~2.3]{CS20} if and only if $\alpha_j(d)=\theta_j$.
\item The realization map
\[
\Psi_d^+\colon\Teich_{S,n,\theta}\longrightarrow\Teich_{S,n,\theta},
\qquad h_L\longmapsto h_R,
\]
is a homeomorphism, and its inverse is the past-convex realization map
\[
\bigl(\Psi_d^+\bigr)^{-1}=\Psi_d^-=r^*\circ\Psi_{r^*d}^+\circ r^*,
\]
where $r\colon(S,P)\to(S,P)$ is any orientation-reversing involutive diffeomorphism that fixes every $p_j\in P$.
\item Let $\Mod^+(S,P;\theta)$ be the group of orientation-preserving mapping classes of $(S,P)$ preserving the cone-angle partition ($\theta_{f(j)}=\theta_j$ for all $j$), and set
\[
\Isom^+(S,P;\theta,d):=\bigl\{\psi\in\Isom^+(S,P,d):\theta_{\psi(j)}=\theta_j\text{ for all }j\bigr\}.
\]
For any unmarked hyperbolic cone-metric $h_L$ of angles $\theta$ and any unmarked metric $d\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$ equipped with its particle-angle assignment $p_j\mapsto\theta_j$, the groups $\Isom^+(S,P,h_L)$ and $\Isom^+(S,P;\theta,d)$ inject into $\Mod^+(S,P;\theta)$. Oriented unmarked realization pairs $(M,\Sigma)$ of $(h_L,d)$ preserving the assignment $p_j\mapsto\theta_j$, up to ambient $\Isom_0(\AdS^3)$-isometry, correspond bijectively to the double-coset space
\[
\Isom^+(S,P,h_L)\backslash\Mod^+(S,P;\theta)/\Isom^+(S,P;\theta,d).
\]
\end{enumerate}
\end{theoremone}

For polyhedral metrics we obtain a homeomorphism between spaces of surfaces and spaces of metrics.

\begin{corollary}\label{cor:poly}
Fix $h_L\in\Teich_{S,n,\theta}$, and let $V=\{v_1,\dots,v_m\}\subset S\setminus P$ be a finite set of size $m\ge 0$. Let $\mathcal{D}(S,P,>\theta;V)$ be the space of marked hyperbolic cone-metrics on $(S,P\cup V)$ with cone angles $\alpha_j>\theta_j$ at $p_j\in P$ and $\beta_k>2\pi$ at $v_k\in V$, modulo orientation-preserving homeomorphisms fixing $P\cup V$ pointwise and isotopic to $\id_S$ relative to $P\cup V$. Let $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$ be the space of marked strictly extreme future-convex bent surfaces $\Sigma(K)=\partial_- C^+(K)$ with left metric $h_L$ and marked vertex set $K$ indexed by $P\cup V$ (Section~\ref{sec:hull}).
\begin{enumerate}[label=(\arabic*)]
\item Both $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$ and $\mathcal{D}(S,P,>\theta;V)$ are topological manifolds without boundary of dimension $6g-6+3n+3m$, with $\mathcal{D}(S,P,>\theta;V)\cong\Teich(S,P\cup V)\times\Delta_{\theta,m}\cong\R^{6g-6+3n+3m}$ contractible, and the induced-metric map
\[
I_{h_L}\colon\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)\longrightarrow\mathcal{D}(S,P,>\theta;V)
\]
is a homeomorphism.
\item Every future-convex spacelike Cauchy surface $\Sigma\subset M(h_L,h_R)$ marked isometric to $d\in\mathcal{D}(S,P,>\theta;V)$ relative to $P$ is bent with vertex set $P\cup V$ and coincides with $I_{h_L}^{-1}(d)$.
\end{enumerate}
\end{corollary}

The next corollary prescribes the metric of the polar dual surface. In it, a pointed cone of $\Sigma^*$ on a particle corresponds to a horizontal hyperbolic cap of $\Sigma$.

\begin{corollary}\label{cor:dual}
Fix $h_L\in\Teich_{S,n,\theta}$ and $d^*\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$.
\begin{enumerate}[label=(\arabic*)]
\item There exist a unique right metric $h_R\in\Teich_{S,n,\theta}$ and a unique closed geodesically convex subset $K\subset J^-(\partial_+\CC(M))\subset M(h_L,h_R)$ containing $\CC(M)$ with future boundary $\partial_+ K=\partial_+\CC(M)$ (namely $K:=\{y\in J^-(\partial_+\CC(M)):d(y,\Sigma^*)\le\pi/2\}$) whose past-convex polar dual
\[
\Sigma^*=\Bigl\{x\in J^+(\partial_+\CC(M)):\sup_{y\in K\cap J^-(x)} d(y,x)=\frac{\pi}{2}\Bigr\}
\]
is a past-convex spacelike Cauchy surface in $M(h_L,h_R)$ marked isometric to $(S,d^*)$ relative to $P$.
\item The dual past boundary $\Sigma:=(\Sigma^*)^*:=\{\exp_x(\frac{\pi}{2}v):x\in\Sigma^*,\ v\in N^1_{-,x}(\Sigma^*)\}$ is a future-convex spacelike Cauchy surface strictly inside the open spacetime $M(h_L,h_R)$ (with $\Sigma\subset B^-(M):=I^-(\partial_-\CC(M))$ and with future dual $\{\exp_y(\frac{\pi}{2}n):y\in\Sigma,\ n\in N^1_{+,y}(\Sigma)\}=\Sigma^*$) if and only if $\Sigma^*\cap\CC(M)=\emptyset$, or equivalently $\Sigma^*$ contains no complete immersed ambient spacelike geodesic of $M\setminus\Sing$. Whenever $\Sigma\subset M(h_L,h_R)$:
\begin{itemize}
\item if $\alpha_j(d^*)=\theta_j$, then $\Sigma^*$ meets $L_j$ orthogonally at $L_j(t_j)$ and $\Sigma$ passes through $L_j(t_j-\pi/2)$; there $\Sigma$ is orthogonal to $L_j$, with cone angle $\theta_j$, if and only if $\Sigma^*$ contains no horizontal disk centered at $L_j(t_j)$;
\item if $\alpha_j(d^*)>\theta_j$, then $\Sigma$ meets $L_j$ orthogonally at $L_j(t_j-\pi/2)$ and contains a totally geodesic horizontal hyperbolic cap $F_j\subset H_{t_j-\pi/2}$ centered at $L_j(t_j-\pi/2)$ of cone angle $\theta_j$ and hyperbolic area
\[
\Area_{\Hy^2}(F_j)=\alpha_j(d^*)-\theta_j>0.
\]
\end{itemize}
In particular, $\Sigma\subset M(h_L,h_R)$ holds whenever:
\begin{itemize}
\item[(a)] every point of $S\setminus P$ has a neighborhood on which $d^*$ is locally $\CAT(K_0)$ for some $K_0<-1$ that may depend on the point (for instance, $d^*$ is smooth on $S\setminus P$ with $K^*<-1$);
\item[(b)] $\Sigma^*$ is strictly polyhedral ($d_{\mathrm{timelike}}(\Sigma^*,\partial_+\CC(M))>0$); or
\item[(c)] $h_R=h_L$ and $d^*$ is not a hyperbolic cone-metric of angles $\theta$.
\end{itemize}
Conversely, whenever $\Sigma^*\cap\CC(M)\ne\emptyset$, $(\Sigma^*)^*$ meets the past singularity $\partial_{\mathrm{past}}M$ and no future-convex Cauchy surface strictly inside $M(h_L,h_R)$ has dual metric $d^*$.
\end{enumerate}
\end{corollary}

Our second main theorem gives existence for pairs of metrics.

\begin{theoremtwo}\headlabel{2}{thm:main2}
Let $S$, $P$ and $\theta$ be as in Theorem~\ref{thm:main1}. For every pair $(d_+,d_-)\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)^2$, there exists a marked spacetime $M\in\GH_{S,n,\theta}$ containing a future-convex spacelike Cauchy surface $\Sigma_+$ marked isometric to $(S,d_+)$ relative to $P$ and a past-convex spacelike Cauchy surface $\Sigma_-$ marked isometric to $(S,d_-)$ relative to $P$.
\end{theoremtwo}

We end this subsection with comments on the scope of these results. In Theorem~\ref{thm:main1}(3), $\Isom^+(S,P;\theta,d)$ coincides with $\Isom^+(S,P,d)$ if $\alpha_j(d)=\theta_j$ for all $j$ or if all $\theta_j$ are equal. The uniqueness part of Theorem~\ref{thm:main1} rests on Theorem~\ref{thm:bv-rigidity}, which holds for all $\theta\in(0,2\pi)^n$ with $\chi(S,\theta)<0$ provided that both surfaces have compact subdifferentials at every $p_j\in P$. Remark~\ref{rem:smooth-rigidity} treats the case of smooth surfaces with $K\le -1$ that meet every $L_j$ orthogonally. Corollary~\ref{cor:poly} includes angles $\alpha_j\ge\pi$ and bent surfaces that touch $\partial_-\CC(M)$. For $(g,n,m)=(0,3,0)$ it says that $I_{h_L}$ maps the $3$-dimensional space of strictly extreme particle heights $(t_1,t_2,t_3)$ in the unique Fuchsian spacetime $M(h_L,h_L)$ homeomorphically onto the open $3$-simplex $\Delta_{\theta,0}=\{(\alpha_1,\alpha_2,\alpha_3):\alpha_j>\theta_j,\ \sum\alpha_j<2\pi\}$. For hyperbolic metrics on the boundary of the convex core, Theorem~\ref{thm:main2} answers the existence part of~\cite[\S3.3, Question~3.3]{BBD12}. We do not prove uniqueness for pairs of general metrics. For hyperbolic metrics $d_+,d_-\in\Teich_{S,n,\theta}$ on the boundary of the convex core it is proved in~\cite[Theorem~1.1]{TomR}, where Theorem~\ref{thm:diallo-part} of the present paper is used; this answers the uniqueness part of the same question. For $n=0$ the corresponding statement is a conjecture of Mess (see~\cite{PSS26}). Existence is due to Diallo~\cite{Dia13}, and uniqueness, which is listed as open in~\cite[\S3.2, Question~3.3]{BBD12}, is proved in~\cite[Theorem~1.2]{TomK}; for $n=0$, Theorem~1.1 there gives existence and uniqueness for all pairs of hyperbolic metrics with finitely many cone points of angles greater than $2\pi$.

\subsection{Overview of the proof}\label{sec:intro-overview}
We work in $M$ itself and do not embed universal covers in $\AdS^3$. The only elliptic equations on surfaces with cone singularities that we need are those behind Troyanov's theorem and the results quoted from~\cite{CS20}. We first prove uniqueness, which also enters the proof of existence. The latter is shown for polyhedral metrics and extended to the general case by approximation, and pairs of metrics are treated by a degree argument.

Section~\ref{sec:local} studies a convex surface near a particle. Its tangent cone at the particle is described by a set of normals $D(p_0)\subset\Hy^2$, and a Gauss--Bonnet computation shows that the cone angle of the surface exceeds the angle of the particle by the area of this set. Using a time function on $M$ and Harnack's inequality on the tangent cone, we also show that a convex Cauchy surface has no lightlike or timelike supporting plane (Theorem~\ref{thm:strict-sp}).

Rigidity is proved in Section~\ref{sec:bv}. Given two isometric surfaces with the same left metric, we lift their developing maps $\varphi_1,\varphi_2$ to $\SL_2(\R)$ with a common left holonomy, which is possible because $\Gamma$ is free. The right-translated forms $d\varphi_i\cdot\varphi_i^{-1}$ and Gauss maps do not see the right holonomies, and we use them to define a $1$-form $\omega$ on $S^\circ$. Its divergence is a non-negative measure. Since the two surfaces have the same right-translated axis near a particle, $\omega$ is bounded there, so its flux through small circles around $P$ tends to zero and the measure vanishes. A second argument of the same type shows that $\varphi_2=\varphi_1R_0$ for a constant $R_0$.

In Section~\ref{sec:brouwer} we prove Corollary~\ref{cor:poly}. We define convex hulls in $M$ and show that the space of bent surfaces is a manifold of the same dimension as the space of polyhedral metrics, which we describe by means of Troyanov's theorem. By Section~\ref{sec:bv} the induced-metric map is injective, hence open by invariance of domain, and the main work is to show that it is proper (Proposition~\ref{prop:proper}). For this we show that a simple closed curve is at least as long on the boundary of the convex core as on the surface, and we control the height of the surface in terms of the cosmological time.

Section~\ref{sec:main} contains the proofs of Theorem~\ref{thm:main1} and Corollary~\ref{cor:dual}. We approximate a metric in $\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$ by polyhedral metrics, using a decomposition into small geodesic triangles~\cite{CR22}, and pass to the limit. For the corollary, the point is to decide when the dual surface stays inside $M$, and for this we use the constant-curvature foliation of the future of the convex core.

Theorem~\ref{thm:main2} is proved in Section~\ref{sec:paired}. The degree argument requires that the spacetimes realizing a compact family of pairs remain in a compact set. This follows from Theorem~\ref{thm:diallo-part}: if the bending lamination of $\partial_+\CC(M)$ is long, then its length on $\partial_-\CC(M)$ is much smaller. We compute the degree at the pair of constant curvatures $K=-2$, where the landslides of~\cite{CS20} apply, and conclude by homotopy invariance and approximation.

\section{Convex surfaces near a particle}\label{sec:local}

\subsection{Conventions}\label{sec:local-conv}
We equip $\Mtwo\cong\R^{2,2}$ with the symmetric bilinear form of signature $(2,2)$
\[
\langle X,Y\rangle_{2,2}:=-\tfrac{1}{2}\tr\bigl(X\adj(Y)\bigr),
\qquad
\langle X,X\rangle_{2,2}=-\det(X),
\]
where $\adj\begin{psmallmatrix}a&b\\c&d\end{psmallmatrix}=\begin{psmallmatrix}d&-b\\-c&a\end{psmallmatrix}$ satisfies $\adj(X)=X^{-1}$ for $X\in\SL_2(\R)$. Then $\SL_2(\R)=\{X\in\Mtwo:\langle X,X\rangle_{2,2}=-1\}$ has constant sectional curvature $-1$ and is the double cover of $\AdS^3=\PSL_2(\R)=\SL_2(\R)/\{\pm I\}$. On the Lie algebra $\sltwo=T_I\SL_2(\R)=I^\perp=\{\xi\in\Mtwo:\tr\xi=0\}$ we have $\adj(\xi)=-\xi$, so the induced inner product, of signature $(-,+,+)$, is $\langle\xi,\eta\rangle_{\sltwo}=\langle\xi,\eta\rangle_{2,2}=\tfrac{1}{2}\tr(\xi\eta)$. Fix the orthonormal basis
\[
E_0:=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
\qquad
E_1:=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\qquad
E_2:=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
It satisfies $\langle E_0,E_0\rangle_{\sltwo}=-1$, $\langle E_1,E_1\rangle_{\sltwo}=\langle E_2,E_2\rangle_{\sltwo}=1$, $\langle E_i,E_j\rangle_{\sltwo}=0$ for $i\ne j$, and $E_0^2=-I$, $E_1^2=E_2^2=I$, $E_0E_1=-E_1E_0=E_2$, $E_1E_2=-E_2E_1=-E_0$, $E_2E_0=-E_0E_2=E_1$. We orient $\sltwo$ by $\det(E_0,E_1,E_2)=+1$ and define $\times_{2,1}$ by $\langle A\times_{2,1}B,C\rangle_{\sltwo}=\det(A,B,C)$. Then, for all $A,B\in\sltwo$,
\begin{equation}\label{eq:sl2-prod}
\tfrac{1}{2}[A,B]=A\times_{2,1}B,
\qquad
AB=(A\times_{2,1}B)+\langle A,B\rangle_{\sltwo}\,I.
\end{equation}
We fix the future time-orientation $V_+(X):=E_0 X$ on $\SL_2(\R)$ and denote the upper hyperboloid of future unit timelike vectors in $\sltwo$ by
\[
\Hy^2:=\bigl\{n\in\sltwo:\langle n,n\rangle_{\sltwo}=-1,\ -\langle n,E_0\rangle_{\sltwo}>0\bigr\}.
\]

Set $R:=E_2=\mathrm{diag}(1,-1)$, so $\det R=-1$ and $R^2=I$. The four connected components of $\Isom(\AdS^3)=\OO(2,2)/\{\pm I\}$ acting on $\SL_2(\R)$ are represented by:
\begin{itemize}
\item $(g_L,g_R)(X):=g_L X g_R^{-1}$ for $(g_L,g_R)\in\SL_2(\R)_L\times\SL_2(\R)_R$, which preserves time orientation ($+E_0$), surface orientation ($+1$), and future-convexity, and acts on $(\rho_L,\rho_R)$ by conjugation;
\item $\iota(X):=X^{-1}=\adj(X)$, which reverses time orientation ($-E_0$), preserves surface orientation (sending $(E_1,E_2)\mapsto(-E_1,-E_2)$), swaps future- and past-convexity, and swaps $(\rho_L,\rho_R)\mapsto(\rho_R,\rho_L)$;
\item $\sigma(X):=R X R$, which reverses time orientation ($-E_0$) and surface orientation (sending $(E_1,E_2)\mapsto(-E_1,E_2)$), swaps future- and past-convexity, and sends $(\rho_L,\rho_R)\mapsto(R\rho_L R,R\rho_R R)$;
\item $(\sigma\circ\iota)(X):=R X^{-1}R$, which preserves time orientation ($+E_0$) and future-convexity, reverses surface orientation (sending $(E_1,E_2)\mapsto(E_1,-E_2)$), and sends $(\rho_L,\rho_R)\mapsto(R\rho_R R,R\rho_L R)$.
\end{itemize}

\begin{remark}\label{rem:eq-conv}
With these conventions, the right-translated Gauss map $G^R=n\varphi^{-1}$ is equivariant for the left action $\Ad(\rho_L)$, and the left-translated Gauss map $G^L=\varphi^{-1}n$ is equivariant for $\Ad(\rho_R)$. On a smooth future-convex surface with shape operator $A\ge 0$ one has $\partial_v G^R=\alpha((A-J)v)$ and $\partial_v G^L=\alpha^L((A+J)v)$ (Lemma~\ref{lem:mc-gauss}). Consequently, $\mu_l=(G^R)^*g_{\Hy^2}=I((E+JA)\cdot,(E+JA)\cdot)$ and $\mu_r=(G^L)^*g_{\Hy^2}=I((E-JA)\cdot,(E-JA)\cdot)$, which agrees with~\cite[p.~2]{BS09} and~\cite[Lem.~5.6]{CS20}. A direct computation on a future-convex crease shows that $h_L=E^l(\lambda_f)(m_f)$ and $h_R=E^r(\lambda_f)(m_f)$ on the lower convex-core boundary $\partial_-\CC(M)$ with bending lamination $\lambda_f$, whereas on $\partial_+\CC(M)$ with bending lamination $\lambda_p$ one has $h_L=E^r(\lambda_p)(m_p)$ and $h_R=E^l(\lambda_p)(m_p)$. The sign convention for $E^l$ and $E^r$ on $\partial_\pm\CC(M)$ in~\cite[Lem.~5.10]{BS09} is the opposite one. The length inequality $\lambda(\gamma)\le\ell_\mu(\gamma)+\ell_{\mu'}(\gamma)$ of~\cite[Lem.~7.1]{BS09} is symmetric in $E^l$ and $E^r$ and is not affected by this choice.
\end{remark}

Let $\theta_0\in(0,2\pi)$. The model particle spacetime $\AdS^3_{\theta_0}$ around the timelike line $L_0(t)=\cos t\,I+\sin t\,E_0$ ($t\in(-\pi/2,\pi/2)$) is obtained from a wedge of angle $\theta_0$ around $L_0$ by gluing the two timelike half-planes that bound it. The gluing map is the pure rotation $R_{\theta_0}(X):=\exp(\frac{\theta_0}{2}E_0)X\exp(-\frac{\theta_0}{2}E_0)$. Since $\iota(R_{\theta_0}(X))=R_{\theta_0}(\iota(X))$ and $\sigma(R_{\theta_0}(X))=R_{-\theta_0}(\sigma(X))$ (as $RE_0R=-E_0$), all four components of $\Isom(\AdS^3)$ preserve particle cone angles. In warped polar coordinates $(t,r,\alpha)\in(-\pi/2,\pi/2)\times[0,\infty)\times(\R/\theta_0\Z)$, we have
\begin{equation}\label{eq:warped}
\begin{split}
X(t,r,\alpha)&=\sin t\,E_0+\cos t\bigl(\cosh r\,I+\sinh r\,(\cos\alpha\,E_1+\sin\alpha\,E_2)\bigr),\\
g&=-dt^2+\cos^2 t\,(dr^2+\sinh^2 r\,d\alpha^2).
\end{split}
\end{equation}
On the open projective hemisphere $\{x_0:=\tfrac{1}{2}\tr X>0\}\subset\SL_2(\R)$, affine Klein coordinates $(z_1,z_2,z_3)$ are defined on $\{1+z_3^2-z_1^2-z_2^2>0\}$ by
\begin{equation}\label{eq:klein}
X(z_1,z_2,z_3):=\rho(z)\,Z(z),
\qquad
Z(z):=I+z_1E_1+z_2E_2+z_3E_0,
\qquad
\rho(z):=(1+z_3^2-z_1^2-z_2^2)^{-1/2}.
\end{equation}
Since $Z(z)$ is affine in $z$, totally geodesic planes of $\AdS^3$ are Euclidean affine planes in Klein coordinates. On the particle Klein wedge
\[
W_{\theta_0}:=\bigl\{(u\cos\alpha,u\sin\alpha,z_3):u\in[0,1),\ \alpha\in\R/\theta_0\Z,\ 1+z_3^2-u^2>0\bigr\},
\]
we have $u:=\tanh r$ and
\begin{equation}\label{eq:wedge-coords}
z_1=\tanh r\,\cos\alpha,
\qquad
z_2=\tanh r\,\sin\alpha,
\qquad
z_3=\frac{\tan t}{\cosh r}=\tan t\,\sqrt{1-u^2}.
\end{equation}
The rotation $R_{\theta_0}$ fixes $L_0$ pointwise, fixes $z_3$, and rotates $(z_1,z_2)$ counterclockwise by $\theta_0$. In Klein coordinates, the past and future lightcones of $p_0=I=(0,0,0)$ are $z_3=\mp\sqrt{z_1^2+z_2^2}$, because $-\langle X,I\rangle_{2,2}=\rho(z)=1$ holds if and only if $z_3^2=z_1^2+z_2^2$. In warped coordinates, the past lightcone of $I$ is $\cos t\cosh r=1$ ($\tan(-t)=\sinh r$, $t<0$). A point $X(t,r,\alpha)$ lies in $I^-(I)$ if and only if $t<0$ and $\tan(-t)>\sinh r$, or equivalently $t<0$ and $-\langle X,I\rangle_{2,2}=\cos t\cosh r<1$.

\subsection{Tangent cones at a particle}\label{sec:local-gb}
Consider a future-convex strictly spacelike tangent cone $C=\{t=rg(\alpha)\}$ in $T_{p_0}\AdS^3_{\theta_0}=\R^{2,1}_{\theta_0}$, where $\alpha\in\R/\theta_0\Z$ and the metric is $-dt^2+dr^2+r^2d\alpha^2$. Write $e_\alpha:=(\cos\alpha,\sin\alpha)$ and $e'_\alpha:=(-\sin\alpha,\cos\alpha)$. The cone $C$ is locally future-convex on open sectors of width less than $\pi$ in the universal cover $\R$ of $\R/\theta_0\Z$ if and only if $g''+g=\mu\ge 0$ in the sense of distributions, for a non-negative $\theta_0$-periodic Radon measure $\mu$ on $\R/\theta_0\Z$. Let $p\in\R^2$ be a supporting normal to $C$ at a ray $\alpha_0$, meaning that $p\cdot e_{\alpha_0}=g(\alpha_0)$ and $p\cdot e'_{\alpha_0}\in[g'(\alpha_0^-),g'(\alpha_0^+)]$. Set $\kappa_+:=g'(\alpha_0^+)-p\cdot e'_{\alpha_0}\ge 0$ for $\alpha\ge\alpha_0$ and $\kappa_-:=p\cdot e'_{\alpha_0}-g'(\alpha_0^-)\ge 0$ for $\alpha\le\alpha_0$, so that $\kappa_++\kappa_-=\mu(\{\alpha_0\})$. By variation of parameters, for all $\alpha\in[\alpha_0-\pi,\alpha_0+\pi]$,
\begin{equation}\label{eq:var-param}
g(\alpha)-p\cdot e_\alpha
=\kappa_\pm\sin(|\alpha-\alpha_0|)
+\int_{(\min(\alpha_0,\alpha),\,\max(\alpha_0,\alpha))}\sin(|\alpha-s|)\,d\mu(s)\ge 0.
\end{equation}
Strict spacelikeness means that $\|p\|<1$ for every supporting normal $p$, or equivalently that $g(\alpha)^2+g'(\alpha^\pm)^2<1$ everywhere. In particular the subdifferential $G(p_0)\subset\D\cong\Hy^2$ is compact.

\begin{proposition}\label{prop:gb-particle}
Let $C=\{t=rg(\alpha)\}\subset\R^{2,1}_{\theta_0}$ be a future-convex strictly spacelike cone with $\theta_0\in(0,2\pi)$.
\begin{enumerate}[label=(\arabic*)]
\item Let $\rho=r\sqrt{1-g(\alpha)^2}$ be the intrinsic radial distance. The induced metric on $C$ is $d\rho^2+\rho^2\frac{1-g^2-(g')^2}{(1-g^2)^2}\,d\alpha^2$, and the intrinsic cone angle of $C$ is
\[
\alpha_C=\int_0^{\theta_0}\frac{\sqrt{1-g(\alpha)^2-g'(\alpha)^2}}{1-g(\alpha)^2}\,d\alpha.
\]
\item In the Klein disk $\D\cong\Hy^2$ centered at $q_0:=E_0=L'_0(0)$, the supporting normal curve $p(\alpha)=g(\alpha)e_\alpha+g'(\alpha)e'_\alpha\in\D$ lifts to $n(\alpha)=(1,p(\alpha))/\sqrt{1-\|p(\alpha)\|^2}\in\Hy^2$. At each atom of $\mu$ this curve jumps, and we join the two one-sided limits by a hyperbolic geodesic segment. The unit radial vector of $C$,
\[
W(\alpha):=\frac{(g(\alpha),e_\alpha)}{\sqrt{1-g(\alpha)^2}}\in\dS^2,
\]
satisfies $\langle W,n\rangle=0$ and $\langle W,n'\rangle=-\langle W',n\rangle=0$. It follows that $W(\alpha)\in T_{n(\alpha)}\Hy^2$ is the unit outward normal to the curve $n$ at $n(\alpha)$ in $\Hy^2$, that $\nabla^{\Hy^2}_{\partial_\alpha}W=W'(\alpha)$ is tangent to $\Hy^2$, and that $\langle W'(\alpha),W'(\alpha)\rangle=\frac{1-g^2-(g')^2}{(1-g^2)^2}$. Consequently,
\[
\alpha_C=\int_0^{\theta_0}\|W'(\alpha)\|\,d\alpha=\int_0^{\theta_0}k_g\,ds_{\Hy^2},
\]
where the last integral is understood as the total geodesic turning of the convex curve $n([0,\theta_0])$ in $\Hy^2$.
\item For every $\theta_0\in(0,2\pi)$, the unique Green's function of $d^2/ds^2+1$ on $\R/\theta_0\Z$ is $\mathcal{G}(s)=\frac{\cos(s-\theta_0/2)}{2\sin(\theta_0/2)}$ ($s\in[0,\theta_0]$), and $g(\alpha)=\int_0^{\theta_0}\mathcal{G}(|\alpha-s|_{\R/\theta_0\Z})\,d\mu(s)$.
\begin{itemize}
\item For $\theta_0\in(0,\pi)$ we have $\mathcal{G}(s)\ge\frac{1}{2}\cot(\theta_0/2)>0$ on $[0,\theta_0]$, which implies the Harnack inequality $g(\alpha)\ge\cos(\theta_0/2)\max g\ge 0$. Either $\mu=0$ (so $g\equiv 0$, $D(p_0)=\{q_0\}$, and $\alpha_C=\theta_0$), or $g(\alpha)>0$ everywhere. In the latter case $p(\alpha)\times p'(\alpha)=g(g+g'')\ge 0$, so $\arg p(\alpha)$ increases monotonically by $\theta_0$ and the curve does not meet $q_0$. Let $\Gamma_n\subset\Hy^2$ be the $R_{\theta_0}$-invariant convex curve traced by $n(\alpha)$ together with its geodesic jump segments across atoms of $\mu$. Choose $x_0\in\Gamma_n$, set $x_1:=R_{\theta_0}(x_0)$, and let $\Gamma_0\subset\Gamma_n$ be the positively oriented arc from $x_0$ to $x_1$. For instance, with $x_0:=n(0^+)$ and $x_1:=n(\theta_0^+)$ the arc $\Gamma_0$ includes the jump segment across $0$. The segment $\sigma_0=[q_0,x_0]$, the arc $\Gamma_0$, and $-\sigma_1=[x_1,q_0]$ bound an embedded positively oriented hyperbolic sector $D(p_0)\subset\Hy^2$, which is a fundamental domain for $G(p_0)/R_{\theta_0}$. Let $\eta_0\in[0,\pi)$ be the exterior turning angle of $\Gamma_n$ at $x_0$; we have $\eta_0=0$ if $x_0$ is a smooth point of $\Gamma_n$. By $R_{\theta_0}$-invariance, the exterior corner angles of $D(p_0)$ at $x_0$ and $x_1$ sum to $\pi+\eta_0$, while the exterior angle at $q_0$ is $\pi-\theta_0$. The hyperbolic Gauss--Bonnet formula on $D(p_0)$ reads $(\pi-\theta_0)+(\pi+\eta_0)+\int_{\Gamma_0^\circ}k_g\,ds_{\Hy^2}=2\pi+\Area_{\Hy^2}(D(p_0))$, and hence
\[
\alpha_C=\eta_0+\int_{\Gamma_0^\circ}k_g\,ds_{\Hy^2}=\theta_0+\Area_{\Hy^2}\bigl(D(p_0)\bigr)\ge\theta_0,
\]
with $\alpha_C=\theta_0$ if and only if $D(p_0)=\{q_0\}$, or equivalently $g\equiv 0$. This last condition means that $C$ is orthogonal to $L_0$ and that no crease ends at $p_0$.
\item For $\theta_0=\pi$, $\mathcal{G}(s)=\frac{1}{2}\sin s\ge 0$ vanishes at $s=0$. The inequalities $g\ge 0$ and $\alpha_C\ge\pi$ still hold, but the equality $\alpha_C=\pi$ does not imply orthogonality. For every $A\in(0,1)$, the cone $g(\alpha)=A\sin\alpha$ with one crease ($\mu=2A\delta_0$, where $\delta_0$ is the Dirac mass at $0$) has $\alpha_C=\pi$, and its set $D(p_0)$ is a degenerate geodesic diameter through $q_0$ of zero area; compare~\cite[Rem.~5.6]{BS09}.
\item For $\theta_0\in(\pi,2\pi)$, $\mathcal{G}(s)$ changes sign, $g$ can take negative values, and $\alpha_C=\theta_0+\SignedArea_{\Hy^2}(D(p_0))$ can be strictly smaller than $\theta_0$. For instance, when $\theta_0=3\pi/2$ and $g(\alpha)=A\cos(\alpha-3\pi/4)$, one finds $\alpha_C=\pi+2\arctan(\sqrt{1-A^2})<3\pi/2$.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
Parts~(1) and~(2) follow by differentiating $\rho=r\sqrt{1-g^2}$ and $W(\alpha)$, together with the continuity of total geodesic turning under smooth convex approximation $g_k\to g$. For part~(3), the operator $d^2/ds^2+1$ on $\R/\theta_0\Z$ has trivial kernel for every $\theta_0\in(0,2\pi)$ (including $\theta_0=\pi$), since $\sin(\theta_0/2)\ne 0$. Solving $\mathcal{G}''+\mathcal{G}=\delta_0$ on $\R/\theta_0\Z$ gives $\mathcal{G}(s)=\frac{\cos(s-\theta_0/2)}{2\sin(\theta_0/2)}$ for $s\in[0,\theta_0]$. The three cases follow from the sign of $\mathcal{G}$ and the Gauss--Bonnet formula for $K=-1$ on $D(p_0)$.
\end{proof}

\subsection{A bound on the normals}\label{sec:local-rad}

\begin{proposition}\label{prop:radius-bound}
Let $\theta_0\in(0,\pi)$, and let $v=n(\alpha_*)\in\partial D(p_0)$ attain the maximum radius $R:=\max_{x\in D(p_0)} d_{\Hy^2}(q_0,x)$. Then the isosceles hyperbolic triangle $\Delta(q_0,v,R_{\theta_0}(v))$ lies in $D(p_0)$, and
\begin{equation}\label{eq:radius-bound}
\alpha_C\ge\pi-2\arctan\!\left(\frac{\cot(\theta_0/2)}{\cosh R}\right),
\qquad
\cosh R\le\frac{\tan(\alpha_C/2)}{\tan(\theta_0/2)}\quad(\theta_0\le\alpha_C<\pi),
\end{equation}
with equality on the one-crease cone $g_R(\alpha)=\tanh R\,\cos(\alpha-\theta_0/2)$ ($\alpha\in[0,\theta_0]$).
\end{proposition}

\begin{proof}
Since $\theta_0<\pi$, inequality~\eqref{eq:var-param} gives $p_v\cdot e_\alpha\le g(\alpha)$ and $R_{\theta_0}(p_v)\cdot e_\alpha\le g(\alpha)$ for every $\alpha\in[\alpha_*,\alpha_*+\theta_0]$. By linearity in the Klein disk $\D$, the entire isosceles hyperbolic triangle $\Delta(q_0,v,R_{\theta_0}(v))$ with vertex angle $\theta_0$ and equal sides $R$ lies in $D(p_0)$. We split $\Delta$ into two right hyperbolic triangles, which satisfy $\cosh R=\cot(\theta_0/2)\cot\beta$, and find $\Area_{\Hy^2}(\Delta)=\pi-\theta_0-2\arctan(\cot(\theta_0/2)/\cosh R)$. The bounds~\eqref{eq:radius-bound} now follow from Proposition~\ref{prop:gb-particle}(3). As $R\to+\infty$, the cones $g_R(\alpha)$ converge, for every $\theta_0\in(0,\pi)$, to a local lightlike pyramid $g_\infty(\alpha)=\cos(\alpha-\theta_0/2)$, and their cone angles $\alpha_R=2\arctan(\tan(\theta_0/2)\cosh R)$ tend to $\pi$.
\end{proof}

\subsection{Convergence of lengths}\label{sec:local-len}
The next lemma is used in two situations: for converging $\AdS^3$ spacetimes, and for the blow-up of a surface at a point, where $g_{\AdS^3}\to g_{\Mink}$.

\begin{lemma}\label{lem:klein-len}
Let $D:=B_{2r_0}(0)\subset\R^2$ ($r_0>0$), and let $g_{\amb,k},g_{\amb,\infty}$ be smooth Lorentzian metrics on $D\times(-T,T)$ with $g_{\amb,k}\to g_{\amb,\infty}$ in $C^\infty(D\times(-T,T))$. Assume that each of them is equal to the $\AdS^3$ Klein metric~\eqref{eq:klein}, a rescaled $\AdS^3$ Klein metric $g_\lambda(z,z_3)=g_{\AdS^3}(z/\lambda,z_3/\lambda)$, or the flat Minkowski metric $-dz_3^2+dz_1^2+dz_2^2$. Let $f_k,f\colon D\to(-T,T)$ be Euclidean convex functions with $f_k\to f$ uniformly on $D$ that are uniformly strictly spacelike: there exist $0<c_0\le C_0<\infty$ such that for all $k$, all $z\in D$, and all $p\in\partial f_k(z)\cup\partial f(z)$, the induced quadratic form $g_k(z,f_k(z),p)(v,v):=g_{\amb,k}(z,f_k(z))((v,p\cdot v),(v,p\cdot v))$ satisfies
\begin{equation}\label{eq:unif-sp}
c_0\|v\|_{\Euc}\le\|v\|_{g_k(z,f_k(z),p)}\le C_0\|v\|_{\Euc}
\qquad(\forall\,v\in\R^2),
\end{equation}
and the same bounds hold for $g_\infty(z,f(z),p)$. Then:
\begin{enumerate}[label=(\arabic*)]
\item For every Lipschitz curve $c\colon[a,b]\to D$, setting $\gamma_k(t):=(c(t),f_k(c(t)))$ and $\gamma(t):=(c(t),f(c(t)))$,
\begin{equation}\label{eq:klein-usc}
\lim_{k\to\infty}\len_{g_{\amb,k}}(\gamma_k)=\len_{g_{\amb,\infty}}(\gamma).
\end{equation}
\item For every sequence of Lipschitz curves $\gamma_k(t)=(c_k(t),f_k(c_k(t)))$ ($t\in[0,1]$, $c_k([0,1])\subset B_{r_0}(0)$) with uniformly bounded lengths $\len_{g_{\amb,k}}(\gamma_k)\le L^*$ converging uniformly to a Lipschitz curve $\gamma_\infty(t)=(c_\infty(t),f(c_\infty(t)))$,
\begin{equation}\label{eq:klein-lsc}
\len_{g_{\amb,\infty}}(\gamma_\infty)\le\liminf_{k\to\infty}\len_{g_{\amb,k}}(\gamma_k).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By~\eqref{eq:unif-sp}, the functions $f_k$ and $f$ are uniformly Lipschitz on $D$. For almost every $t\in[a,b]$ the derivatives $c'(t)$, $(f\circ c)'(t)$, and all $(f_k\circ c)'(t)$ exist. Fix such a $t$. If $c'(t)=0$, then $(f_k\circ c)'(t)=(f\circ c)'(t)=0$. Otherwise the uniform Lipschitz bound gives $(f_k(c(t+s))-f_k(c(t)))/s=(f_k(c(t)+sc'(t))-f_k(c(t)))/s+o(1)$ as $s\to 0$. The one-variable convex functions $h_k(s):=f_k(c(t)+sc'(t))$ converge pointwise to $h(s):=f(c(t)+sc'(t))$, which is differentiable at $0$. Difference quotients of convex functions are monotone, and it follows that $h'_k(0)\to h'(0)$. This means that $(f_k\circ c)'(t)\to(f\circ c)'(t)$ for almost every $t$. Since $g_{\amb,k}\to g_{\amb,\infty}$ in $C^\infty$ and $f_k(c(t))\to f(c(t))$, the norms $\|\gamma'_k(t)\|_{g_{\amb,k}}$ converge to $\|\gamma'(t)\|_{g_{\amb,\infty}}$ for almost every $t$, and they are bounded by $C_0\|c'(t)\|_{\Euc}\in L^1([a,b])$. Hence~\eqref{eq:klein-usc} follows by dominated convergence.

(2) Pass to a subsequence that achieves the $\liminf$ and along which the positive Radon measures $d\nu_k(t):=\|\gamma'_k(t)\|_{g_{\amb,k}}\,dt$ converge weakly-* on $[0,1]$ to a finite Radon measure $\nu=g_\nu(t)\,dt+\nu^s$ ($\nu^s\ge 0$). Then $\nu([0,1])=\liminf_k\len_{g_{\amb,k}}(\gamma_k)$. By Besicovitch differentiation~\cite[Thm.~2.22]{AFP00}, almost every $t_0\in(0,1)$ is a Lebesgue point of $\nu$, that is, $\lim_{\delta_0\downarrow 0}\nu([t_0-\delta_0,t_0+\delta_0])/(2\delta_0)=g_\nu(t_0)$, and also a differentiability point of $\gamma_\infty$. Fix such a $t_0$, and let $P_0:=\gamma_\infty(t_0)$ and $w:=\gamma'_\infty(t_0)$. If $w=0$, then $\|w\|_{g_{\amb,\infty}}=0\le g_\nu(t_0)$.

Assume now that $w\ne 0$ and write $\|w\|:=\|w\|_{g_{\amb,\infty}}>0$. Since $f$ is convex and $\gamma_\infty$ lies on $\operatorname{graph}(f)$, every supporting plane at $P_0$ with future unit timelike normal $N$ satisfies $\langle w,N\rangle_{g_{\amb,\infty}(P_0)}=0$; this follows by differentiating the affine support inequality from $s>0$ and $s<0$. Pick one supporting normal $N_0$ at $P_0$ and apply a local projective $g_{\amb,\infty}$-isometry (in $\SL_2(\R)_L\times\SL_2(\R)_R$ for $\AdS^3$, or a Poincar\'e isometry for flat Minkowski space) sending $P_0\mapsto(0,0,0)$, $N_0\mapsto e_0$, and $w\mapsto\|w\|e_2$. In the new Klein coordinates, $g_{\amb,\infty}(0,0)=-dz_3^2+dz_1^2+dz_2^2$ and $g_{\amb,k}\to g_{\amb,\infty}$ in $C^\infty$. The surfaces are uniformly strictly spacelike convex graphs with $\tilde f_k\to\tilde f$ uniformly on $B_{r_1}(0)$, $\tilde f(0)=0$, and $\|q\|\le 1-\tilde\eps<1$ for all $q\in\partial\tilde f_k(z)\cup\partial\tilde f(z)$. At $z=0$, the orthogonality $\langle w,N(q)\rangle=0$ gives $q_2=0$ for every $q=(q_1,q_2)\in\partial\tilde f(0,0)$.

Subdifferentials are upper semicontinuous under the uniform convergence $\tilde f_k\to\tilde f$~\cite[Thm.~24.7]{Roc70}. Hence for every $\eta\in(0,\sqrt{2\tilde\eps-\tilde\eps^2})$ and every small $r\in(0,r_1)$ there exists $M=M(r,\eta)$ such that $|\tilde f_k(z)|=O(r)$, $|q_2|\le\eta$, $\|q\|\le 1-\tilde\eps$, and $|g_{\amb,k}(z,\tilde f_k(z))-g_{\Mink}|\le C'_1 r$ for all $k\ge M$, $z\in B_r(0)$, and $q\in\partial\tilde f_k(z)$. Write $\tilde c'_k(t)=(u_1,u_2)$. By convexity of $\tilde f_k$, for almost every $t$ we have $(\tilde f_k\circ\tilde c_k)'(t)=q\cdot\tilde c'_k(t)$ for every $q\in\partial\tilde f_k(\tilde c_k(t))$. We use~\eqref{eq:unif-sp} in the form $u_1^2+u_2^2\le c_0^{-2}\|\gamma'_k(t)\|^2$ and complete the square in $u_1$. This shows that there is a uniform constant $C_1>0$ such that
\begin{equation}\label{eq:comp-sq}
(1+C_1 r)\|\gamma'_k(t)\|_{g_{\amb,k}}^2
\ge (1-q_1^2)\Bigl(u_1-\frac{q_1 q_2 u_2}{1-q_1^2}\Bigr)^2
+\Bigl(1-\frac{q_2^2}{1-q_1^2}\Bigr)u_2^2
\ge\Bigl(1-\frac{\eta^2}{2\tilde\eps-\tilde\eps^2}\Bigr)u_2^2.
\end{equation}
Take $\delta_0$ so small that $\tilde c_k([t_0-\delta_0,t_0+\delta_0])\subset B_r(0)$ for large $k$. Taking square roots, integrating over $[t_0-\delta_0,t_0+\delta_0]$, and using the upper semicontinuity of the mass of this compact interval under the weak-* convergence $\nu_k\rightharpoonup^*\nu$, we get
\[
\begin{aligned}
\nu([t_0-\delta_0,t_0+\delta_0])
&\ge\limsup_{k\to\infty}\nu_k([t_0-\delta_0,t_0+\delta_0])\\
&\ge\sqrt{\frac{1-\eta^2/(2\tilde\eps-\tilde\eps^2)}{1+C_1 r}}\,\bigl|(\tilde c_\infty(t_0+\delta_0))_2-(\tilde c_\infty(t_0-\delta_0))_2\bigr|.
\end{aligned}
\]
We divide by $2\delta_0$ and let $\delta_0\downarrow 0$, where $(\tilde c'_\infty(t_0))_2=\|w\|$. Then we let $r\downarrow 0$ and $\eta\downarrow 0$ and find $g_\nu(t_0)\ge\|w\|=\|\gamma'_\infty(t_0)\|_{g_{\amb,\infty}}$ for almost every $t_0\in(0,1)$. Integrating over $[0,1]$, we obtain~\eqref{eq:klein-lsc}.
\end{proof}

\subsection{Behaviour near a particle: area bound and cone angle}\label{sec:local-bic}

\begin{proposition}\label{prop:bic-perim}
Let $\theta_0\in(0,2\pi)$ and let $\Sigma\subset\AdS^3_{\theta_0}$ be a future-convex spacelike surface intersecting $L_0$ at $p_0=I$ with compact subdifferential $G(p_0)\subset\Hy^2$ and tangent cone $C_{p_0}(\Sigma)=\{t=rg(\alpha)\}$.
\begin{enumerate}[label=(\arabic*)]
\item In Klein coordinates on the wedge $W_{\theta_0}\cap\{u<2r_0\}$, $\Sigma$ is a locally Euclidean convex graph $z_3=f(z)$ ($f(0)=0$), and there is $\eps_0>0$ such that $\|p\|\le 1-\eps_0<1$ for all $z\in W_{\theta_0}\cap\{0<u<r_0\}$ and $p\in\partial f(z)$. Equivalently, $G^R(W_{\theta_0}\cap\{0<u<r_0\})\subset\overline B_{R_0}^{\Hy^2}(q_0)$ for some $R_0<\infty$. Hence $c_0^2 g_{\Euc}\le g_\Sigma\le C_0^2 g_{\Euc}$ on $\{u<r_0\}$, and
\begin{equation}\label{eq:area-eps2}
\Area_d\bigl(B_\eps^d(p_0)\bigr)\le\frac{C_0^2\theta_0}{2c_0^2}\,\eps^2=O(\eps^2)
\qquad\bigl(\eps\in(0,c_0 r_0)\bigr).
\end{equation}
\item Assume $\theta_0\in(0,\pi)$, and let $D(p_0)\subset\Hy^2$ be the hyperbolic sector of Proposition~\ref{prop:gb-particle}(3). Then the perimeter ratio $r\mapsto\len_d(\partial B_r^d(p_0))/\sinh r$ is non-decreasing on $(0,c_0 r_0/2)$, and its limit equals the tangent-cone angle:
\begin{equation}\label{eq:bic-perim}
\alpha_\Sigma(p_0):=\lim_{r\to 0^+}\frac{\len_d(\partial B_r^d(p_0))}{\sinh r}
=\alpha_{C_{p_0}(\Sigma)}
=\theta_0+\Area_{\Hy^2}\bigl(D(p_0)\bigr)<\infty.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Suppose for contradiction that there exist points $z_k=u_k e_{\alpha_k}\to 0$, with $u_k>0$ and $\alpha_k\to\alpha_*$, and $p_k\in\partial f(z_k)$ with $\|p_k\|\to 1$. After passing to a subsequence, we may assume that $p_k\to p_*$ with $\|p_*\|=1$. We work on the open Euclidean convex sector $S_*:=\{0<u<2r_0,\ |\alpha-\alpha_*|<\frac{1}{2}\min(\theta_0,2\pi/3)\}$ in the universal cover of $W_{\theta_0}\setminus\{0\}$. Since $f$ is convex on $\cl(S_*)$ with $f(0)=0$, we have $0=f(0)\ge f(z_k)-p_k\cdot z_k$. Radial convexity gives $f(u_k e_{\alpha_k})\ge u_k g(\alpha_k)$, so $p_*\cdot e_{\alpha_*}\ge\liminf_{k\to\infty}f(z_k)/u_k\ge g(\alpha_*)$.

For the opposite inequality, let $s\in(0,r_0)$ and $|\alpha-\alpha_*|<\frac{1}{2}\min(\theta_0,2\pi/3)$. By convexity $f(se_\alpha)\ge f(z_k)+p_k\cdot(se_\alpha-z_k)$, and in the limit $k\to\infty$ this becomes $f(se_\alpha)\ge s(p_*\cdot e_\alpha)$. We divide by $s$ and let $s\downarrow 0$ to see that $g(\alpha)\ge p_*\cdot e_\alpha$ on $S_*$. We conclude that $p_*\cdot e_{\alpha_*}=g(\alpha_*)$, and $p_*\in G(p_0)$ with $\|p_*\|=1$, which contradicts the compactness of $G(p_0)\subset\D$. After shrinking $r_0>0$ there is thus an $\eps_0>0$ such that $\|p\|\le 1-\eps_0$ on $W_{\theta_0}\cap\{0<u<r_0\}$, and the bounds $c_0^2 g_{\Euc}\le g_\Sigma\le C_0^2 g_{\Euc}$ follow. Since $B_\eps^d(p_0)\subset\{u\le\eps/c_0\}$, we have $\Area_d(B_\eps^d(p_0))\le C_0^2\frac{\theta_0}{2}(\eps/c_0)^2$, which is~\eqref{eq:area-eps2}.

(2) \emph{Step 1 (Blow-up at $p_0$).}
We show that $(\Sigma,\lambda d_\Sigma)$ converges to $(C_{p_0}(\Sigma),d_C)$ uniformly on bounded sets. For $\lambda\ge 1$, set $f_\lambda(u,\alpha):=\lambda f(u/\lambda,\alpha)$. Since $s\mapsto f(se_\alpha)$ is convex with $f(0)=0$, $f_\lambda(u,\alpha)$ decreases as $\lambda\to\infty$ to $f_\infty(u,\alpha)=ug(\alpha)$, uniformly on $W_{\theta_0}\cap\{u\le R\}$ and with the uniform bound $\|p\|\le 1-\eps_0$. The rescaled Klein metrics $g_{\amb,\lambda}(z,z_3):=g_{\AdS^3}(z/\lambda,z_3/\lambda)$ converge in $C^\infty$ to $g_{\Mink}$. Fix $x,y\in W_{\theta_0}\cap\{u\le R\}$.

For the upper bound, let $\gamma\colon[0,1]\to C_{p_0}(\Sigma)$ be a constant-speed $d_C$-shortest path from $x$ to $y$. If $x\ne y$, the closed set $E_0:=\gamma^{-1}(0)$ has $\Leb^1(E_0)=0$, because $\gamma'(t)=0$ at every Lebesgue density point of $E_0$. Cover $E_0$ by finitely many open intervals whose union $U_\eta$ has total length less than $\eta$, and cover the image of the compact complement $[0,1]\setminus U_\eta$ by finitely many regular Euclidean balls in $W_{\theta_0}\setminus\{0\}$. Lemma~\ref{lem:klein-len}(1) shows that the lengths converge on $[0,1]\setminus U_\eta$, while the error on $U_\eta$ is $O(\eta)$ by $c_0^2 g_{\Euc}\le g_\lambda\le C_0^2 g_{\Euc}$. Letting $\lambda\to\infty$ and then $\eta\downarrow 0$, we see that $\limsup_{\lambda\to\infty}\lambda d_\Sigma(x/\lambda,y/\lambda)\le d_C(x,y)$.

For the lower bound, consider constant-speed $\lambda d_\Sigma$-shortest paths $\gamma_\lambda$ from $x/\lambda$ to $y/\lambda$. By Arzel\`a--Ascoli and the bi-Lipschitz bound in part~(1), a subsequence converges uniformly to a Lipschitz curve $\gamma_\infty$ in $C_{p_0}(\Sigma)$, with $d\nu_\lambda:=\|\gamma'_\lambda\|_{g_{\amb,\lambda}}\,dt\rightharpoonup^*\nu=g_\nu\,dt+\nu^s$. At almost every $t_0\in(0,1)$ there are two possibilities. Either $t_0$ is a density point of $E_0:=\gamma_\infty^{-1}(0)$, and then $\gamma'_\infty(t_0)=0\le g_\nu(t_0)$. Or $\gamma_\infty(t_0)\ne 0$, and Lemma~\ref{lem:klein-len}(2) on a small regular ball around $\gamma_\infty(t_0)$ gives $g_\nu(t_0)\ge\|\gamma'_\infty(t_0)\|_{g_{\Mink}}$. After integration we have $d_C(x,y)\le\liminf_{\lambda\to\infty}\lambda d_\Sigma(x/\lambda,y/\lambda)$. The two bounds on the compact set $\{u\le R\}^2$ together imply uniform convergence, that is, $\sup_{u(x),u(y)\le R}|\lambda d_\Sigma(x/\lambda,y/\lambda)-d_C(x,y)|\to 0$.

\emph{Step 2 (Metric circles and monotonicity).}
We first verify that $(\Sigma,d_\Sigma)$ has bounded integral curvature on $\{u<3r_0/4\}\supset B_{c_0 r_0/2}^d(p_0)$, with $\omega(\{p_0\})\le 2\pi-\theta_0$. Since $\theta_0\in(0,\pi)$, Proposition~\ref{prop:gb-particle}(3) gives $g\ge 0$, and radial convexity implies $f(ue_\alpha)\ge ug(\alpha)\ge 0$ on $W_{\theta_0}\cap\{u<r_0\}$. Take $\eps_k\downarrow 0$ ($\eps_k<\eps_0/(4r_0)$) and $\delta_k\downarrow 0$, set $\tilde f_k(z):=\max(f(z)+\eps_k u^2,\delta_k)$, and pick $\rho_k>0$ so that $f(z)+\eps_k u^2<\delta_k$ on $\{u\le 2\rho_k\}$. The set $W_{\theta_0}\setminus\{0\}$ is locally flat Euclidean with injectivity radius $u\sin(\theta_0/2)$ at radius $u$. We convolve $\tilde f_k$ on $\{u>\rho_k\}$ with a radial smooth mollifier supported in a ball of radius $\eta_k<\min(\frac{1}{2}\rho_k\sin(\theta_0/2),r_0/16)$ and extend the result by $\delta_k$ to $\{u\le\rho_k\}$. This produces smooth locally convex graphs $f_k$ on $W_{\theta_0}\cap\{u<7r_0/8\}$ with $f_k\equiv\delta_k$ on $\{u<\frac{3}{2}\rho_k\}$ and $\|\nabla f_k\|\le 1-\eps_0/2$, and $f_k\to f$ uniformly on $\{u\le 3r_0/4\}$.

In Klein coordinates~\eqref{eq:klein}, $\{z_3\equiv\delta_k\}$ is the totally geodesic plane $H_{t_k}$ ($t_k=\arctan\delta_k$) orthogonal to $L_0$. Each surface $\Sigma_k:=\operatorname{graph}(f_k)$ therefore meets $L_0$ orthogonally at $p_{0,k}=L_0(t_k)$ with cone angle $\theta_0$, and its positive curvature part is $\omega_k^+=(2\pi-\theta_0)\delta_{p_{0,k}}$. Away from $p_{0,k}$ we write $X=\rho Z$, where $Z$ and $\partial_c Z$ are orthogonal to the unit normal $n_k$, and compute $\II_k(\partial_a,\partial_b)=-\langle\partial_a\partial_b X,n_k\rangle_{2,2}=-\rho\langle E_0,n_k\rangle_{2,2}\,\partial_a\partial_b f_k$. Hence $\det(A_k)\,dA_{\Sigma_k}\le C\det(D^2 f_k)\,dz$ for a uniform constant $C>0$. On the open Euclidean convex sector $S_{\theta_0}:=\{0<u<3r_0/4,\ 0<\alpha<\theta_0\}$ ($\theta_0<\pi$), $\nabla f_k$ is injective on $\{\det D^2 f_k>0\}$ and maps into the unit disk, so $\int_{S_{\theta_0}}\det(D^2 f_k)\,dz\le\pi$. This bounds the negative curvature parts uniformly: $\omega_k^-(W_{\theta_0}\cap\{u<3r_0/4\})\le\Area_{\Sigma_k}+C\pi\le C'+C\pi$. By the argument of Step~1, the intrinsic path metrics of $\Sigma_k\cap\{u\le 3r_0/4\}$ converge uniformly to that of $\Sigma\cap\{u\le 3r_0/4\}$. By~\cite{AZ67}, $(\Sigma,d_\Sigma)$ has bounded integral curvature on $\{u<3r_0/4\}$ with $\omega(\{p_0\})\le 2\pi-\theta_0$.

Away from $p_0$, $\Sigma\setminus\{p_0\}$ is a future-convex spacelike surface in smooth $\AdS^3$, so it is locally $\CAT(-1)$~\cite{AB03,Ale06}. We claim that shortest paths from $p_0$ inside $B_{c_0r_0/2}^d(p_0)$ are unique. Two distinct $d_\Sigma$-shortest paths from $p_0$ to a point $x\in B_{c_0r_0/2}^d(p_0)$ would enclose a geodesic bigon $D\subset\{u<3r_0/4\}$, whose interior corner angles satisfy $\beta_1+\beta_2\le\omega(\Int D)$ by Gauss--Bonnet for surfaces of bounded integral curvature~\cite{AZ67}. If $p_0\notin\Int D$, this is impossible because $\omega(\Int D)\le-\Area(D)<0$. If $p_0\in\Int D$, it is impossible because the shortest-path angle at the outer branch point is at least $2\pi$, while $\omega(\Int D)\le(2\pi-\theta_0)-\Area(D)<2\pi$.

The cone angles off $p_0$ are at least $2\pi$, so geodesics can be extended locally, and $d_\Sigma(p_0,\cdot)$ has no local maxima on $B_{c_0r_0/2}^d(p_0)\setminus\{p_0\}$. It follows that each metric sphere $S_r:=\partial B_r^d(p_0)$ with $0<r<c_0r_0/2$ is a Jordan curve. For $0<r_1<r_2<c_0r_0/2$, the radial projection $S_{r_2}\to S_{r_1}$ along shortest paths to $p_0$ is continuous, monotone, and surjective.

Take a fine cyclic partition $x_0,\dots,x_N=x_0$ of $S_{r_2}$ with $d_\Sigma(x_i,x_{i+1})<r_1/4$, let $\gamma_i$ be the unique $d_\Sigma$-shortest path from $p_0$ to $x_i$, and set $y_i:=\gamma_i(r_1)\in S_{r_1}$. Let $v_i$ be the last common point of $\gamma_i$ and $\gamma_{i+1}$, and let $T_i$ be the closed region bounded by $\gamma_i$, $\gamma_{i+1}$, and $[x_i,x_{i+1}]_{d_\Sigma}$. We show that $(T_i,d_{T_i})$ is globally $\CAT(-1)$.

If $v_i\ne p_0$, then $T_i$ consists of a $\CAT(-1)$ triangle $(v_i,x_i,x_{i+1})$ glued at $v_i$ to the stem $[p_0,v_i]$, and it is globally $\CAT(-1)$ by Reshetnyak gluing~\cite[Thm.~II.11.18]{BH99}. Suppose now that $v_i=p_0$. Since $d_\Sigma(x_i,x_{i+1})<2r_2$, Gauss--Bonnet on the simple triangle $T_i$ ($\Int T_i\subset\Sigma\setminus\{p_0\}$) gives $\angle_{T_i}(p_0)<\pi$, so no $d_{T_i}$-shortest path between points of $T_i\setminus\{p_0\}$ passes through $p_0$. For small $\delta\in(0,r_2/4)$, consider a $d_{T_i}$-shortest path joining $\gamma_i(\delta)$ to $\gamma_{i+1}(\delta)$, and let $\tilde\sigma_\delta\subset T_i\setminus\{p_0\}$ be its subarc from its last intersection with $\gamma_i$ to its first intersection with $\gamma_{i+1}$. Let $Q_\delta\subset T_i\setminus\{p_0\}$ be the compact simply connected polygon cut off by $\tilde\sigma_\delta$. If a $d_{T_i}$-shortest path leaves $Q_\delta$, its excursion can be replaced by a piece of $\tilde\sigma_\delta$ without increasing the length, so $d_{Q_\delta}=d_{T_i}|_{Q_\delta}$. Each $(Q_\delta,d_{T_i})$ is complete, simply connected, and locally $\CAT(-1)$, so it is globally $\CAT(-1)$ by Cartan--Hadamard~\cite[Thm.~II.4.1]{BH99}. Since $\bigcup_{\delta>0}Q_\delta=T_i\setminus\{p_0\}$, every geodesic triangle in $T_i\setminus\{p_0\}$ is $\CAT(-1)$, and by completion~\cite[Cor.~II.3.11]{BH99} the same is true of $(T_i,d_{T_i})$.

In both cases, monotonicity of comparison angles in $\CAT(-1)$ triangles~\cite[Prop.~II.1.7(4)]{BH99} implies
\[
\frac{\sinh\bigl(d_\Sigma(y_i,y_{i+1})/2\bigr)}{\sinh r_1}
\le\frac{\sinh\bigl(d_\Sigma(x_i,x_{i+1})/2\bigr)}{\sinh r_2}.
\]
Summing over $i=0,\dots,N-1$ and letting the mesh tend to $0$ (using $2\sinh(c/2)=c+O(c^3)$), we get $\len_d(S_{r_1})/\sinh r_1\le\len_d(S_{r_2})/\sinh r_2$, and in particular the limit $\alpha_\Sigma(p_0)\in[0,\infty]$ exists.

\emph{Step 3 (The inequality $\alpha_\Sigma(p_0)\ge\alpha_C$).}
The tangent cone $C_{p_0}(\Sigma)$ is a Euclidean cone of angle $\alpha_C$. Pick $N$ equally spaced points $z_0,\dots,z_N=z_0$ on $\partial B_1^{d_C}(0)$ with $\alpha_C/N<\pi/4$, $d_C(z_i,z_{i+1})=2\sin(\alpha_C/(2N))$, and ray angles $\alpha_0<\alpha_1<\dots<\alpha_{N-1}<\alpha_0+\theta_0$. For small $r>0$, consider a simple cyclic parameterization of the Jordan curve $S_r$ that winds once around $p_0$, and lift the angular coordinate along it to $\tilde\alpha\colon[0,1]\to\R$, starting from $\alpha_0$. Let $x_i(r)\in S_r$ be the point at the first hitting time $t_i:=\min\{t\in[0,1]:\tilde\alpha(t)=\alpha_i\}$. Then $t_0<t_1<\dots<t_{N-1}$ lie in strict cyclic order along $S_r$, and $r^{-1}x_i(r)\to z_i$ as $r\downarrow 0$ by Step~1. Hence
\[
\frac{\len_d(S_r)}{\sinh r}
\ge\frac{r}{\sinh r}\sum_{i=0}^{N-1}r^{-1}d_\Sigma\bigl(x_i(r),x_{i+1}(r)\bigr)
\longrightarrow 2N\sin\!\left(\frac{\alpha_C}{2N}\right).
\]
As $N\to\infty$, this proves $\alpha_\Sigma(p_0)\ge\alpha_C$.

\emph{Step 4 (The inequality $\alpha_\Sigma(p_0)\le\alpha_C$).}
Define the Lipschitz curve $c(\alpha):=e_\alpha/\sqrt{1-g(\alpha)^2}$ ($\alpha\in[0,\theta_0]$) in $W_{\theta_0}$ and its lifts $\Gamma_r(\alpha):=(rc(\alpha),f(rc(\alpha)))\in\Sigma$. Since $d_C(0,(c(\alpha),f_\infty(c(\alpha))))\equiv 1$, Step~1 implies that for any $\eps\in(0,1/2)$ and all sufficiently small $r>0$ we have $d_\Sigma(p_0,\Gamma_r(\alpha))\ge(1-\eps)r$ for all $\alpha\in[0,\theta_0]$. Hence $S_{(1-\eps)r}$ lies inside $\Gamma_r$. In any hyperbolic triangle $(O,x_1,x_2)$ with $r_1,r_2\ge R$ and $y_i$ at distance $R$ along $[O,x_i]$, we have $\cosh d(x_1,x_2)=\cosh(r_1-r_2)+\sinh r_1\sinh r_2(1-\cos\theta)\ge 1+\sinh^2 R(1-\cos\theta)=\cosh d(y_1,y_2)$. We apply this together with $\CAT(-1)$ comparison on each thin sector $T_i$ from Step~2 and conclude that $\len_d(S_{(1-\eps)r})\le\len_d(\Gamma_r)$.

The function $f_\infty(ue_\alpha)=ug(\alpha)$ is differentiable at $c(\alpha)$ for almost every $\alpha\in[0,\theta_0]$. By~\cite[Thm.~25.7]{Roc70} (or Lemma~\ref{lem:klein-len}(1) away from $0$), $(f_{1/r}\circ c)'(\alpha)\to(f_\infty\circ c)'(\alpha)$ almost everywhere, and $r^{-1}\len_d(\Gamma_r)\to\len_{d_C}(\Gamma_1)=\alpha_C$. Hence $(1-\eps)\alpha_\Sigma(p_0)\le\alpha_C$, and~\eqref{eq:bic-perim} follows as $\eps\downarrow 0$.
\end{proof}

\subsection{Supporting planes are spacelike}\label{sec:local-strict}
By Proposition~\ref{prop:radius-bound}, for every $\theta_0\in(0,\pi)$ there are cones in $\AdS^3_{\theta_0}$ that degenerate to a lightlike cone while $\alpha_C\to\pi$. The next theorem shows that this does not happen for a Cauchy surface in a spacetime $M\in\GH_{S,n,\theta}$.

\begin{theorem}\label{thm:strict-sp}
Let $M\in\GH_{S,n,\theta}$ with $\theta\in(0,\pi)^n$ and $\chi(S,\theta)<0$, and let $\Sigma\subset M$ be any closed achronal locally future-convex Cauchy surface. Then $\Sigma$ admits no timelike or lightlike supporting plane at any point $x\in\Sigma$, on or off the particles. In particular, the subdifferential $G(p_j)\subset\Hy^2$ is compact at every $p_j\in P$ and $\alpha_\Sigma(p_j)<\infty$. By time reversal, the same holds for past-convex Cauchy surfaces.
\end{theorem}

\begin{proof}
\emph{Step 1 (No timelike supporting plane).}
If $x\in\Sigma\setminus\Sing$, center a regular Klein chart at $x=I$. The open future cone $I^+(x)\subset J^+(\Sigma)$ meets both sides of any timelike plane through $x$, so no timelike plane can support $J^+(\Sigma)$. Suppose instead that $x\in\Sigma\cap L_j$ and that $p=\|p\|e_{\alpha_0}\in G(p_j)$ ($\|p\|>1$) supports $C_x(\Sigma)=\{t=rg(\alpha)\}$ at some ray $\alpha_1$, that is, $p\cdot e_{\alpha_1}=g(\alpha_1)$. Achronality gives $|f(ue_\alpha)|\le u$, so the radial right derivative satisfies $|g|\le 1$ and $g''+g=\mu\ge 0$. The Green's function representation and the Harnack inequality of Proposition~\ref{prop:gb-particle}(3) use only this, and not strict spacelikeness. Hence $g(\alpha_1)\ge 0$ and $|\alpha_0-\alpha_1|\le\pi/2<\pi$. By inequality~\eqref{eq:var-param}, $g(\alpha_0)\ge p\cdot e_{\alpha_0}=\|p\|>1$. Along the ray $\alpha_0\bmod\theta_j$ in $W_{\theta_j}$, the function $s\mapsto f(se_{\alpha_0})$ is convex with $f(0)=0$ and right derivative $g(\alpha_0)$, so $f(se_{\alpha_0})\ge sg(\alpha_0)\ge\|p\|s>s$ for all small $s>0$. The point $(se_{\alpha_0},f(se_{\alpha_0}))\in\Sigma\cap I^+(x)$ then lies along a timelike geodesic in the regular half-plane $\{\alpha=\alpha_0\}$, which contradicts the achronality of $\Sigma$.

\emph{Step 2 (A time function along null vectors).}
Let $\ct\colon M\to(0,\pi)$ be the cosmological time of $M$~\cite[\S4]{CS20}, the distance to the past singularity $\partial_{\mathrm{past}}M$, and let $\ct^+\colon M\to(0,\pi)$ be the reverse cosmological time, the distance to $\partial_{\mathrm{fut}}M$. By~\cite[Lem.~9.1]{BS09}, $M=U_-\cup U_+$, where $U_-:=I^-(\partial_+\CC(M))$ and $U_+:=I^+(\partial_-\CC(M))$. In the Fuchsian case, $M=(-\pi/2,\pi/2)\times H_0$ has the global smooth time $t=\ct-\pi/2=\pi/2-\ct^+$. In the non-Fuchsian case $\partial_+\CC(M)\cap\partial_-\CC(M)=\emptyset$, so $\{U_-,U_+\}$ is an open cover of $M$. On $U_-$, $\ct(x)=\pi/2-d(x,\partial_+\CC(M))$ is $C^{1,1}$~\cite[Lem.~4.3(4)]{BS09} with unit future-directed maximizing velocity $T_-(x)=-\nabla\ct(x)$. By~\cite[Lem.~5.4]{BS09}, $\partial_\pm\CC(M)$ are flat, horizontal and orthogonal to $L_j$ inside a collar of radius $v_0$ around $L_j$. In warped coordinates~\eqref{eq:warped} centered at $\partial_+\CC(M)\cap L_j$ ($t_+=0$) we have, near $\Sing$, $\ct=t+\pi/2$ on $U_-$ and $-\ct^+=t-t_--\pi/2$ on $U_+$; the second function is shifted by the constant $-t_-$ and still has differential $dt$. Fix an auxiliary Riemannian metric $g_{\Riem}$ on $M$ that coincides with $dt^2+\cos^2 t\,(dr^2+\sinh^2 r\,d\alpha^2)$ inside the $v_0/2$-collars of $L_j$, and define the continuous Cauchy time function
\[
\tau(x):=\ct(x)-\ct^+(x)\colon M\longrightarrow(-\pi,\pi).
\]
Both $\ct$ and $-\ct^+$ are non-decreasing along every future causal curve in $M$. Let $K\subset M$ be compact. On $K\cap U_-$ we have $d(\ct)(v)=-g(T_-(x),v)\ge c_1\|v\|_{\Riem}$ for every future null vector $v$ (in the particle collars, $dt(v)=\frac{1}{\sqrt{2}}\|v\|_{\Riem}$), while $-\ct^+$ is non-decreasing. On $K\cap U_+$ we have $d(-\ct^+)(v)=-g(T_+(x),v)\ge c_2\|v\|_{\Riem}$, while $\ct$ is non-decreasing. To make the constants uniform, choose a compact cover $K=K_-\cup K_+$ with $K_\pm\subset U_\pm$, and set $c_K:=\min(c_1,c_2)>0$. Then, along every future-directed null geodesic $\gamma_+([0,\tau_*))\subset K\setminus\Sing$,
\begin{equation}\label{eq:null-len}
\len_{g_{\Riem}}\bigl(\gamma_+([0,\tau_*))\bigr)\le\frac{\max_K\tau-\min_K\tau}{c_K}<\infty.
\end{equation}

\emph{Step 3 (No lightlike supporting plane).}
Suppose for contradiction that $\Sigma$ admits a lightlike supporting plane $\Pi$ at some $x\in\Sigma$. We first construct a non-trivial future null segment in $\Sigma$.

If $x\in\Sigma\setminus\Sing$, center a Klein chart at $x=I$. In it $\Pi=\{z_3=az_1+bz_2\}$, where $a^2+b^2=1$, and $\Sigma$ is the graph of a function $f$ with $f(0)=0$ and $f(z)\ge az_1+bz_2$. Along the future null ray $\gamma_+(s):=(as,bs,s)$ ($s\in(0,\eps]$), convexity gives $f(as,bs)\ge s$ and achronality gives $f(as,bs)\le s$. Therefore $\gamma_+([0,\eps])\subset\Sigma$.

If $x\in\Sigma\cap L_j$, let $p=e_{\alpha_0}\in G(p_j)$ ($\|p\|=1$) support $C_x(\Sigma)$ at some ray $\alpha_1$. As in Step~1, we have $|\alpha_0-\alpha_1|\le\pi/2$ by Harnack's inequality and $g(\alpha_0)\ge p\cdot e_{\alpha_0}=1$ by~\eqref{eq:var-param}. Convexity along the ray $\alpha_0\bmod\theta_j$ in $W_{\theta_j}$ then implies $f(se_{\alpha_0})\ge sg(\alpha_0)\ge s$ for $s\in(0,\eps]$, while $f(se_{\alpha_0})\le s$ by achronality. Hence $\gamma_+(s):=(se_{\alpha_0},s)$ ($s\in(0,\eps]$), which lies in $M\setminus\Sing$, satisfies $\gamma_+([0,\eps])\subset\Sigma$.

Let $\gamma_+\colon[0,T)\to M\setminus\Sing$ be the maximal forward extension of $\gamma_+$ as a null geodesic in $M\setminus\Sing$, and set $\tau_*:=\sup\{s\in[0,T):\gamma_+([0,s])\subset\Sigma\}\ge\eps>0$. We apply~\eqref{eq:null-len} to the compact set $K=\Sigma$. It shows that $\gamma_+([0,\tau_*))$ has finite $g_{\Riem}$-arclength, so $\gamma_+(s)$ converges as $s\uparrow\tau_*$ to a unique limit endpoint $z:=\lim_{s\uparrow\tau_*}\gamma_+(s)\in\Sigma$.

If $z\in\Sigma\setminus\Sing$, center a Klein chart at $z=I$ so that $\gamma_+(\tau_*+s)=(s,0,s)$ for $s\in[-\delta,0]$. The one-variable convex function $h(s):=f(s,0)$ satisfies $h(s)=s$ on $[-\delta,0]$. On $[0,\delta]$ we have $h(s)\ge s$ by convexity and $h(s)\le s$ by achronality, so $h(s)=s$ there. This extends $\gamma_+$ inside $\Sigma$ past $\tau_*$ and contradicts the maximality of $\tau_*$.

If $z\in\Sigma\cap L_k$, center Klein coordinates on the wedge $W_{\theta_k}$ at $z=I$. Since $\gamma_+(s)$ approaches $I$ from the past along a null ray at angle $\alpha_1$, for small $r_0>0$ the point $q:=\gamma_+(\tau_*-\delta)\in\Sigma$ and its glued copy $R_{\theta_k}(q)$ are represented by the $\SL_2(\R)$ matrices
\[
X_1=I+r_0(\cos\alpha_1 E_1+\sin\alpha_1 E_2)-r_0 E_0,
\qquad
X_2=I+r_0\bigl(\cos(\alpha_1+\theta_k)E_1+\sin(\alpha_1+\theta_k)E_2\bigr)-r_0 E_0,
\]
with $\langle X_1,X_2\rangle_{2,2}=-1-2r_0^2\sin^2(\theta_k/2)<-1$. Since $\theta_k\in(0,\pi)$, the open angular sector $S_{\alpha_1}:=\{r\in(0,r_1),\ \alpha\in(\alpha_1,\alpha_1+\theta_k)\}\subset M\setminus\Sing$ (in horizontal Klein polar coordinates $(r,\alpha)$) is a convex open subset of $\R^2$. Over this sector $\Sigma$ is the graph $z_3=f(z_1,z_2)$ of a Euclidean convex function that is continuous up to the boundary rays $\alpha=\alpha_1,\alpha_1+\theta_k$. The $\AdS^3$ geodesic segment $\sigma(s)=(1-s)q+sR_{\theta_k}(q)$ ($s\in(0,1)$) stays strictly inside $S_{\alpha_1}$. Its minimum Klein radius is $r_0\cos(\theta_k/2)>0$, and its Klein denominator is $1+4s(1-s)r_0^2\sin^2(\theta_k/2)\ge 1$. Convexity of $f$ on $S_{\alpha_1}$ gives $f(\sigma(\frac{1}{2}))\le\frac{1}{2}f(\sigma(0))+\frac{1}{2}f(\sigma(1))=-r_0$. The point $q_{\mathrm{mid}}:=X(\sigma_1(\frac{1}{2}),\sigma_2(\frac{1}{2}),f(\sigma(\frac{1}{2})))\in\Sigma$ has horizontal Klein radius $r(q_{\mathrm{mid}})=r_0\cos(\theta_k/2)$ and $z_3(q_{\mathrm{mid}})\le -r_0<0$, so
\[
-\langle q_{\mathrm{mid}},I\rangle_{2,2}=\rho(q_{\mathrm{mid}})=\frac{1}{\sqrt{1+z_3(q_{\mathrm{mid}})^2-r(q_{\mathrm{mid}})^2}}\le\frac{1}{\sqrt{1+r_0^2\sin^2(\theta_k/2)}}<1.
\]
Set $\tau=\arccos(\rho(q_{\mathrm{mid}}))\in(0,\pi/2)$. The future timelike $\AdS^3$ geodesic $s\in[0,\tau]\mapsto\frac{\sin(\tau-s)}{\sin\tau}q_{\mathrm{mid}}+\frac{\sin s}{\sin\tau}I$ stays in the open regular sector $\{\alpha=\alpha_1+\theta_k/2\}\subset M\setminus\Sing$ on $[0,\tau)$ and joins $q_{\mathrm{mid}}\in\Sigma$ to $z=I\in\Sigma$. This contradicts the achronality of $\Sigma$.
\end{proof}
\space
\section{Global rigidity}\label{sec:bv}

In this section $\theta=(\theta_1,\dots,\theta_n)$ may be any element of $(0,2\pi)^n$ with $\chi(S,\theta)<0$. Let $M_1$ and $M_2$ be convex GHMC $\AdS^3$ spacetimes with particles of angles $\theta$, and let $\Sigma_1\subset M_1$ and $\Sigma_2\subset M_2$ be marked isometric future-convex spacelike Cauchy surfaces whose subdifferentials $G_i(p_j)\subset\Hy^2$ are compact at every $p_j\in P$. If $\theta\in(0,\pi)^n$, the last condition is automatic by Theorem~\ref{thm:strict-sp}. We prove that if $M_1$ and $M_2$ have the same left holonomy, then there is a marked isometry from $M_1$ to $M_2$ that carries $\Sigma_1$ to $\Sigma_2$.

The local identities and the two distributional identities below follow~\cite[Sections~2--4]{Tom26}, which treats closed surfaces without particles. For closed surfaces in flat spacetimes the divergence identity is~\cite[Lemmas~4.1 and~4.2]{TomG}. We include the proofs because $S^\circ$ is not compact and the holonomy may be indiscrete. The bounds near $P$, the cutoff argument at the particles, and the proof that the centralizer is trivial are specific to the case with particles.

\subsection{Local identities}\label{sec:bv-klein}
Let $\varphi\colon U\to\SL_2(\R)$ be a smooth map on an open domain $U\subset\R^2$, and define its right Maurer--Cartan $1$-form $\alpha:=d\varphi\cdot\varphi^{-1}\in\Omega^1(U,\sltwo)$.

\begin{lemma}\label{lem:mc-gauss}
Let $\varphi\colon U\to\SL_2(\R)$ be smooth.
\begin{enumerate}[label=(\arabic*)]
\item For all commuting smooth tangent vector fields $u,v$ on $U$,
\begin{equation}\label{eq:mc}
d\alpha(u,v)=u(\alpha(v))-v(\alpha(u))=[\alpha(u),\alpha(v)]=2\bigl(\alpha(u)\times_{2,1}\alpha(v)\bigr).
\end{equation}
\item For any smooth tangent vector field $W=\xi\varphi$ along $\varphi$ ($\xi\colon U\to\sltwo$), the ambient Levi-Civita connection satisfies
\begin{equation}\label{eq:amb-conn}
\bigl(\bar\nabla_v(\xi\varphi)\bigr)\cdot\varphi^{-1}=\partial_v\xi+\xi\times_{2,1}\alpha(v).
\end{equation}
\item Suppose $\varphi$ is a smooth future-convex spacelike immersion with future unit timelike normal $n\in T_\varphi\SL_2(\R)$ ($\langle n,\varphi\rangle_{2,2}=0$, $\langle n,n\rangle_{2,2}=-1$, $\langle n,E_0\varphi\rangle_{2,2}<0$) and right-translated Gauss map $G^R:=n\varphi^{-1}\colon U\to\Hy^2\subset\sltwo$. Let $A\ge 0$ be the shape operator defined by $\bar\nabla_v n=d\varphi(Av)$, so that $\II(u,v)=\langle d\varphi(Au),d\varphi(v)\rangle=-\langle\bar\nabla_u d\varphi(v),n\rangle\ge 0$ and $K_d=-1-\det A\le -1$. Choose the surface orientation so that $\det(G^R,\alpha(e_1),\alpha(e_2))=+1$ for every positively oriented $d$-orthonormal frame $(e_1,e_2)$, and let $J$ be the $90^\circ$ rotation $Je_1=e_2$, $Je_2=-e_1$. Then
\begin{equation}\label{eq:gauss-deriv}
G^R\times_{2,1}\alpha(v)=\alpha(Jv),
\qquad
\partial_v G^R=\alpha\bigl((A-J)v\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Differentiating $\varphi\varphi^{-1}=I$ gives $\partial_u(\varphi^{-1})=-\varphi^{-1}\alpha(u)$, so
\[
u(\alpha(v))-v(\alpha(u))=(\partial_u\partial_v\varphi)\varphi^{-1}-\alpha(v)\alpha(u)-(\partial_v\partial_u\varphi)\varphi^{-1}+\alpha(u)\alpha(v)=[\alpha(u),\alpha(v)],
\]
and~\eqref{eq:mc} follows from~\eqref{eq:sl2-prod}.

(2) Since $\SL_2(\R)=\{\langle X,X\rangle_{2,2}=-1\}$ is umbilical in $\Mtwo\cong\R^{2,2}$, $\bar\nabla_v W$ is the projection of $\partial_v W$ onto $\varphi^\perp$. Right multiplication by $\varphi^{-1}$ turns this into the projection of $(\partial_v(\xi\varphi))\varphi^{-1}=\partial_v\xi+\xi\alpha(v)$ onto $I^\perp=\sltwo$. By~\eqref{eq:sl2-prod}, the $\sltwo$-part is $\partial_v\xi+\xi\times_{2,1}\alpha(v)$.

(3) In any positively oriented $d$-orthonormal frame $(e_1,e_2)$, $(G^R,\alpha(e_1),\alpha(e_2))$ is a positively oriented orthonormal basis of $\sltwo$. Therefore $G^R\times_{2,1}\alpha(e_1)=\alpha(e_2)$ and $G^R\times_{2,1}\alpha(e_2)=-\alpha(e_1)$, that is, $G^R\times_{2,1}\alpha(v)=\alpha(Jv)$. We now apply~\eqref{eq:amb-conn} to $n=G^R\varphi$ and find $\alpha(Av)=(\bar\nabla_v n)\varphi^{-1}=\partial_v G^R+\alpha(Jv)$, which proves~\eqref{eq:gauss-deriv}.
\end{proof}

Consider a regular point $p_0\in\Sigma\setminus\Sing$ of a future-convex strictly spacelike surface $\Sigma\subset M$. We use a local regular affine Klein chart~\eqref{eq:klein} over $B_{2r_0}(0)\subset B_{1/2}(0)$, normalized so that $p_0=I$ and $H_0=\{z_3=0\}$ is a supporting plane, and write $v_z:=z_1E_1+z_2E_2+z_3E_0\in\sltwo$. On $B_{1/2}(0)\times\R$ the vertical lines satisfy $\langle(\partial_{z_3}X)X^{-1},(\partial_{z_3}X)X^{-1}\rangle=\rho^4(-1+z_1^2+z_2^2)\le-\frac{3}{4}\rho^4<0$ with positive $E_0$-component $+\rho^2$, so they are strictly future timelike. On $D:=B_{r_0}(0)$ ($\overline D\subset B_{2r_0}(0)$), $\Sigma$ is a Euclidean convex graph $z_3=f_1(z_1,z_2)$ with $f_1(0)=0$ and $0\in\partial f_1(0)$. By~\cite[Thm.~24.7]{Roc70} and strict spacelikeness, $\{(z,f_1(z),p):z\in\overline D,\ p\in\partial f_1(z)\}$ lies in a compact subset $K_{\spdom}$ of the open set $U_{\spdom}:=\{(z,z_3,p)\in B_{1/2}(0)\times\R\times\R^2:g_1(z,z_3,p)>0\}$ of strictly spacelike jets. Hence $f_1$ is Lipschitz on $D$, $p=(p_1,p_2):=\nabla f_1\in\BV_{\mathrm{loc}}(D,\R^2)\cap L^\infty$, and $\varphi_1(z):=X(z,f_1(z))$ is uniformly bi-Lipschitz to $d$ on $D$.

At any $(z,z_3,p)\in U_{\spdom}$, set $u_a:=E_a+p_a E_0$ for $a=1,2$ and $T(v):=\rho^2(v-v\times_{2,1}v_z)$, so that $\det T=\rho^4>0$. Differentiating~\eqref{eq:klein}, we obtain the following smooth algebraic functions on $U_{\spdom}$. The right-translated derivatives of $X$ in the directions $\partial_{z_a}+p_a\partial_{z_3}$ are
\begin{equation}\label{eq:alpha-klein}
\alpha_a(z,z_3,p):=(\partial_a X)X^{-1}=T(u_a)=\rho^2\bigl(u_a-u_a\times_{2,1}v_z\bigr)\in\sltwo
\qquad(a=1,2).
\end{equation}
The metric is $(g_1)_{ab}:=\langle\alpha_a,\alpha_b\rangle_{\sltwo}$. The right-translated future unit normal is $G_1^R(z,z_3,p):=-(\alpha_1\times_{2,1}\alpha_2)/\sqrt{\det g_1}\in\Hy^2$, since $\langle T(E_0),G_1^R\rangle=-\rho^4/\sqrt{\det g_1}<0$. With $n_1:=G_1^R X$, we also define the positive scalar
\begin{equation}\label{eq:lambda-klein}
\lambda_1(z,z_3,p):=-\rho(z,z_3)\langle E_0,n_1(z,z_3,p)\rangle_{2,2}=\frac{\rho^4}{\sqrt{\det g_1}},
\end{equation}
and the $\sltwo$-valued vector densities
\begin{equation}\label{eq:W-klein}
W_1^a(z,z_3,p):=\sqrt{\det g_1}\sum_{b=1}^2 (g_1^{-1})^{ab}\,\alpha_b(z,z_3,p)
\qquad(a=1,2).
\end{equation}

\begin{proposition}\label{prop:klein-id}
Let $U_{\spdom}\subset B_{1/2}(0)\times\R\times\R^2$ be the domain of strictly spacelike jets defined above.
\begin{enumerate}[label=(\arabic*)]
\item Throughout $U_{\spdom}$, $\lambda_1(z,z_3,p)=-\langle\partial_{z_3}X,n_1\rangle_{2,2}\ge\rho^2\sqrt{1-z_1^2-z_2^2}>0$. For any smooth strictly spacelike graph $z_3=f_1(z_1,z_2)$,
\begin{equation}\label{eq:ii-klein}
\II_1(\partial_a,\partial_b)=\lambda_1(z,f_1,p)\,\partial_a\partial_b f_1
\qquad(a,b\in\{1,2\}).
\end{equation}
\item On all of $U_{\spdom}$,
\begin{equation}\label{eq:W-expl}
(\partial_{z_1}+p_1\partial_{z_3})W_1^1+(\partial_{z_2}+p_2\partial_{z_3})W_1^2\equiv 0.
\end{equation}
\item For any strictly spacelike convex graph $z_3=f_1(z_1,z_2)$ on $D\subset B_{1/2}(0)$, we have $W_1^a(z,f_1(z),p(z))\in\BV_{\mathrm{loc}}(D,\sltwo)\cap L^\infty$, and as $\sltwo$-valued Radon measures on $D$,
\begin{equation}\label{eq:W-div}
\partial_1 W_1^1+\partial_2 W_1^2
=G_1^R\,H_1^{\diff}+2\sinh\!\left(\frac{\theta_1}{2}\right)\bar n_1^R\,d\Haus^1_d\llcorner J_1,
\end{equation}
where $H_1^{\diff}:=\sqrt{\det g_1}\,\lambda_1\tr(g_1^{-1}\widetilde D^2 f_1)\ge 0$ ($\widetilde D=D^{\ac}+D^c$), $J_1:=J_{\nabla f_1}$ is the countably $1$-rectifiable jump set of $p=\nabla f_1$, $\theta_1:=d_{\Hy^2}(n_1^+,n_1^-)>0$ is the exterior hyperbolic dihedral angle across $J_1$, and $\bar n_1^R:=(n_1^++n_1^-)/(2\cosh(\theta_1/2))\in\Hy^2$.
\item In a regular Klein chart $E\subset B_{1/2}(0)$ for $\Sigma_2$, the normal $\widetilde G_2^R$ satisfies on all of $U_{\spdom}$
\begin{equation}\label{eq:G2-deriv}
(\partial_{y_b}+q_b\partial_{y_3})\widetilde G_2^R=-\widetilde G_2^R\times_{2,1}\alpha_2(\partial_{y_b}),
\qquad
\frac{\partial\widetilde G_2^R}{\partial q_d}=\lambda_2(y,y_3,q)\sum_{c=1}^2(g_2^{-1})^{cd}\alpha_2(\partial_{y_c}).
\end{equation}
Furthermore, for any strictly spacelike convex graph $\varphi_1\colon D\to\SL_2(\R)$, the distributional exterior derivative satisfies
\begin{equation}\label{eq:mc-dist}
\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1)
=\bigl[\alpha_1(\partial_1),\alpha_1(\partial_2)\bigr]\,\Leb^2\in L^\infty_{\mathrm{loc}}(D,\sltwo)\cdot\Leb^2,
\end{equation}
so the jump and Cantor parts of $\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1)$ vanish on $D$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} Differentiating $X=\rho Z$ gives $\partial_{z_3}X=(\partial_{z_3}\rho)Z+\rho E_0$. Since $\langle Z,n_1\rangle_{2,2}=0$, we have $-\langle\partial_{z_3}X,n_1\rangle_{2,2}=-\rho\langle E_0,n_1\rangle_{2,2}=\lambda_1$, and $\lambda_1\ge\rho^2\sqrt{1-z_1^2-z_2^2}>0$ by the reverse Cauchy--Schwarz inequality. For a smooth graph $\varphi_1=\rho Z$, both $Z$ and $\partial_c Z$ are orthogonal to $n_1$, so $\II_1(\partial_a,\partial_b)=-\langle\partial_a\partial_b\varphi_1,n_1\rangle_{2,2}=-\rho(\partial_a\partial_b f_1)\langle E_0,n_1\rangle_{2,2}=\lambda_1\partial_a\partial_b f_1$.

\emph{(2)} On any smooth spacelike immersion $\varphi\colon D\to\SL_2(\R)$,
\[
\sum_{a=1}^2\bar\nabla_{\partial_a}\!\Bigl(\sqrt{\det g}\sum_{b=1}^2 g^{ab}\partial_b\varphi\Bigr)=\sqrt{\det g}\,Hn.
\]
Multiplying on the right by $\varphi^{-1}$ and applying~\eqref{eq:amb-conn}, we get $\sum_a(\partial_a W^a+W^a\times_{2,1}\alpha_a)=\sqrt{\det g}\,HG^R$. The sum of cross products vanishes, because $g^{ab}$ is symmetric and $\alpha_b\times_{2,1}\alpha_a$ is skew-symmetric, and what remains is $\partial_1 W^1+\partial_2 W^2=\sqrt{\det g}\,HG^R$. Evaluating on the affine graph $f_{\aff}(z)=z_{3,0}+p_0\cdot(z-z_0)$ ($H_{\aff}\equiv 0$) at $(z_0,z_{3,0},p_0)$, we obtain~\eqref{eq:W-expl}.

\emph{(4), first part.} Along any smooth graph $y_3=f_2(y)$ in $E$, we compare~\eqref{eq:gauss-deriv} with~\eqref{eq:ii-klein} and the chain rule:
\[
(\partial_{y_b}+q_b\partial_{y_3})\widetilde G_2^R+\sum_{d=1}^2\frac{\partial\widetilde G_2^R}{\partial q_d}\partial_{y_b}q_d
=-\widetilde G_2^R\times_{2,1}\alpha_2(\partial_{y_b})+\lambda_2\sum_{c,d=1}^2(g_2^{-1})^{cd}\alpha_2(\partial_{y_c})\partial_{y_b}q_d.
\]
The identities~\eqref{eq:G2-deriv} follow by evaluating first on an affine graph ($\partial_{y_b}q_d=0$) and then on $f_2(y)=y_{3,0}+q_0\cdot(y-y_0)+\frac{1}{2}(y_d-y_{0,d})^2$.

\emph{(3)} For smooth graphs with any symmetric Hessian $S_{ab}=\partial_a\partial_b f_1$, the identities~\eqref{eq:ii-klein},~\eqref{eq:W-expl}, and $\partial_1 W_1^1+\partial_2 W_1^2=\sqrt{\det g_1}\,H_1 G_1^R$ imply $\sum_{a,b}(\partial W_1^a/\partial p_b)S_{ab}=\sqrt{\det g_1}\,\lambda_1\tr(g_1^{-1}S)\,G_1^R$. We extend $W_1^a$ smoothly, with compact support, outside a neighborhood of $K_{\spdom}$ and apply Vol'pert's chain rule~\cite[Thm.~3.96]{AFP00} to $z\mapsto(z,f_1(z))$ and $p=\nabla f_1\in\BV_{\mathrm{loc}}\cap L^\infty$, whose diffuse derivative $\widetilde Dp=\widetilde D^2 f_1\ge 0$ is symmetric. The explicit $(z,z_3)$-terms cancel by~\eqref{eq:W-expl}, and we are left with $\tilde\partial_1 W_1^1+\tilde\partial_2 W_1^2=G_1^R H_1^{\diff}$.

Consider now the jump part. At $\Haus^1$-almost every $x_0\in J_1$, rotate $(z_1,z_2)$ by $\SO(2)$ so that the unit normal from $-$ to $+$ is $\nu_J=(1,0)$ and the oriented tangent is $T_E=(0,1)$. Since $f_1$ is continuous, $p_2^+=p_2^-$, and hence $\alpha_1(\partial_2)^+=\alpha_1(\partial_2)^-=:\lambda_J t_1$ with $\lambda_J:=\sqrt{(g_1^\pm)_{22}}>0$ and $\langle t_1,t_1\rangle=1$. At $\Haus^1$-almost every $x_0\in J_1$, $\partial f_1(x_0)$ is a one-dimensional segment orthogonal to $T_E$. Inequality~\eqref{eq:comp-sq} from Lemma~\ref{lem:klein-len}(2) (with $f_k\equiv f_1$) then ensures that no nearby curve shortens the intrinsic metric derivative below $\lambda_J$ along $J_1$, so $d\Haus^1_d=\lambda_J\,d\Haus^1_E$. On each side $\pm$, the vector $\nu_d^\pm:=(\sqrt{\det g_1^\pm}/\lambda_J)[(g_1^\pm)^{-1}]^{1b}\partial_b$ is the intrinsic $g_1^\pm$-unit conormal pointing from $-$ to $+$, and $u_\perp^\pm:=\alpha_1(\nu_d^\pm)$ satisfies
\begin{equation}\label{eq:W-conorm}
\frac{W_1^1(x_0^\pm)}{\lambda_J}=u_\perp^\pm.
\end{equation}
Both $(n_1^\pm,u_\perp^\pm,t_1)$ are positively oriented orthonormal frames of $\sltwo$ with the same vector $t_1$. By convexity $p_1^+>p_1^-$. By~\eqref{eq:G2-deriv} ($\partial G_1^R/\partial p_1=(\lambda_1\lambda_J/\sqrt{\det g_1})u_\perp$ with $\lambda_1>0$), increasing $p_1$ from $p_1^-$ to $p_1^+$ boosts $G_1^R$ in the $+u_\perp$ direction by $\theta_1=d_{\Hy^2}(n_1^+,n_1^-)>0$. Setting $\bar u_\perp:=(u_\perp^++u_\perp^-)/(2\cosh(\theta_1/2))$, we have
\begin{equation}\label{eq:boost-jump}
n_1^\pm=\cosh\frac{\theta_1}{2}\,\bar n_1^R\pm\sinh\frac{\theta_1}{2}\,\bar u_\perp,
\qquad
u_\perp^\pm=\pm\sinh\frac{\theta_1}{2}\,\bar n_1^R+\cosh\frac{\theta_1}{2}\,\bar u_\perp.
\end{equation}
The $\BV$ jump formula~\cite[Thm.~3.77]{AFP00} then gives
\[
\bigl(W_1^1(x_0^+)-W_1^1(x_0^-)\bigr)\,d\Haus^1_E\llcorner J_1
=\lambda_J(u_\perp^+-u_\perp^-)\,d\Haus^1_E\llcorner J_1
=2\sinh\!\left(\frac{\theta_1}{2}\right)\bar n_1^R\,d\Haus^1_d\llcorner J_1,
\]
which proves~\eqref{eq:W-div}.

\emph{(4), second part.} Let $U\Subset D$. The smooth mollifications $\varphi_1^\eps:=\varphi_1*\rho_\eps\in C^\infty(\overline U,\GL_2(\R))$ satisfy $\varphi_1^\eps\to\varphi_1$ and $(\varphi_1^\eps)^{-1}\to\varphi_1^{-1}$ uniformly. The forms $\alpha_b^\eps:=(\partial_b\varphi_1^\eps)(\varphi_1^\eps)^{-1}$ converge to $\alpha_1(\partial_b)$ in $L^2(U)$ with a uniform $L^\infty$ bound, and $\partial_1\alpha_2^\eps-\partial_2\alpha_1^\eps=[\alpha_1^\eps,\alpha_2^\eps]$ by~\eqref{eq:mc}. We test against $\eta\in C^\infty_c(U)$ and let $\eps\downarrow 0$ to obtain~\eqref{eq:mc-dist}.
\end{proof}

\subsection{Lifts to \texorpdfstring{$\SL_2(\R)$}{SL2(R)} and a bound near the particles}\label{sec:bv-lift}
Let $\widetilde{S^\circ}$ be the universal cover of $S^\circ$ with the lifted metric $\tilde d$. Suppose that $M_1$ and $M_2$ have the same left holonomy $\bar\rho_L\colon\Gamma\to\PSL_2(\R)$ after conjugating $M_2$ on the left in $\PSL_2(\R)_L$.

Since $n\ge 1$, the group $\Gamma$ is free, and $\bar\rho_L$ lifts to a homomorphism $\rho_L\colon\Gamma\to\SL_2(\R)$. Choose continuous developing lifts $\varphi_1,\varphi_2\colon(\widetilde{S^\circ},\tilde d)\to\SL_2(\R)$ of the marked orientation-preserving isometric embeddings $\Sigma_1\setminus P$ and $\Sigma_2\setminus P$. For each $\gamma\in\Gamma$ and $i\in\{1,2\}$ the continuous map $x\mapsto\varphi_i(\gamma x)^{-1}\rho_L(\gamma)\varphi_i(x)$ is locally constant on the connected space $\widetilde{S^\circ}$. This defines homomorphisms $\rho_{R,i}\colon\Gamma\to\SL_2(\R)$ such that
\begin{equation}\label{eq:equiv}
\varphi_i(\gamma x)=\rho_L(\gamma)\,\varphi_i(x)\,\rho_{R,i}(\gamma)^{-1}
\qquad(\gamma\in\Gamma,\ x\in\widetilde{S^\circ},\ i=1,2).
\end{equation}
At $\Haus^2_d$-almost every $x\in\widetilde{S^\circ}$, form $\alpha_i:=d\varphi_i\cdot\varphi_i^{-1}$ and $G_i^R:=n_i\varphi_i^{-1}\colon\widetilde{S^\circ}\to\Hy^2\subset\sltwo$, and set
\begin{equation}\label{eq:omega-def}
\omega_{12}(v):=-\langle\alpha_1(v),G_2^R(x)\rangle_{\sltwo},
\qquad
\omega_{21}(v):=-\langle\alpha_2(v),G_1^R(x)\rangle_{\sltwo},
\qquad
\omega:=\omega_{12}+\omega_{21}.
\end{equation}
By~\eqref{eq:equiv}, $\alpha_i(\gamma_*v)=\Ad(\rho_L(\gamma))\alpha_i(v)$ and $G_j^R(\gamma x)=\Ad(\rho_L(\gamma))G_j^R(x)$, so both right holonomies $\rho_{R,1}$ and $\rho_{R,2}$ cancel. Since $\Ad(\rho_L(\gamma))\in\SO_0(\sltwo)$, the $1$-forms $\omega_{12}$, $\omega_{21}$, and $\omega$ descend to $\BV_{\mathrm{loc}}\cap L^\infty_{\mathrm{loc}}$ $1$-forms on $S^\circ$.

Now fix $p_j\in P$ and let $\gamma_j\in\Gamma$ be a peripheral loop going once around $p_j$, bounding a small punctured disk $U_j^\circ=B_{r_0}(p_j)\setminus\{p_j\}$. By~\cite[Rem.~6.1]{BS09}, $\rho_L(\gamma_j)=\pm\exp(\frac{\theta_j}{2}q_j)$ for a unique axis $q_j\in\Hy^2\subset\sltwo$. This axis is the same for both surfaces, since it depends only on $\rho_L(\gamma_j)$. Choose a connected lift $\widetilde{U_j^\circ}\subset\widetilde{S^\circ}$ stabilized by $\langle\gamma_j\rangle$ and a fundamental sector $W_j\subset\widetilde{U_j^\circ}$ around $p_j$. In $M_i$, $\varphi_i$ extends continuously to the particle point $X_i:=\varphi_i(p_j)\in\tilde L_{j,i}\subset\SL_2(\R)$, which is fixed by $(\rho_L(\gamma_j),\rho_{R,i}(\gamma_j))$:
\[
\rho_L(\gamma_j)X_i\rho_{R,i}(\gamma_j)^{-1}=X_i
\implies
\rho_{R,i}(\gamma_j)=X_i^{-1}\rho_L(\gamma_j)X_i=\pm\exp\!\left(\frac{\theta_j}{2}\,X_i^{-1}q_j X_i\right).
\]
Thus the future unit tangent to $\tilde L_{j,i}$ at $X_i$ is $V_{j,i}=q_j X_i$, and the right-translated axis of the particle is
\begin{equation}\label{eq:shared-axis}
V_{j,i}X_i^{-1}=q_j\in\Hy^2
\qquad\text{for both }i=1\text{ and }i=2.
\end{equation}
The sets $G_i(p_j)\subset\Hy^2$ are compact, and Proposition~\ref{prop:bic-perim}(1) holds for all $\theta_j\in(0,2\pi)$. After shrinking $r_0>0$, there are $R_{j,1},R_{j,2}<\infty$ with $G_i^R(W_j)\subset\overline B_{R_{j,i}}^{\Hy^2}(q_j)$ for $i=1,2$. Since $\Ad(\rho_L(\gamma_j))$ is the hyperbolic rotation by $\theta_j$ around $q_j$, it preserves $\overline B_{R_{j,i}}^{\Hy^2}(q_j)$, so $G_i^R(\widetilde{U_j^\circ})\subset\overline B_{R_{j,i}}^{\Hy^2}(q_j)$ on all sheets of $\widetilde{U_j^\circ}$. By the triangle inequality in $\Hy^2$, $\delta(x):=d_{\Hy^2}(G_1^R(x),G_2^R(x))\le R_{j,1}+R_{j,2}$ almost everywhere on $U_j^\circ$. Any $d$-unit vector $v$ satisfies $|\omega_{12}(v)|=|\langle\alpha_1(v),G_2^R\rangle|\le\sinh\delta(x)$, and we obtain the uniform bound
\begin{equation}\label{eq:omega-linf}
|\omega_{12}(x)|_d\le\sinh(R_{j,1}+R_{j,2}),
\qquad
|\omega(x)|_d\le 2\sinh(R_{j,1}+R_{j,2})=:C_j<\infty
\end{equation}
for almost every $x\in B_{r_0}(p_j)\setminus\{p_j\}$. When $\theta_j\in(0,\pi)$ and $\alpha_j(d)=\theta_j$, Proposition~\ref{prop:gb-particle}(3) gives $G_i(p_j)=\{q_j\}$. In that case $R_{j,i}(r)\to 0$ as $r\downarrow 0$, and $|\omega(x)|_d=o(1)$ as $x\to p_j$.

\subsection{The measures \texorpdfstring{$\mu$}{mu} and \texorpdfstring{$\nu_1$}{nu1}}\label{sec:bv-ident}
Consider overlapping regular Klein charts $D\subset B_{1/2}(0)$ for $\Sigma_1$ and $E\subset B_{1/2}(0)$ for $\Sigma_2$ over $S^\circ$. The common marked metric $\tilde d$ identifies them through an orientation-preserving $L_\psi$-bi-Lipschitz intrinsic isometry $\psi\colon D\to E$. If we write $\varphi_i(z)=g_{L,i}^{-1}X(z,f_i(z))g_{R,i}$, then $\alpha_i,G_i^R,W_i^a$ are conjugated by the constant $\SO_0(\sltwo)$-isometry $\Ad(g_{L,i}^{-1})$, so Proposition~\ref{prop:klein-id} holds for the global $\sltwo$-valued fields. By Proposition~\ref{prop:klein-id}(3), Vol'pert's chain rule, and bi-Lipschitz invariance of $\BV$~\cite[Thm.~3.16]{AFP00}, the functions $W_1^a$ and $G_2^R:=\widetilde G_2^R\circ\psi$ belong to $\BV_{\mathrm{loc}}(D,\sltwo)\cap L^\infty$. By Vol'pert's product rule~\cite[Ex.~3.97]{AFP00}, the coordinate densities
\[
X_{12}^a:=-\langle W_1^a,G_2^R\rangle_{\sltwo},
\qquad
(\omega_{12})_b:=-\langle\alpha_1(\partial_b),G_2^R\rangle_{\sltwo}
\]
belong to $\BV_{\mathrm{loc}}(D)\cap L^\infty$. Define the locally finite signed Radon measures on $D$:
\begin{equation}\label{eq:mu-nu-def}
\begin{split}
\mu_{12}&:=\partial_1 X_{12}^1+\partial_2 X_{12}^2,
\qquad
\mu:=\mu_{12}+\mu_{21}=d(*_d\omega),\\
\nu_1&:=-d\omega_{12}=\bigl(\partial_2(\omega_{12})_1-\partial_1(\omega_{12})_2\bigr)\,dz_1\wedge dz_2.
\end{split}
\end{equation}
By Rademacher's theorem and the Lipschitz area formula~\cite[Thm.~2.71]{AFP00}, for every $\eta\in\Lip_c(D)$,
\begin{equation}\label{eq:mu-nu-chart}
\int_D \eta\,d\mu=-\int_D g_d(\nabla_d\eta,\omega^\sharp)\,dA_d,
\qquad
\int_D \eta\,d\nu_1=\int_D d\eta\wedge\omega_{12}.
\end{equation}
Both right-hand sides are invariant under orientation-preserving bi-Lipschitz chart transitions. Hence $\mu$ and $\nu_1$ are chart-independent locally finite signed Radon measures on $S^\circ$, and they vanish on every $\Haus^1_d$-null set~\cite[Lem.~3.76]{AFP00}. Given $\chi\in\Lip_c(S^\circ)$, we cover $\supp(\chi)\subset S^\circ$ by finitely many regular Klein charts with a $d$-Lipschitz partition of unity $\{\zeta_k\}$. Summing~\eqref{eq:mu-nu-chart} for $\eta=\zeta_k\chi$ gives
\begin{equation}\label{eq:mu-nu-global}
\int_{S^\circ}\chi\,d\mu=-\int_{S^\circ}g_d(\nabla_d\chi,\omega^\sharp)\,dA_d,
\qquad
\int_{S^\circ}\chi\,d\nu_1=\int_{S^\circ}d\chi\wedge\omega_{12}.
\end{equation}

\begin{lemma}\label{lem:mu-pos}
All three mutually singular parts of $\mu=\mu^{\ac}+\mu^{\jump}+\mu^{\Cantor}$ are non-negative Radon measures on $S^\circ$:
\begin{equation}\label{eq:mu-nonneg}
\mu^{\ac}\ge 0,
\qquad
\mu^{\jump}\ge 0,
\qquad
\mu^{\Cantor}\ge 0
\qquad\text{on }S^\circ.
\end{equation}
Moreover, whenever $\mu=0$ on $S^\circ$:
\begin{enumerate}[label=(\arabic*)]
\item At $\Leb^2$-almost every $x\in S^\circ$, write $\delta:=d_{\Hy^2}(G_1^R,G_2^R)$ and $e_{\axis}:=(G_1^R\times_{2,1}G_2^R)/\sinh\delta$ when $\delta>0$. Let $(e_1,e_2)$ be an oriented $d$-orthonormal principal frame of $A_2$ with eigenvalues $\kappa_{2,1},\kappa_{2,2}\ge 0$, and set $u_i:=\alpha_1(e_i)$, $v_i:=\alpha_2(e_i)$. If $\delta=0$ and $A_2\ne 0$, then $u_1=v_1$ and $u_2=v_2$. If $\delta>0$ and $A_2\ne 0$, then $\det A_2=0$ (say $\kappa_{2,1}>0$, $\kappa_{2,2}=0$), $u_1=\pm e_a$, $v_1=\pm f_a$ (same sign), and $u_2=v_2=\pm e_{\axis}$ (same sign), where $e_a:=(G_2^R-\cosh\delta\,G_1^R)/\sinh\delta$ and $f_a:=\sinh\delta\,G_1^R+\cosh\delta\,e_a$ form the oriented orthonormal boost frames $(e_a,e_{\axis})$ of $(G_1^R)^\perp$ and $(f_a,e_{\axis})$ of $(G_2^R)^\perp$.
\item At $\Haus^1_d$-almost every $x\in J:=J_1\cup J_2$, we have $t_1(x)=t_2(x)$, where $t_i:=\alpha_i(T_J)$ is the single-valued unit tangent along $J$.
\item Let $\sigma:=\psi^{-1}_* H_2^c$ on $D$. Then $|D^c G_2^R|\le C_2\sigma$, and at $\sigma$-almost every $x_0\in D$ ($y_0:=\psi(x_0)$) the following holds along a doubling sequence $r_k\to 0^+$ with radial cutoffs $\zeta_k(x):=\zeta((x-x_0)/r_k)$. There exist oriented $g_1(x_0)$-orthonormal frames $(e'_{1,k},e'_{2,k})$ with duals $(e'_{1,k}{}^*,e'_{2,k}{}^*)$, images $u'_{i,k}=\alpha_1(e'_{i,k})$ and $v'_{i,k}=\alpha_2(Le'_{i,k})$, and eigenvalues $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$ ($\lambda_{1,k}+\lambda_{2,k}=\tr(A_k)>0$) such that
\begin{equation}\label{eq:cantor-blowup}
\begin{split}
\frac{\int_{B_{r_k}(x_0)}\zeta_k\,d(\partial_a^c G_2^R)}{\int_{B_{r_k}(x_0)}\zeta_k\,d\sigma}
=\frac{1}{\sqrt{\det g_1(x_0)}}\biggl[&(e'_{1,k}{}^*)_a\,\frac{\lambda_{1,k}}{\tr(A_k)}\,v'_{1,k}\\
&+(e'_{2,k}{}^*)_a\,\frac{\lambda_{2,k}}{\tr(A_k)}\,v'_{2,k}\biggr]+o(1)
\qquad(a=1,2).
\end{split}
\end{equation}
If $\delta(x_0)>0$, then $\lambda_{2,k}/\tr(A_k)\to 0$, $\lambda_{1,k}/\tr(A_k)\to 1$, $v'_{1,k}=s_k f_a+o(1)$, and $u'_{2,k}=s_k e_{\axis}+o(1)$ ($s_k\in\{\pm 1\}$); if $\delta(x_0)=0$, then $v'_{i,k}-u'_{i,k}\to 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part 1 ($\mu^{\ac}\ge 0$).}
At $\Leb^2$-almost every $x\in D$, $f_1$ at $x$ and $f_2$ at $y=\psi(x)$ are twice differentiable, $\psi$ is differentiable, and by Calder\'on--Zygmund approximate differentiability~\cite[Thm.~3.83]{AFP00} we have $\partial_v^{\ac}G_2^R=\alpha_2((A_2-J)v)$. By~\eqref{eq:W-div}, Vol'pert's product rule, and~\eqref{eq:gauss-deriv}, in any oriented $d$-orthonormal frame $(e_1,e_2)$,
\[
\frac{d\mu_{12}^{\ac}}{dA_d}=H_1\cosh\delta-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}+C_{12},
\qquad
C_{12}:=\langle u_1,v_2\rangle_{\sltwo}-\langle u_2,v_1\rangle_{\sltwo}.
\]
Symmetrically, $C_{21}=\langle v_1,u_2\rangle_{\sltwo}-\langle v_2,u_1\rangle_{\sltwo}=-C_{12}$, so $C_{12}+C_{21}\equiv 0$. We pair $H_2\cosh\delta$ with $-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}$ in an oriented principal frame $(e_1,e_2)$ of $A_2$ ($A_2e_i=\kappa_{2,i}e_i\ge 0$). When $\delta=0$, $(u_1,u_2)$ and $(v_1,v_2)$ differ by a rotation $\alpha-\beta$ in $n^\perp$, and the sum is $(\kappa_{2,1}+\kappa_{2,2})(1-\cos(\alpha-\beta))\ge 0$. When $\delta>0$, introduce oriented orthonormal boost frames $(e_a,e_b)$ of $(G_1^R)^\perp$ and $(f_a,f_b)$ of $(G_2^R)^\perp$ with $e_b=f_b=e_{\axis}$, $e_a:=(G_2^R-\cosh\delta\,G_1^R)/\sinh\delta$, and $f_a:=\sinh\delta\,G_1^R+\cosh\delta\,e_a$. Then $\langle e_a,f_a\rangle=\cosh\delta$, $\langle e_a,f_b\rangle=\langle e_b,f_a\rangle=0$, and $\langle e_b,f_b\rangle=1$. With $u_1=\cos\alpha\,e_a+\sin\alpha\,e_b$ and $v_1=\cos\beta\,f_a+\sin\beta\,f_b$ we find
\begin{equation}\label{eq:ac-pos}
\begin{split}
H_2\cosh\delta-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}
&=(\cosh\delta-1)\bigl[\kappa_{2,1}(1-\cos\alpha\cos\beta)+\kappa_{2,2}(1-\sin\alpha\sin\beta)\bigr]\\
&\quad+(\kappa_{2,1}+\kappa_{2,2})\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0.
\end{split}
\end{equation}
Adding the symmetric $A_1$ term, we obtain $\mu^{\ac}\ge 0$ and~(1).

\emph{Part 2 ($\mu^{\jump}\ge 0$).}
By the jump formula, away from an $\Haus^1$-null set every point of $J:=J_1\cup J_2$ has one-sided limits satisfying~\eqref{eq:W-conorm}--\eqref{eq:boost-jump} on both surfaces (with $\theta_i=0$ off $J_i$ and $\theta_1+\theta_2>0$ on $J$). We compute $\lambda_J^{-1}(X_{12}^1(x_0^+)-X_{12}^1(x_0^-))$ and add the symmetric term. The $\sinh\sinh$ and $\cosh\cosh$ cross-terms cancel, and with $\bar\delta:=d_{\Hy^2}(\bar n_1^R,\bar n_2^R)$ the result is
\begin{equation}\label{eq:jump-pos}
\frac{d\mu^j}{d\Haus^1_d\llcorner J}
=2\sinh\!\left(\frac{\theta_1+\theta_2}{2}\right)\bigl(\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}\bigr)\ge 0,
\end{equation}
where $\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}=(\cosh\bar\delta-1)(1-\cos\alpha\cos\beta)+(1-\cos(\alpha-\beta))\ge 0$. If equality holds, then $\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}=\cosh\bar\delta$, so $t_1=\bar n_1^R\times_{2,1}\bar u_\perp=\bar n_2^R\times_{2,1}\bar v_\perp=t_2$. This proves~(2).

\emph{Part 3 ($\mu^{\Cantor}\ge 0$).}
On $D$, we write $\mu^c=\nu_{12}^c+\psi^{-1}_*\nu_{21}^c$, where
\[
\nu_{12}^c:=(\cosh\delta)\psi^{-1}_*H_2^c-\sum_{a=1}^2\langle W_1^a,\partial_a^c G_2^R\rangle_{\sltwo}.
\]
By Vol'pert's chain rule and~\eqref{eq:G2-deriv},
\begin{equation}\label{eq:G2-cantor}
\partial_{y_b}^c\widetilde G_2^R
=\lambda_2(y,f_2,q)\sum_{c,d=1}^2(g_2^{-1})^{cd}\alpha_2(\partial_{y_c})\,(\partial_{y_b}^c q_d),
\end{equation}
so $|D^c\widetilde G_2^R|\le C_0 H_2^c$. Bi-Lipschitz invariance of $\BV$ gives $|D^c G_2^R|\le L_\psi C_0\sigma=:C_2\sigma$, where $\sigma:=\psi^{-1}_*H_2^c$. By Zaj\'i\v{c}ek's theorem~\cite{Zaj79},~\cite[Prop.~3.92(c), Thm.~2.22, and Cor.~2.23]{AFP00}, and~\cite[Thm.~25.5]{Roc70}, the following hold at $\sigma$-almost every $x_0\in D$ ($y_0:=\psi(x_0)$):
\begin{enumerate}[label=(\alph*)]
\item $f_1$ at $x_0$ and $f_2$ at $y_0$ are differentiable, so $p,\alpha_1,W_1^a,G_1^R$ are continuous at $x_0$ and $q,\alpha_2,\widetilde G_2^R,\lambda_2,g_2$ are continuous at $y_0$;
\item $x_0$ is a $\sigma$-Lebesgue point of $d\nu_{12}^c/d\sigma$ and $d(D^c G_2^R)/d\sigma$;
\item $|D^{\ac}G_2^R+D^j G_2^R|(B_r(x_0))/\sigma(B_r(x_0))\to 0$;
\item $\sigma(B_r(x_0))/r^2\to+\infty$. Hence there is a doubling sequence $r_k\to 0^+$ along which $\sigma(B_{4r_k}(x_0))\le 65\,\sigma(B_{r_k/2}(x_0))$.
\end{enumerate}

At the differentiability points $x_0$ and $y_0$, the rescaled metrics converge to $g_1(x_0)$ and $g_2(y_0)$. After passing to a subsequence, $\psi_k(v):=(\psi(x_0+r_k v)-y_0)/r_k$ converges uniformly on $\overline B_4(0)$ to an orientation-preserving linear isometry $L\colon(\R^2,g_1(x_0))\to(\R^2,g_2(y_0))$ with $\det L=\sqrt{\det g_1(x_0)}/\sqrt{\det g_2(y_0)}$. Fix a radial function $\zeta\in C^\infty_c(B_1(0))$ with $0\le\zeta\le 1$ and $\zeta\equiv 1$ on $B_{1/2}(0)$, and set $\zeta_k(x):=\zeta((x-x_0)/r_k)$, $h_k(v):=\widetilde G_2^R(y_0+r_k Lv)$, $\Phi_k:=L^{-1}\circ\psi_k$, and $\delta_k:=\sup_{B_2(0)}\|\Phi_k(v)-v\|\to 0$. When $\delta_k\in(0,1/8)$, we mollify $h_{k,\delta_k}:=h_k*\eta_{\delta_k}$~\cite[Thm.~3.9]{AFP00} and apply Tonelli's theorem to obtain
\[
\int_{B_1(0)}\bigl|G_2^R(x_0+r_k v)-h_k(v)\bigr|\,dv
\le\bigl(1+L_\Phi^2+4\pi\|\eta\|_\infty\bigr)\delta_k\,|Dh_k|\bigl(B_{3/2}(0)\bigr)
\]
(for $\delta_k=0$ the left-hand side is $0$). We compare $V_{k,a}:=\int\zeta_k\,d(\partial_a G_2^R)$ with $W_{k,a}:=-r_k\int(\partial_a\zeta)(v)h_k(v)\,dv$. Since $B_{3/2}(0)\subset\Phi_k(B_2(0))$ by Brouwer degree, bi-Lipschitz invariance of $\BV$ and the doubling bound imply $|V_{k,a}-W_{k,a}|/\int\zeta_k\,d\sigma=O(\delta_k)\to 0$.

In $W_{k,a}$ we change variables to $y=y_0+r_k Lv$ on $E_k:=y_0+r_k L(B_1(0))\subset\psi(B_{2r_k}(x_0))$, with $\tilde\zeta_k(y):=\zeta(r_k^{-1}L^{-1}(y-y_0))$. We discard $D^{\ac}+D^j$ using~(c), substitute~\eqref{eq:G2-cantor}, and freeze the coefficients at $y_0$. Since $\int_{E_k}\tilde\zeta_k\,dH_2^c=(1+O(\delta_k))\int\zeta_k\,d\sigma$, the factor $\sqrt{\det g_2(y_0)}\,\lambda_2(y_0)$ cancels. Fix an oriented $g_1(x_0)$-orthonormal basis $(e_1,e_2)$ and the oriented $g_2(y_0)$-orthonormal basis $w_i:=Le_i$. We diagonalize the symmetric matrix $(A_k)_{ij}:=\sum_{b,d}(w_i)^b(w_j)^d\int_{E_k}\tilde\zeta_k\,d(\partial_{y_b}^c q_d)\ge 0$ in a $g_1(x_0)$-orthonormal frame $(e'_{1,k},e'_{2,k})$ with eigenvalues $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$, and~\eqref{eq:cantor-blowup} follows. Contracting~\eqref{eq:cantor-blowup} with $-W_1^a(x_0)=-\sqrt{\det g_1(x_0)}\sum_r(e'_{r,k})^a u'_{r,k}$, summing over $a$, and adding the term $\cosh\delta(x_0)$ from the definition of $\nu_{12}^c$, we obtain $(1-\cos\theta_k)+o(1)$ when $\delta(x_0)=0$, and
\[
\begin{aligned}
&\frac{\cosh\delta(x_0)-1}{\tr(A_k)}\bigl(\lambda_{1,k}(1-\cos\alpha_k\cos\beta_k)+\lambda_{2,k}(1-\sin\alpha_k\sin\beta_k)\bigr)\\
&\qquad+\bigl(1-\cos(\alpha_k-\beta_k)\bigr)+o(1)
\end{aligned}
\]
when $\delta(x_0)>0$. As $k\to\infty$ at the $\sigma$-Lebesgue point $x_0$, this proves $\nu_{12}^c\ge 0$, $\mu^{\Cantor}\ge 0$, and~(3).
\end{proof}

\begin{proposition}\label{prop:nu-decomp}
Suppose that $\mu=0$ on $S^\circ$. Then the Radon--Nikodym decomposition $\nu_1=\nu_1^{\ac}+\nu_1^{\jump}+\nu_1^{\Cantor}$ on $S^\circ$ satisfies $\nu_1^{\jump}\equiv 0$, $\nu_1^{\Cantor}\equiv 0$, and
\begin{equation}\label{eq:nu-ac}
\frac{d\nu_1^{\ac}}{dA_d}=(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0
\qquad\text{on }S^\circ.
\end{equation}
\end{proposition}

\begin{proof}
At $\Haus^1_d$-almost every $x_0\in J=J_1\cup J_2$, rotated so that $\nu_J=(1,0)$ and $T_E=(0,1)$,~\eqref{eq:mc-dist} gives $\alpha_1(\partial_2)^+=\alpha_1(\partial_2)^-=\lambda_J t_1$. By the jump formula and Lemma~\ref{lem:mu-pos}(2) ($t_1=t_2\perp n_2^\pm$), $d\nu_1^j/d\Haus^1_d=\langle t_1,n_2^+\rangle-\langle t_1,n_2^-\rangle=0$, so $\nu_1^{\jump}\equiv 0$.

By~\eqref{eq:mc-dist}, $\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1)$ has no Cantor part. Vol'pert's product rule then gives $\nu_1^c=\langle\widetilde{\alpha_1(\partial_2)},\partial_1^c G_2^R\rangle-\langle\widetilde{\alpha_1(\partial_1)},\partial_2^c G_2^R\rangle\ll\sigma$. At $\sigma$-almost every $x_0\in D$ we expand $\alpha_1(\partial_b)(x_0)=\sum_r(e'_{r,k}{}^*)_b u'_{r,k}$ and substitute~\eqref{eq:cantor-blowup}. The factor $\sqrt{\det g_1(x_0)}=\det(E_k^*)$ cancels, and we have
\[
\frac{d\nu_1^c}{d\sigma}(x_0)
=\lim_{k\to\infty}\biggl(\frac{\lambda_{1,k}}{\tr(A_k)}\langle u'_{2,k},v'_{1,k}\rangle_{\sltwo}
-\frac{\lambda_{2,k}}{\tr(A_k)}\langle u'_{1,k},v'_{2,k}\rangle_{\sltwo}\biggr)=0
\]
by Lemma~\ref{lem:mu-pos}(3). Indeed, if $\delta(x_0)>0$, then $\lambda_{2,k}/\tr(A_k)\to 0$ and $\langle u'_{2,k},v'_{1,k}\rangle\to\langle e_{\axis},f_a\rangle=0$. If $\delta(x_0)=0$, then $v'_{i,k}-u'_{i,k}\to 0$ and $\langle u'_{2,k},u'_{1,k}\rangle=0$. Thus $\nu_1^{\Cantor}\equiv 0$.

It remains to compute the absolutely continuous part. At $\Leb^2$-almost every $x\in S^\circ$ in a principal frame $(e_1,e_2)$ of $A_2$, equations~\eqref{eq:mc-dist} and~\eqref{eq:mc} give $\langle d\alpha_1(e_1,e_2),G_2^R\rangle=-2\langle G_1^R,G_2^R\rangle=2\cosh\delta$. The $-J$ part of $\langle u_2,\partial_{e_1}G_2^R\rangle-\langle u_1,\partial_{e_2}G_2^R\rangle$ equals $-(\langle u_1,v_1\rangle+\langle u_2,v_2\rangle)=-(\cosh\delta+1)\cos(\alpha-\beta)$, while the shape part $\kappa_{2,1}\langle u_2,v_1\rangle-\kappa_{2,2}\langle u_1,v_2\rangle$ vanishes almost everywhere by Lemma~\ref{lem:mu-pos}(1). The sum of these terms is~\eqref{eq:nu-ac}.
\end{proof}

\subsection{The rigidity theorem}\label{sec:bv-thm}

\begin{theorem}\label{thm:bv-rigidity}
Let $S$ be a closed oriented surface with $P=\{p_1,\dots,p_n\}$ ($n\ge 1$), let $\theta\in(0,2\pi)^n$ satisfy $\chi(S,\theta)<0$, and let $\Sigma_1\subset M_1$ and $\Sigma_2\subset M_2$ be two marked isometric future-convex spacelike Cauchy surfaces in convex GHMC $\AdS^3$ spacetimes with particles of angles $\theta$ sharing the same left holonomy $\bar\rho_L\colon\Gamma\to\PSL_2(\R)$. Assume that $G_i(p_j)\subset\Hy^2$ is compact for all $i\in\{1,2\}$ and $j\in\{1,\dots,n\}$ (automatic for $\theta\in(0,\pi)^n$ by Theorem~\ref{thm:strict-sp}). Then for compatible lifts $\varphi_1,\varphi_2\colon(\widetilde{S^\circ},\tilde d)\to\SL_2(\R)$ satisfying~\eqref{eq:equiv}, there exists a constant $R_0\in\SL_2(\R)$ such that
\begin{equation}\label{eq:rigidity-out}
\varphi_2(x)=\varphi_1(x)R_0
\quad(\forall\,x\in\widetilde{S^\circ}),
\qquad
\rho_{R,2}(\gamma)=R_0^{-1}\rho_{R,1}(\gamma)R_0
\quad(\forall\,\gamma\in\Gamma).
\end{equation}
In particular, $M_1$ and $M_2$ are marked isometric ($h_{R,1}=h_{R,2}$ in $\Teich_{S,n,\theta}$ when $\theta\in(0,\pi)^n$). If $\bar\rho_{R,1}=\bar\rho_{R,2}$ in $\PSL_2(\R)$, then $R_0=\pm I$, so $\varphi_1=\varphi_2$ in $\PSL_2(\R)$ and $\Sigma_1=\Sigma_2$ in $M_1=M_2$.
\end{theorem}

\begin{proof}
\emph{Step 1 ($\mu$ vanishes).}
For every sufficiently small $\eps\in(0,c_0r_0/2)$ (so that the balls $B_\eps^d(p_j)$ are pairwise disjoint), define the radial $d$-Lipschitz cutoff $\chi_\eps\in\Lip_c(S^\circ)$ by
\[
\chi_\eps(x):=\min\!\left(1,\ \max\!\left(0,\ \frac{2}{\eps}\Bigl(\min_{1\le j\le n} d(x,p_j)-\frac{\eps}{2}\Bigr)\right)\right).
\]
Then $0\le\chi_\eps\le 1$, with $\chi_\eps\equiv 0$ on $\bigcup_{j=1}^n B_{\eps/2}^d(p_j)$ and $\chi_\eps\equiv 1$ outside $\bigcup_{j=1}^n B_\eps^d(p_j)$. Moreover, $\chi_\eps\uparrow 1_{S^\circ}$ pointwise as $\eps\downarrow 0$, and $|\nabla_d\chi_\eps|\le 2/\eps$ almost everywhere on the annuli $B_\eps^d(p_j)\setminus B_{\eps/2}^d(p_j)$ (and $0$ elsewhere). By~\eqref{eq:mu-nu-global},~\eqref{eq:omega-linf}, and~\eqref{eq:area-eps2},
\[
\left|\int_{S^\circ}\chi_\eps\,d\mu\right|
=\left|\int_{S^\circ}g_d(\nabla_d\chi_\eps,\omega^\sharp)\,dA_d\right|
\le\sum_{j=1}^n\frac{2}{\eps}\,C_j\,\Area_d\bigl(B_\eps^d(p_j)\bigr)
=O(\eps)\longrightarrow 0
\qquad(\eps\downarrow 0).
\]
Since $\mu\ge 0$ on $S^\circ$ by~\eqref{eq:mu-nonneg} and $0\le\chi_\eps\uparrow 1_{S^\circ}$, monotone convergence gives $\mu=0$ on $S^\circ$.

\emph{Step 2 ($\nu_1$ vanishes).}
Since $\mu=0$ on $S^\circ$, Proposition~\ref{prop:nu-decomp} gives $\nu_1=\nu_1^{\ac}\ge 0$ on $S^\circ$. By~\eqref{eq:mu-nu-global} with the same cutoff $\chi_\eps$,
\[
\left|\int_{S^\circ}\chi_\eps\,d\nu_1\right|
=\left|\int_{S^\circ}d\chi_\eps\wedge\omega_{12}\right|
\le\sum_{j=1}^n\frac{2}{\eps}\,C_j\,\Area_d\bigl(B_\eps^d(p_j)\bigr)
=O(\eps)\longrightarrow 0
\qquad(\eps\downarrow 0).
\]
By monotone convergence,
\[
0=\nu_1(S^\circ)=\int_{S^\circ}\Bigl[(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\Bigr]\,dA_d\ge 0,
\]
so $\delta=0$ and $\alpha-\beta\equiv 0\pmod{2\pi}$ almost everywhere on $\widetilde{S^\circ}$. This means that $\alpha_1=\alpha_2$ almost everywhere on $\widetilde{S^\circ}$.

\emph{Step 3 (Conclusion).}
On every connected regular Klein chart disk $D\subset\widetilde{S^\circ}$, $\Psi:=\varphi_1^{-1}\varphi_2\in W^{1,\infty}_{\mathrm{loc}}(D,\SL_2(\R))$ satisfies $d\Psi=\varphi_1^{-1}(\alpha_2-\alpha_1)\varphi_2=0$ almost everywhere. Since $\widetilde{S^\circ}$ is connected, $\Psi\equiv R_0$ for a constant $R_0\in\SL_2(\R)$, which proves~\eqref{eq:rigidity-out}. The ambient isometry $(I,R_0^{-1})$ identifies the developing maps of $\Sigma_1$ and $\Sigma_2$ on $\widetilde{S^\circ}$. It extends continuously across every $L_j$, since it sends $X_1\mapsto X_1R_0=X_2$ and identifies the normal exponential collars around $\Sigma_1$ and $\Sigma_2$. By uniqueness of the maximal convex GH extension~\cite[Prop.~2.6]{BS09}, $M_1$ and $M_2$ are marked isometric.

Finally, suppose $\bar\rho_{R,1}=\bar\rho_{R,2}$ in $\PSL_2(\R)$, so that $[R_0]\in\PSL_2(\R)$ centralizes $\bar\rho_{R,1}(\Gamma)$. Assume for contradiction that $[R_0]\ne I$. Since $\theta_1\in(0,2\pi)$, $\bar\rho_{R,1}(\gamma_1)$ is a non-trivial elliptic rotation fixing a unique point $v_1\in\Hy^2$. The element $[R_0]$ commutes with it, so it also fixes $v_1$ and is a non-trivial elliptic rotation around $v_1$. The centralizer of $[R_0]$ in $\PSL_2(\R)$ is $\Stab(v_1)\cong\SO(2)$. This is true even for rotation angle $\pi$, since no $A\in\SL_2(\R)$ satisfies $AE_0=-E_0A$: such a matrix would have $\det A=-(a^2+b^2)<0$. Hence every element of $\bar\rho_{R,1}(\Gamma)$ fixes $v_1$.

We use the left Maurer--Cartan $1$-form $\alpha_1^L:=\varphi_1^{-1}d\varphi_1$ and the left-translated Gauss map $G_1^L:=\varphi_1^{-1}n_1\colon\widetilde{S^\circ}\to\Hy^2$. By~\eqref{eq:equiv}, $\alpha_1^L(\gamma_*v)=\Ad(\rho_{R,1}(\gamma))\alpha_1^L(v)$ and $G_1^L(\gamma x)=\Ad(\rho_{R,1}(\gamma))G_1^L(x)$. For every $\gamma\in\Gamma$ the isometry $\Ad(\rho_{R,1}(\gamma))$ fixes $v_1$, so the $1$-form $\eta(v):=-\langle\alpha_1^L(v),v_1\rangle_{\sltwo}$ descends to a $\BV_{\mathrm{loc}}\cap L^\infty_{\mathrm{loc}}$ $1$-form on $S^\circ$. Near each $p_j\in P$, Proposition~\ref{prop:bic-perim}(1) and continuity of $\varphi_1$ at $p_j$ confine $G_1^L(W_j)$ to a compact $\Ad(\rho_{R,1}(\gamma_j))$-invariant ball $\overline B_{R'_j}^{\Hy^2}(v_1)$, so $|\eta(x)|_d\le\sinh R'_j$ almost everywhere on $B_{r_0}(p_j)\setminus\{p_j\}$. On each regular Klein chart $D\subset S^\circ$ we mollify $\varphi_1$ as in Proposition~\ref{prop:klein-id}(4) and obtain $\partial_1\alpha_2^L-\partial_2\alpha_1^L=-[\alpha_1^L,\alpha_2^L]=2\sqrt{\det g_1}\,G_1^L\,\Leb^2$. Pairing with the constant vector $-v_1$ shows that the distributional exterior derivative is $d\eta=2\cosh d_{\Hy^2}(G_1^L,v_1)\,dA_d\ge 2\,dA_d$ on $S^\circ$, with zero jump and Cantor parts. We test this against the cutoff $\chi_\eps\in\Lip_c(S^\circ)$ of Step~1:
\[
2\Area_d(S)=\lim_{\eps\downarrow 0}2\int_{S^\circ}\chi_\eps\,dA_d
\le\lim_{\eps\downarrow 0}\int_{S^\circ}\chi_\eps\,d\eta
=-\lim_{\eps\downarrow 0}\int_{S^\circ}d\chi_\eps\wedge\eta
=\lim_{\eps\downarrow 0}O(\eps)=0.
\]
This contradicts $\Area_d(S)>0$. Hence $[R_0]=I$, that is, $R_0=\pm I$, and it follows that $\varphi_1=\varphi_2$ in $\PSL_2(\R)$ and $\Sigma_1=\Sigma_2$.
\end{proof}

\begin{remark}\label{rem:smooth-rigidity}
Suppose that $\theta\in(0,\pi)^n$ and that $\Sigma_1$ and $\Sigma_2$ are smooth on $S\setminus P$ with curvature $K\le -1$ and meet every $L_j$ orthogonally. In this case the forms $\omega_{12}$, $\omega_{21}$, and $\omega$ are smooth on $S^\circ$, with $|\omega(x)|_d=o(1)$ as $x\to p_j$ and $\len_d(\partial B_\eps^d(p_j))=O(\eps)$, and functions of bounded variation are not needed. The classical divergence theorem and Stokes' theorem on the compact manifold $S\setminus\bigcup_{j=1}^n B_\eps^d(p_j)$ give $\int_{S^\circ}\Div_d(\omega^\sharp)\,dA_d=\lim_{\eps\downarrow 0}O(\eps)=0$, so the shape part vanishes pointwise, and $\int_{S^\circ}(-d\omega_{12})=\lim_{\eps\downarrow 0}O(\eps)=0$. Therefore $\delta\equiv 0$, $\alpha_1\equiv\alpha_2$, and $\varphi_2=\varphi_1 R_0$.
\end{remark}
\space
\section{Polyhedral metrics}\label{sec:brouwer}

In the rest of the paper the angles are again as in Section~\ref{sec:intro-main}, that is, $\theta\in(0,\pi)^n$ with $\chi(S,\theta)<0$. In this section we prove Corollary~\ref{cor:poly}. We fix a finite set $V=\{v_1,\dots,v_m\}\subset S\setminus P$ ($m\ge 0$) and write $Q:=P\cup V=\{q_1,\dots,q_{n+m}\}$.

\subsection{The space of polyhedral metrics}\label{sec:brouwer-troy}

\begin{lemma}\label{lem:punct-len}
Let $Q=\{q_1,\dots,q_k\}\subset S$ ($k\ge 1$) satisfy $3g-3+k\ge 1$. Let $d$ be an intrinsic length metric on $S$ inducing the surface topology with $\sys_{np}(S\setminus Q,d)>0$, and let $h_0$ be any metric on $(S,Q)$ whose small closed metric balls around $Q$ are embedded topological disks with Jordan boundaries of finite length. Let $d_r$ be a sequence of intrinsic length metrics on $S$ converging uniformly to $d$ on $S\times S$. Then there exist $C_0>0$ and $r_*\in\N$ such that for all $r\ge r_*$ and every essential non-peripheral simple closed curve $\gamma\subset S\setminus Q$,
\begin{equation}\label{eq:punct-len}
\ell_{h_0}(\gamma)\le C_0\,\ell_{d_r}(\gamma).
\end{equation}
If $(S,d)$ itself has this property around $Q$, for instance if $d$ is a hyperbolic cone-metric or $d\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$, then we may take $h_0=d$, and
\begin{equation}\label{eq:punct-sys}
\inf_{r\ge r_*}\sys_{np}(S\setminus Q,d_r)\ge C_0^{-1}\sys_{np}(S\setminus Q,d)>0.
\end{equation}
\end{lemma}

\begin{proof}
Set $s_{\min}:=\sys_{np}(S\setminus Q,d)>0$ and $\delta_{\mathrm{sep}}:=\min_{a\ne b}d(q_a,q_b)$, with $\delta_{\mathrm{sep}}:=+\infty$ when $k=1$. Choose small pairwise disjoint closed $h_0$-metric disks $D_a^{\mathrm{out}}:=\overline B_{h_0}(q_a,r_a)$ ($a=1,\dots,k$) inside $B_d(q_a,\frac{1}{8}\min(s_{\min},\delta_{\mathrm{sep}}))$, and let $M_1:=\max_a\len_{h_0}(\partial D_a^{\mathrm{out}})<\infty$. Choose $\delta_1>0$ so small that $D_a^{\mathrm{in}}:=\overline B_d(q_a,\delta_1)$ satisfies $D_a^{\mathrm{in}}\subset\Int(D_a^{\mathrm{out}})$ and $d(D_a^{\mathrm{in}},S\setminus\Int(D_a^{\mathrm{out}}))\ge 2\delta_2>0$ for all $a$.

On the compact subsurface $K:=S\setminus\bigcup_{a=1}^k\Int(D_a^{\mathrm{in}})\subset S\setminus Q$, set
\[
\rho_0:=\tfrac{1}{4}\min\Bigl(s_{\min},\ \delta_1,\ \delta_2,\ \inf_{x\in K}\inj_{S\setminus Q}^d(x)\Bigr)>0,
\]
where $\inj_{S\setminus Q}^d(x)$ is the supremum radius such that $B_\rho^d(x)\subset S\setminus Q$ is contractible in $S\setminus Q$. Cover $K$ by finitely many $d$-balls $B_d(z_i,\rho_0/4)$ ($i=1,\dots,M$, $z_i\in K$). We choose the centers so that they include a finite partition of each circle $\partial D_a^{\mathrm{out}}$ whose subarcs have $d$-diameter less than $\rho_0/4$. For each ordered pair $(i,j)$ with $d(z_i,z_j)<\rho_0$, let $\sigma_{ij}^d$ be a $d$-shortest path from $z_i$ to $z_j$ inside the contractible ball $B_d(z_i,2\rho_0)\subset S\setminus Q$, and let $\sigma_{ij}^{h_0}$ be an $h_0$-shortest path in $S\setminus Q$ homotopic to $\sigma_{ij}^d$ relative to endpoints in $S\setminus Q$. Set $D_0:=\max\{\len_{h_0}(\sigma_{ij}^{h_0}):d(z_i,z_j)<\rho_0\}<\infty$.

Choose $r_*$ so that $\|d_r-d\|_\infty<\min(\rho_0/8,\delta_2/8)$ for all $r\ge r_*$. Let $\gamma\subset S\setminus Q$ be an essential non-peripheral simple closed curve, and let $c\subset S\setminus Q$ be an embedded representative with $L:=\len_{d_r}(c)\le\ell_{d_r}(\gamma)+\eps$. We first show that $L\ge 2\rho_0$. Suppose that $L<2\rho_0$. Crossing $D_a^{\mathrm{out}}\setminus D_a^{\mathrm{in}}$ costs at least $2\delta_2-2\|d_r-d\|_\infty>\delta_2\ge 4\rho_0$, so $c$ cannot both enter $\bigcup_a D_a^{\mathrm{in}}$ and exit $\bigcup_a D_a^{\mathrm{out}}$. It cannot lie inside one $D_a^{\mathrm{out}}\setminus\{q_a\}$ either, since $\gamma$ is non-peripheral. Hence $c\subset K$ lies in a single contractible ball $B_d(x_0,2\rho_0)\subset S\setminus Q$, which contradicts that $\gamma$ is essential.

Every maximal excursion $\beta$ of $c$ inside $D_a^{\mathrm{out}}$ meeting $D_a^{\mathrm{in}}$ has $d_r$-length at least $2\delta_2-2\|d_r-d\|_\infty\ge\delta_2$, so there are at most $N_{\mathrm{exc}}\le L/\delta_2$ such excursions. Since $c$ is embedded, each $\beta$ is a properly embedded arc in $D_a^{\mathrm{out}}\setminus\{q_a\}$ with endpoints on $\partial D_a^{\mathrm{out}}$. Relative to its endpoints it is homotopic in $D_a^{\mathrm{out}}\setminus\{q_a\}$ to one of the two boundary arcs of $\partial D_a^{\mathrm{out}}$, and this arc has $h_0$-length at most $M_1$.

Each remaining complementary subarc $\alpha$ of $c$ lies in $K$. Subdivide $\alpha$ into $N_\alpha:=\lceil 4\len_{d_r}(\alpha)/\rho_0\rceil$ pieces of $d_r$-length at most $\rho_0/4$, and replace each piece $[w_l,w_{l+1}]$ by $[w_l,z_{i_l}]_d*\sigma_{i_l,i_{l+1}}^{h_0}*[z_{i_{l+1}},w_{l+1}]_d$ inside the contractible ball $B_d(w_l,2\rho_0)\subset S\setminus Q$. At a boundary endpoint $w_l\in\partial D_a^{\mathrm{out}}$, choose $z_{i_l}$ to be an endpoint of the subarc of $\partial D_a^{\mathrm{out}}$ that contains $w_l$ and has $d$-diameter less than $\rho_0/4$. The short boundary arc joining $w_l$ to $z_{i_l}$ then lies inside $B_d(w_l,2\rho_0)$ and has $h_0$-length at most $M_1$. All interior spurs cancel. Thus $\alpha$ is homotopic in $S\setminus Q$ to a path of $h_0$-length at most $(4D_0/\rho_0)\len_{d_r}(\alpha)+D_0+2M_1$. Since $N_{\mathrm{exc}}\le L/\delta_2$ and $L\ge 2\rho_0$, the sum over all excursions and complementary arcs gives $\ell_{h_0}(\gamma)\le C_0 L$, where $C_0:=\frac{4D_0}{\rho_0}+\frac{3M_1+D_0}{\delta_2}+\frac{D_0+2M_1}{2\rho_0}$. Letting $\eps\downarrow 0$, we obtain~\eqref{eq:punct-len} and~\eqref{eq:punct-sys}.
\end{proof}

Define the open $(n+m)$-simplex of admissible cone angles
\[
\Delta_{\theta,m}:=\left\{\gamma=(\alpha_1,\dots,\alpha_n,\beta_1,\dots,\beta_m):
\begin{aligned}
&\alpha_j>\theta_j,\ \beta_k>2\pi,\\
&\sum_{j=1}^n(\alpha_j-\theta_j)+\sum_{k=1}^m(\beta_k-2\pi)<-2\pi\chi(S,\theta)
\end{aligned}\right\}
\]
and its admissible closure
\[
\overline{\Delta_{\theta,m}^{\adm}}:=\left\{\gamma=(\alpha_1,\dots,\alpha_n,\beta_1,\dots,\beta_m):
\begin{aligned}
&\alpha_j\ge\theta_j,\ \beta_k\ge 2\pi,\\
&\sum_{j=1}^n(\alpha_j-\theta_j)+\sum_{k=1}^m(\beta_k-2\pi)<-2\pi\chi(S,\theta)
\end{aligned}\right\}.
\]
Let $\Teich(S,Q)$ be the Teichm\"uller space of marked conformal structures on $(S,Q)$ modulo orientation-preserving homeomorphisms fixing $Q$ pointwise and isotopic to $\id_S$ relative to $Q$. It is a cell of dimension $6g-6+2(n+m)$ (a point when $(g,n,m)=(0,3,0)$). Troyanov's theorem~\cite[Thm.~A]{Tro91} is valid for all positive cone angles satisfying $2\pi\chi(S)+\sum_{a=1}^{n+m}(\gamma_a-2\pi)<0$. It assigns to every $(c,\gamma)\in\Teich(S,Q)\times\overline{\Delta_{\theta,m}^{\adm}}$ a unique marked hyperbolic cone-metric $[d_{c,\gamma}]$. Equip $\mathcal{D}(S,P,>\theta;V)$ with the marked uniform topology: $[d_k]\to[d]$ if there exist homeomorphisms $h_k\colon(S,Q)\to(S,Q)$ fixing $Q$ pointwise and isotopic to $\id_S$ relative to $Q$ such that $h_k^*d_k\to d$ uniformly on $S\times S$.

\begin{proposition}\label{prop:troyanov}
Let $Q=P\cup V$ as above.
\begin{enumerate}[label=(\arabic*)]
\item The Troyanov bijection $(c,\gamma)\mapsto[d_{c,\gamma}]$ from $\Teich(S,Q)\times\Delta_{\theta,m}$ to $\mathcal{D}(S,P,>\theta;V)$ is a homeomorphism. In particular, $\mathcal{D}(S,P,>\theta;V)\cong\R^{6g-6+3n+3m}$ is a connected contractible topological manifold without boundary.
\item Equip $\Teich(S,Q)$ with a continuous slice of smooth background metrics that are equal to the flat metric $|dz_a|^2$ on fixed coordinate disks around $Q$. For every convergent sequence $(c_k,\gamma^{(k)})\to(c,\gamma)$ in $\Teich(S,Q)\times\overline{\Delta_{\theta,m}^{\adm}}$, the corresponding Troyanov metrics converge uniformly relative to $Q$:
\[
\sup_{x,y\in S}\bigl|d_{c_k,\gamma^{(k)}}(x,y)-d_{c,\gamma}(x,y)\bigr|\longrightarrow 0.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part A (Continuity in $(c,\gamma)$).}
Let $(c_k,\gamma^{(k)})\to(c,\gamma)$ in $\Teich(S,Q)\times\overline{\Delta_{\theta,m}^{\adm}}$ and set $t_a^{(k)}:=\gamma_a^{(k)}/(2\pi)\to t_a:=\gamma_a/(2\pi)>0$. Represent $c_k,c$ by smooth metrics $g_0^{(k)}\to g_0$ in $C^\infty(S)$ all equal to $|dz_a|^2$ on fixed disjoint coordinate disks $U_a=\{|z_a|<2r_a\}$ ($r_a<\frac{1}{2}$) around $q_a\in Q$. Write the unique Troyanov metric as $g_k=e^{2u_k}g_0^{(k)}$, where $\Delta_{g_0^{(k)}}u_k-e^{2u_k}=K_{g_0^{(k)}}$ on $S\setminus Q$.

We use two smooth reference functions on $S\setminus Q$. The first, $u_{\refm}^{(k)}$, is equal on $D_a:=\{|z_a|\le r_a\}$ to the hyperbolic cone model
\[
u_{\refm}^{(k)}(z_a):=\bigl(t_a^{(k)}-1\bigr)\ln|z_a|+\ln\bigl(2t_a^{(k)}\bigr)-\ln\bigl(1-|z_a|^{2t_a^{(k)}}\bigr)
\]
which solves $\Delta_{g_0}u_{\refm}^{(k)}=e^{2u_{\refm}^{(k)}}$ on $\{0<|z_a|<r_a\}$. The second, $u_{\harm}^{(k)}$, is equal on $D_a$ to $(t_a^{(k)}-1)\ln|z_a|$, which is harmonic on $\{0<|z_a|<r_a\}$. Both are smoothly cut off to $0$ outside $\bigcup_a U_a$. Set $v_k:=u_k-u_{\refm}^{(k)}$ and $w_k^{\harm}:=u_k-u_{\harm}^{(k)}$.

Near $q_a$, $g_k$ is locally isometric to the model cone metric by a holomorphic map $\phi_k(z_a)=c_{1,k}z_a+c_{2,k}z_a^2+\cdots$ ($c_{1,k}\ne 0$). The function $h_k(z_a):=\ln|\phi'_k(z_a)|+(t_a^{(k)}-1)\ln|\phi_k(z_a)/z_a|$ is harmonic near $0$ with $h_k(0)=t_a^{(k)}\ln|c_{1,k}|=v_k(0)$, and
\begin{equation}\label{eq:troy-vk}
\begin{split}
v_k(z_a)&=h_k(z_a)-\ln\bigl(1-|\phi_k(z_a)|^{2t_a^{(k)}}\bigr)+\ln\bigl(1-|z_a|^{2t_a^{(k)}}\bigr)\\
&=h_k(z_a)+\bigl(e^{2v_k(0)}-1\bigr)|z_a|^{2t_a^{(k)}}+O\bigl(|z_a|^{2t_a^{(k)}+1}+|z_a|^{4t_a^{(k)}}\bigr).
\end{split}
\end{equation}
Since the circle average of the harmonic function $h_k$ on $|z_a|=r$ equals $v_k(0)$, we have $\avg_{|z_a|=r}(v_k)-v_k(0)=(e^{2v_k(0)}-1)r^{2t_a^{(k)}}(1+o(1))$ for all $t_a^{(k)}>0$. On $\{0<|z_a|<r_a\}$, $v_k$ solves $\Delta_{g_0}v_k=e^{2u_{\refm}^{(k)}}(e^{2v_k}-1)$. A negative local minimum of $v_k$ at $0$ is excluded by~\eqref{eq:troy-vk}, and one in $\{0<|z_a|<r_a\}$ is excluded because $\Delta v_k<0$ there. This proves the local minimum principle
\begin{equation}\label{eq:troy-min}
\min_{D_a}v_k\ge\min\Bigl(0,\ \min_{\partial D_a}v_k\Bigr).
\end{equation}

On $S\setminus Q$, $w_k^{\harm}$ solves
\begin{equation}\label{eq:troy-harm}
\Delta_{g_0^{(k)}}w_k^{\harm}-e^{2u_{\harm}^{(k)}}e^{2w_k^{\harm}}
=F_k^{\harm}:=K_{g_0^{(k)}}-\Delta_{g_0^{(k)}}u_{\harm}^{(k)}.
\end{equation}
Since $\Delta_{g_0}u_{\harm}^{(k)}\equiv 0$ and $K_{g_0}\equiv 0$ on $\bigcup_a D_a$, the functions $F_k^{\harm}$ lie in $C^\infty(S)$, vanish on $\bigcup_a D_a$, and converge in $C^\infty(S)$ to $F^{\harm}$. By Gauss--Bonnet, $\int_S F_k^{\harm}\,dA_{g_0^{(k)}}=2\pi\chi(S,\gamma^{(k)})\le -c_4<0$ uniformly. On $\{0<|z_a|<r_a\}$ we have $\Delta_{g_0}w_k^{\harm}>0$. Near $0$, $w_k^{\harm}(z_a)=h_k(z_a)+\ln(2t_a^{(k)})+e^{2v_k(0)}|z_a|^{2t_a^{(k)}}+O(|z_a|^{2t_a^{(k)}+1}+|z_a|^{4t_a^{(k)}})$ has circle average strictly larger than $w_k^{\harm}(0)$. Thus the maximum of $w_k^{\harm}$ lies in $S\setminus\bigcup_a D_a$, where $e^{2u_{\harm}^{(k)}}\ge c_1>0$ and $|F_k^{\harm}|\le C_2$ uniformly. It follows that $w_k^{\harm}\le M_1$ uniformly on $S$.

Integrate~\eqref{eq:troy-harm} over $S\setminus\bigcup_a\{|z_a|<\eps\}$ and let $\eps\downarrow 0$. By~\eqref{eq:troy-vk} the boundary flux is $O(\eps+\eps^{2t_a^{(k)}})\to 0$, and therefore
\[
\int_S e^{2u_{\harm}^{(k)}}e^{2w_k^{\harm}}\,dA_{g_0^{(k)}}=-2\pi\chi(S,\gamma^{(k)})\ge c_4>0.
\]
Using $w_k^{\harm}\le M_1$, fix $\delta\in(0,r_a)$ so small that for all large $k$,
\[
\sum_a\int_{|z_a|<\delta}e^{2u_{\harm}^{(k)}}e^{2M_1}\,dA
=\sum_a e^{2M_1}\frac{\pi}{t_a^{(k)}}\delta^{2t_a^{(k)}}\le\frac{c_4}{2}.
\]
On the compact connected subsurface $K_\delta:=S\setminus\bigcup_a\{|z_a|<\delta\}$, we have $\int_{K_\delta}e^{2u_{\harm}^{(k)}}e^{2w_k^{\harm}}\,dA\ge c_4/2$, so $\sup_{K_\delta}w_k^{\harm}\ge -M_2$. On $K_{\delta/2}$, the non-negative function $M_1-w_k^{\harm}$ solves $\Delta_{g_0^{(k)}}(M_1-w_k^{\harm})=-G_k$ with $|G_k|=|e^{2u_{\harm}^{(k)}}e^{2w_k^{\harm}}+F_k^{\harm}|\le C_6$ uniformly. By the elliptic Harnack inequality on $K_\delta\subset K_{\delta/2}$, $\inf_{K_\delta}w_k^{\harm}\ge -M_3$ uniformly. In particular, $v_k=w_k^{\harm}-(u_{\refm}^{(k)}-u_{\harm}^{(k)})\ge -M_4$ on $\partial D_a\subset K_\delta$, and~\eqref{eq:troy-min} gives $v_k\ge\min(0,-M_4)$ on $D_a$. Thus $|v_k|\le M_0$ uniformly on $S$.

By interior elliptic regularity on $S\setminus Q$ and uniqueness in~\cite[Thm.~A]{Tro91}, $v_k\to v$ in $C^\infty_{\mathrm{loc}}(S\setminus Q)$. Let $\eps>0$. Since $|v_k|\le M_0$ and $t_a^{(k)}\to t_a>0$, we can choose $r_\eps\in(0,r_a/2)$ so that $\int_0^{r_\eps}e^{u_{\refm}^{(k)}(r)+M_0}\,dr\le\frac{C_0}{t_a^{(k)}}r_\eps^{t_a^{(k)}}<\eps$ for all large $k$. Every disk $D_a(r_\eps):=\{|z_a|\le r_\eps\}$ then has both $d_k$- and $d$-diameter less than $2\eps$. On $K_\eps:=S\setminus\bigcup_a D_a(r_\eps/2)$ we have $(1-\eps)g\le g_k\le(1+\eps)g$ for large $k$. Take a $d$-shortest curve between $x,y\in S$ and replace its part between the first entry into and the last exit from each $D_a(r_\eps)$ by a $d_k$-shortest path inside $D_a(r_\eps)$. This shows that $d_k(x,y)\le(1+\eps)d(x,y)+2(n+m)\eps$, and symmetrically $d(x,y)\le(1+\eps)d_k(x,y)+2(n+m)\eps$. Letting $\eps\downarrow 0$ proves part~(2) and the continuity of $(c,\gamma)\mapsto[d_{c,\gamma}]$ in part~(1).

\emph{Part B (Continuity of the inverse in part~(1)).}
Suppose $d_k\to d$ uniformly on $S\times S$ after pulling back by homeomorphisms fixing $Q$ pointwise and isotopic to $\id_S$ relative to $Q$. When $3g-3+n+m\ge 1$, Lemma~\ref{lem:punct-len} (with $h_0=d$) gives $\inf_{k\ge k_*}\sys_{np}(S\setminus Q,d_k)\ge s_0>0$. If $(g,n,m)=(0,3,0)$, set $s_0:=+\infty$. We first show that the cone angles converge.

Set $\delta_{\mathrm{sep}}:=\min_{a\ne b}d(q_a,q_b)$ and $r_{\mathrm{per}}:=\min_{b\in P}2\arcsinh(\sinh(\frac{1}{2}\delta_{\mathrm{sep}})\sin(\theta_b/2))\in(0,\infty]$, where both are understood as $+\infty$ when $|Q|=1$, and define
\[
r:=\frac{1}{8}\min\bigl(s_0,\ \sys_{np}(S\setminus Q,d),\ \delta_{\mathrm{sep}},\ r_{\mathrm{per}}\bigr)>0.
\]
We claim that for all large $k$ the open ball $B_{2r}^{d_k}(q_a)$ is an embedded hyperbolic cone-disk in $(S,d_k)$. It contains no other puncture $q_b\ne q_a$, since $d_k(q_a,q_b)>\frac{1}{2}\delta_{\mathrm{sep}}\ge 4r$. Suppose it is not embedded, and let $\sigma$ be a minimal-radius simple $d_k$-geodesic loop based at $q_a$ inside $B_{2r}^{d_k}(q_a)$; its length is less than $4r$.
\begin{itemize}
\item By Gauss--Bonnet, $\sigma$ cannot bound an unpunctured disk in $S\setminus Q$ or a once-punctured disk enclosing $q_b\ne q_a$ with $\gamma_b^{(k)}\ge\pi$.
\item If $\sigma$ bounds a once-punctured disk enclosing $q_b\in P$ with $\gamma_b^{(k)}\in(\theta_b,\pi)$, then we unfold it to a hyperbolic isosceles triangle and find
\[
\len_{d_k}(\sigma)\ge 2\arcsinh(\sinh(d_k(q_a,q_b))\sin(\gamma_b^{(k)}/2))\ge r_{\mathrm{per}}\ge 8r,
\]
which is impossible.
\item Otherwise, pushing $\sigma$ slightly off $q_a$ into $S\setminus Q$ produces an essential non-peripheral simple closed curve of length less than $4r\le s_0/2$. This contradicts $\sys_{np}(S\setminus Q,d_k)\ge s_0$.
\end{itemize}

Choose $N\in\N$ so that $\Delta\theta:=\gamma_a/N<\min(\pi/4,\theta_a/4)$ (setting $\theta_a:=2\pi$ for $q_a\in V$). Then $2\Delta\theta<\gamma_a^{(k)}/2$ for all $k$. Pick $N$ equally spaced points $x_0,\dots,x_N=x_0$ in cyclic order around $\partial B_r^d(q_a)$. For large $k$, $d_k(q_a,x_i)\to r$, $d_k(x_i,x_{i+1})\to d(x_i,x_{i+1})<2r$, and $d_k(x_{i-1},x_{i+1})\to d(x_{i-1},x_{i+1})=2\arcsinh(\sinh r\sin\Delta\theta)>0$. On the embedded cone-disk $B_{2r}^{d_k}(q_a)$, the unsigned angle $|\Delta\theta_i^{(k)}|\in(0,\pi)$ between $[q_a,x_i]_{d_k}$ and $[q_a,x_{i+1}]_{d_k}$ satisfies
\[
\cos\bigl(|\Delta\theta_i^{(k)}|\bigr)=\frac{\cosh d_k(q_a,x_i)\cosh d_k(q_a,x_{i+1})-\cosh d_k(x_i,x_{i+1})}{\sinh d_k(q_a,x_i)\sinh d_k(q_a,x_{i+1})}\longrightarrow\cos(\Delta\theta).
\]
Since $d_k(x_{i-1},x_{i+1})\to d(x_{i-1},x_{i+1})>0$ rules out fold-backs, all signed increments $\Delta\theta_i^{(k)}$ have the same sign for large $k$. The piecewise $d_k$-geodesic loop $\sigma_k:=*_{i=0}^{N-1}[x_i,x_{i+1}]_{d_k}$ stays close to $\partial B_r^d(q_a)$ in $B_{2r}^d(q_a)\setminus\{q_a\}$ and has winding number $\pm 1$ around $q_a$. Therefore $\gamma_a^{(k)}=\sum_{i=0}^{N-1}|\Delta\theta_i^{(k)}|\to N\Delta\theta=\gamma_a$.

It remains to show that the conformal classes $c_k$ converge. If $(g,n,m)=(0,3,0)$, $\Teich(S^2,Q)$ is a point. Otherwise $3g-3+n+m\ge 1$ and $\sys_{np}(S\setminus Q,d_k)\ge s_0>0$. We claim that the $c_k$ stay in a compact subset of the moduli space $\mathcal{M}(S,Q)$. If not, Mumford's compactness criterion provides essential non-peripheral simple closed curves $\gamma_k\subset S\setminus Q$ admitting embedded conformal annuli $A_k\cong(\R/2\pi\Z)\times[0,M_k]$ in $(S\setminus Q,c_k)$ with $M_k\to+\infty$. Writing $g_k=\rho_k(\varphi,t)^2(d\varphi^2+dt^2)$ on $A_k$, we have by Cauchy--Schwarz
\[
s_0^2\le\len_{d_k}(\gamma_k)^2\le\frac{2\pi}{M_k}\Area_{d_k}(A_k)\le\frac{2\pi}{M_k}\bigl(-2\pi\chi(S,\theta)\bigr)\longrightarrow 0,
\]
a contradiction. Choose pure mapping classes $\phi_k\in\mathrm{PMod}^+(S,Q)$ (fixing $Q$ pointwise) that bring $c_k$ to $\tilde c_k:=\phi_k^*c_k$ in a compact fundamental domain $K_0\subset\Teich(S,Q)$. Along any subsequence with $\tilde c_k\to c_*\in K_0$, Part~A gives $\tilde d_k:=\phi_k^*d_k\to d_*:=d_{c_*,\gamma}$ uniformly on $S\times S$ fixing $Q$. Thus $\phi_k\colon(S,Q,d_*)\to(S,Q,d)$ are $o(1)$-isometries. By a diagonal extraction on a countable dense subset of $S$, a subsequence converges uniformly to an isometry $f\colon(S,Q,d_*)\to(S,Q,d)$ fixing $Q$ pointwise. The maps $f^{-1}\circ\phi_k$ converge uniformly to $\id_S$ and fix $Q$. For large $k$ they act trivially on a finite generating set of $\pi_1(S\setminus Q)$, and by the Baer--Epstein theorem~\cite{FM12} they are isotopic to $\id_S$ relative to $Q$. Thus $[\phi_k]=[f]$ is eventually constant, and $c_k=(\phi_k^{-1})^*\tilde c_k\to(f^{-1})^*c_*=c$ in $\Teich(S,Q)$.
\end{proof}

\subsection{Future-convex hulls}\label{sec:hull}
Fix $h_L\in\Teich_{S,n,\theta}$. For any $M=M(h_L,h_R)\in\GH_{S,n,\theta}$ and any finite non-empty subset $K\subset M$, define the future-convex hull of $K$ in $M$ by
\begin{equation}\label{eq:hull-def}
\begin{split}
C^+(K):=\bigcap\bigl\{J^+(\Sigma'):\ &\Sigma'\subset M\text{ closed achronal locally future-convex}\\
&\text{Cauchy surface with }K\subset J^+(\Sigma')\bigr\}.
\end{split}
\end{equation}
Set $B^-(M):=I^-(\partial_-\CC(M))$.

\begin{proposition}\label{prop:hull}
Fix $h_L\in\Teich_{S,n,\theta}$ and $M=M(h_L,h_R)\in\GH_{S,n,\theta}$.
\begin{enumerate}[label=(\arabic*)]
\item For every finite non-empty $K\subset M$, there exists $K_0\ll -1$ such that $J^+(S_{K_0})\supset C^+(K)\supset J^+(\partial_-\CC(M))$, where $S_{K_0}\subset B^-(M)$ is the smooth constant-curvature $K_0$-surface of~\cite[Thm.~1.1 and Prop.~4.4(1)]{CS20}. The past boundary $\Sigma(K):=\partial_- C^+(K)$ is a compact strictly spacelike future-convex Cauchy surface. It is ruled away from $K$, and its induced metric on $\Sigma(K)\setminus K$ is locally hyperbolic ($K\equiv -1$).
\item For $K=\{p_1(t_1),\dots,p_n(t_n),x_1,\dots,x_m\}\subset M$ with $p_j(t_j)\in L_j$ and pairwise distinct $x_k\in M\setminus\Sing$,
\begin{equation}\label{eq:ext-crit}
\alpha_j\bigl(\Sigma(K)\bigr)>\theta_j\iff p_j(t_j)\notin C^+\bigl(K\setminus\{p_j(t_j)\}\bigr),
\qquad
\beta_k\bigl(\Sigma(K)\bigr)>2\pi\iff x_k\notin C^+\bigl(K\setminus\{x_k\}\bigr).
\end{equation}
Every strictly extreme configuration satisfies $K\subset B^-(M)$.
\item Around any $(h_{R,0},K_0)$ with $K_0\subset J^-(\partial_-\CC(M_0))$, pick $K_-\ll -1$ so that $S_0(h_R):=S_{K_-}(M(h_L,h_R))\subset B^-(M(h_L,h_R))$ (continuous in $h_R$ by~\cite[Thms.~1.1 and~1.2]{CS20}, or deformed on a neighborhood $U$ by~\cite[Lem.~6.2]{BS09}) lies strictly in the past of $K_0$ for $h_R\in U$. The future normal exponential map
\begin{equation}\label{eq:exp-triv}
\exp^+_{S_0(h_R)}\colon S\times(0,\pi/2)\longrightarrow I^+\bigl(S_0(h_R)\bigr)\cap I^-\bigl(S_0(h_R)^*\bigr)\subset M(h_L,h_R)
\end{equation}
is a homeomorphism that fixes $L_j=\{p_j\}\times(0,\pi/2)$, and its image contains $K_0\cup\CC(M_0)$. Let $\mathcal{C}_{h_L}$ be the configuration bundle of tuples $(h_R,t_1,\dots,t_n,x_1,\dots,x_m)$ with $K\subset J^-(\partial_-\CC(M))$. The maps~\eqref{eq:exp-triv} make it a topological manifold (with boundary at $\partial_-\CC(M)$) of dimension $6g-6+3n+3m$. In this trivialization, $(h_R,K)\mapsto C^+(K)$ is continuous in the Hausdorff topology for all finite $K\subset J^-(\partial_-\CC(M))$. Hence the strictly extreme locus $\mathcal{U}^{\ext}:=\{(h_R,K)\in\mathcal{C}_{h_L}:q\notin C^+(K\setminus\{q\})\ \forall q\in K\}\subset\{K\subset B^-(M)\}$ is open in $\mathcal{C}_{h_L}$ and non-empty. Define $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$ as the discrete covering space of $\mathcal{U}^{\ext}$ that records the isotopy class $[\zeta]$ relative to $P\cup V$ of the marking $\zeta\colon(S,P\cup V)\to(\Sigma(K),K)$, compatible with the marking of $M$ relative to $P$. Then $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$ is a non-empty topological manifold without boundary of dimension $6g-6+3n+3m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By~\cite[Prop.~4.4(1)]{CS20}, the smooth future-convex $K_0$-surfaces $S_{K_0}$ exhaust $B^-(M)$ as $K_0\to-\infty$, so $K\subset I^+(S_{K_0})$ for $K_0\ll -1$. Every $J^+(\Sigma')$ contains $\CC(M)$ by~\cite[Lem.~4.9]{BS09}. Thus $\Sigma(K)=\partial_- C^+(K)$ lies in the compact slab $J^+(S_{K_0})\cap J^-(\partial_-\CC(M))$ and is closed, achronal and locally future-convex. By Theorem~\ref{thm:strict-sp} it is strictly spacelike everywhere. Near any $x\in\Sigma(K)\setminus K$, the cutting-off and local pleating argument of~\cite[Lem.~5.2 and Prop.~5.5]{BS09} applies in a small neighborhood disjoint from $K$. It shows that $\Sigma(K)$ is ruled away from $K$ and that the induced metric on $\Sigma(K)\setminus K$ is locally hyperbolic.

(2) We begin with $(\Rightarrow)$. If $\alpha_j(\Sigma(K))>\theta_j$, then Proposition~\ref{prop:gb-particle}(3) gives $g(\alpha)>0$ on $\R/\theta_j\Z$, so $\Sigma(K)$ rises strictly above $H_{t_j}$ near $p_j(t_j)$. For small $\delta>0$, the plane $H_{t_j+\delta}$ cuts from $C^+(K)$ a compact cap that contains $p_j(t_j)$ and does not meet $K':=K\setminus\{p_j(t_j)\}$ or $\CC(M)$. If we replace this cap by $H_{t_j+\delta}\cap C^+(K)$, we obtain a closed future-convex Cauchy subset that contains $K'$ but not $p_j(t_j)$, and hence $p_j(t_j)\notin C^+(K')$. Suppose now that $\beta_k(\Sigma(K))>2\pi$. By Gauss--Bonnet for Euclidean convex cones, $G(x_k)\subset\Hy^2$ has non-empty interior. An interior normal $n_0\in\Int(G(x_k))$ defines a supporting plane $\Pi_0$ that, near $x_k$, meets $\Sigma(K)$ only at $x_k$ ($g(\alpha)>0$ on $\R/2\pi\Z$). A small shift of $\Pi_0$ to the future cuts off a compact cap around $x_k$ disjoint from $K'$ and $\CC(M)$, so $x_k\notin C^+(K')$.

For $(\Leftarrow)$, suppose $q_0\in K$ satisfies $q_0\notin C^+(K')$, where $K':=K\setminus\{q_0\}$, and set $\Sigma':=\partial_- C^+(K')$. Since $\Sigma(K)\subset J^-(\Sigma')$ is compact and $q_0\in\Sigma(K)\cap I^-(\Sigma')$, the maximum timelike distance $\delta_*:=\max_{q\in\Sigma(K)}d(q,\Sigma')\in(0,\pi/2)$ is attained at some $q_*\in\Sigma(K)\cap I^-(\Sigma')$. Thus $\Sigma(K)\subset J^+(\Sigma'_{-\delta_*})$, and $\Sigma(K)$ meets $\Sigma'_{-\delta_*}:=\{y\in I^-(\Sigma'):d(y,\Sigma')=\delta_*\}$ at $q_*$.

Let $q'\in\Sigma'$ realize $d(q_*,\Sigma')=\delta_*$. Since $q'$ maximizes $x\mapsto d(q_*,x)$ on $\Sigma'$, we have $\Sigma'\subset J^-(S_{\delta_*}(q_*))$ near $q'$. Here the sphere $S_{\delta_*}(q_*)=\{d(q_*,x)=\delta_*\}$ is smooth and strictly future-convex, with tangent plane $\Pi:=T_{q'}S_{\delta_*}(q_*)$ orthogonal to $[q_*,q']$. By convexity of $\Sigma'$, $\Pi$ is the unique supporting plane to $\Sigma'$ at $q'$. If $q'\in L_j$, moving away from $q'$ along $\Sigma'$ strictly increases $d(q_*,\cdot)$ unless $q_*\in L_j$ and $\Pi=H_{t(q')}$. The equidistant surface $\Pi_{-\delta_*}$ is smooth and uniformly strictly future-convex with principal curvatures $+\tan\delta_*>0$, and it passes through $q_*$. For $y\in\Sigma(K)$ near $q_*$ we have $d(y,\Pi)\le d(y,\Sigma')\le\delta_*$, so $\Sigma(K)\subset J^+(\Pi_{-\delta_*})$ locally near $q_*$.

We claim that $q_*=q_0$. The point $q_*$ cannot lie in $K'$, since $d(K',\Sigma')=0<\delta_*$. It cannot lie in $\Sigma(K)\setminus K$ either, because $\Sigma(K)\setminus K$ is ruled, while no ambient geodesic tangent to $\Pi_{-\delta_*}$ stays in $J^+(\Pi_{-\delta_*})$. This proves the claim.

Consider first the case $q_0=p_j(t_j)$, and suppose for contradiction that $\alpha_j(\Sigma(K))=\theta_j$. By Proposition~\ref{prop:gb-particle}(3), $\Sigma(K)$ is orthogonal to $L_j$ at $p_j(t_j)$ and no bending line ends at $p_j(t_j)$. Choose $\eps>0$ with $B_\eps^d(p_j)\cap K'=\emptyset$. The ball $(B_\eps^d(p_j),d_\Sigma)$ is a hyperbolic cone-disk of angle $\theta_j<\pi$. A geodesic chord passing within distance $h<h_0:=\arctanh(\tanh\eps\cos(\theta_j/2))>0$ of $0$ subtends the angle $2\arccos(\tanh h/\tanh\eps)>\theta_j$ and must intersect itself in $B_\eps^d(p_j)$. Thus no bending line enters $B_{h_0}^d(p_j)$, and $\Sigma(K)\cap B_{h_0}^d(p_j)\subset H_{t_j}$. This contradicts $\Sigma(K)\subset J^+(\Pi_{-\delta_*})$. Indeed, if $\Pi$ is not horizontal, then $\Pi_{-\delta_*}$ has positive slope along some ray at $p_j(t_j)$, while if $\Pi$ is horizontal, then $\Pi_{-\delta_*}$ satisfies $t-t_j=\frac{1}{2}\tan(\delta_*)r^2+O(r^4)>0$ for $r>0$. Hence $\alpha_j(\Sigma(K))>\theta_j$.

Now let $q_0=x_k\in V$. Center a regular Klein chart at $x_k=0$ with tangent plane $\{z_3=0\}$ to $\Pi_{-\delta_*}$ and pick $r>0$ with $B_r(0)\cap K'=\emptyset$. On $B_r(0)$, $\Sigma(K)$ is the graph of a convex function $f$ with $f(0)=0$ and $f(z)\ge c|z|^2$, where $c=\frac{1}{4}\tan\delta_*>0$. For every $p\in\R^2$ with $|p|<cr/2$, the function $z\mapsto f(z)-p\cdot z$ vanishes at $0$ and is at least $\frac{1}{2}cr^2>0$ on $\partial B_r(0)$. Hence it has an interior minimum $z_p\in B_r(0)$, and $p\in\partial f(z_p)$. Thus $\partial f(B_r(0))\supset B_{cr/2}(0)$, and $\Area_{\Hy^2}(G(B_r(0)))>0$. Since $\Sigma(K)$ is ruled ($K\equiv -1$) on $B_r(0)\setminus\{0\}$, we have $\Area_{\Hy^2}(G(B_r(0)\setminus\{0\}))=0$. It follows that $\beta_k(\Sigma(K))-2\pi=\Area_{\Hy^2}(G(x_k))=\Area_{\Hy^2}(G(B_r(0)))>0$, that is, $\beta_k(\Sigma(K))>2\pi$.

Finally, since $\CC(M)\subset C^+(K\setminus\{q\})$, every $q\in K$ with $q\notin C^+(K\setminus\{q\})$ lies in $B^-(M)$.

(3) We apply~\cite[Lems.~4.3(3), 4.4, and~6.2]{BS09} and~\cite[Prop.~2.7]{CS20} to $S_0(h_R)=S_{K_-}(M(h_L,h_R))$. They show that the map~\eqref{eq:exp-triv} is a homeomorphism onto $I^+(S_0(h_R))\cap I^-(S_0(h_R)^*)$, and this set contains $K_0\cup\CC(M_0)$ since $S_0(h_R)^*\subset B^+(M)$. To prove Hausdorff continuity, let $(h_{R,r},K_r)\to(h_R,K)$ in $\mathcal{C}_{h_L}$. All $C^+(K_r)$ lie in a fixed compact slab $S\times[\delta_1,\pi/2-\delta_1]$ for large $r$. Any Hausdorff subsequential limit $\Omega_\infty$ of $C^+(K_r)$ is a closed locally future-convex Cauchy subset of $M(h_L,h_R)$ containing $K$, so $\Omega_\infty\supset C^+(K)$.

For the reverse inclusion $\Omega_\infty\subset C^+(K)$, fix small $\eps>0$ and consider the past equidistant surface $\Sigma_{-\eps}:=\{y\in I^-(\Sigma(K)):d(y,\Sigma(K))=\eps\}\subset I^-(\Sigma(K))$, which meets each $L_j$ at height $t_j(\eps)<t_j$. Near every $p_j\in P$, the surface $\Sigma_{-\eps}$ rises strictly above $H_{t_j(\eps)}$. If $\alpha_j(\Sigma_{-\eps})>\theta_j$, this holds because $g_\eps(\alpha)>0$ on $\R/\theta_j\Z$ by Proposition~\ref{prop:gb-particle}(3). If $\alpha_j(\Sigma_{-\eps})=\theta_j$, then the barrier $\Pi_{-\eps}$ from part~(2) is horizontal, and $t-t_j(\eps)\ge\frac{1}{2}\tan(\eps)r^2+O(r^4)>0$ for small $r>0$. At every $p_j\in P$, choose $\delta_j\in(0,\frac{1}{2}(t_j-t_j(\eps)))$ so small that the cap $\Sigma_{-\eps}\cap I^-(H_{t_j(\eps)+\delta_j})$ is a compact disk in $\AdS^3_{\theta_j}$ disjoint from $K$, and replace it by the horizontal disk $H_{t_j(\eps)+\delta_j}\cap J^+(\Sigma_{-\eps})$. This yields a closed achronal locally future-convex Cauchy surface $\widetilde\Sigma_{\eps,\delta}\subset I^-(K)$. It coincides with $H_{t_j(\eps)+\delta_j}$ near every $L_j$, so it is orthogonal to all $L_j$, and it converges in the Hausdorff topology to $\Sigma(K)$ as $\eps,\delta_j\downarrow 0$.

By~\cite[Lem.~4.2]{BS09} we can smooth $\widetilde\Sigma_{\eps,\delta}$ to a smooth strictly future-convex orthogonal surface $S_\eps\subset I^-(K)$, which deforms continuously to $S_{\eps,r}\subset M(h_L,h_{R,r})$ by~\cite[Lem.~6.2]{BS09}. For large $r$, $K_r\subset I^+(S_{\eps,r})$, so $C^+(K_r)\subset J^+(S_{\eps,r})$ and $\Omega_\infty\subset J^+(S_\eps)$. As $\eps,\delta_j\downarrow 0$ we obtain $\Omega_\infty\subset C^+(K)$, which proves Hausdorff continuity.

The set $\mathcal{U}^{\ext}$ is open: if $(h_{R,r},K_r)\to(h_R,K)$ with $q_{a,r}\in C^+(K_r\setminus\{q_{a,r}\})$, then $q_a\in C^+(K\setminus\{q_a\})$ in the Hausdorff limit. To see that it is non-empty, consider the Fuchsian spacetime $M(h_L,h_L)$ ($g=-dt^2+\cos^2 t\,h_L$) and place all $n+m$ points of $K$ on the strictly future-convex equidistant slice $\{t=-\pi/6\}$, with $p_j$ at $\{p_j\}\times\{-\pi/6\}$ and $x_k$ distinct in $S^\circ\times\{-\pi/6\}$. Bumping $\{t=-\pi/6\}$ slightly upward in a small ball around any single $q\in K$ preserves strict future-convexity and separates $q$ from $(K\setminus\{q\})\cup H_0$, so $q\notin C^+(K\setminus\{q\})$. Finally, recording $[\zeta]$ relative to $P\cup V$ defines a discrete covering $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)\to\mathcal{U}^{\ext}$ whose fibers are pure point-pushing classes of $V$ in $S\setminus P$ (trivial when $m=0$; cf.~\cite[\S3.4.5]{Pro25}).
\end{proof}

\subsection{Convergence of the induced metrics}\label{sec:brouwer-conv}

\begin{proposition}\label{prop:metric-conv}
Let $M_r=M(h_{L,r},h_{R,r})\to M=M(h_L,h_R)$ in $\GH_{S,n,\theta}$, and let $\Sigma_r\subset M_r$ be future-convex spacelike Cauchy surfaces contained in $\{c_0\le\ct_r\le\pi/2\}$ for a uniform $c_0>0$. Suppose that in the trivialization~\eqref{eq:exp-triv} they converge in the Hausdorff topology to a closed achronal locally future-convex Cauchy surface $\Sigma\subset M$. Assume also that the marked metrics $d_r$ on $(S,P)$ (or $(S,P\cup V)$) converge uniformly to $d$.
\begin{enumerate}[label=(\arabic*)]
\item $\Sigma$ is strictly spacelike everywhere. Moreover, there exist marked homeomorphisms $\Psi_r\colon(\Sigma,P)\to(\Sigma_r,P)$ fixing $P$ pointwise and converging uniformly to $\id_\Sigma$ such that
\[
\sup_{p,q\in\Sigma}\bigl|d_{\Sigma_r}\bigl(\Psi_r(p),\Psi_r(q)\bigr)-d_\Sigma(p,q)\bigr|\longrightarrow 0.
\]
\item $(\Sigma,d_\Sigma)$ is marked isometric to $(S,d)$ relative to $P$. If $d_r\to d$ fixing $P\cup V$ pointwise and the marked points $q_{a,r}\in\Sigma_r$ converge to distinct points $q_a\in\Sigma$, then $(\Sigma,d_\Sigma)$ is marked isometric to $(S,d)$ relative to $P\cup V$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (The maps $\Psi_r$).}
Pick $K_-\ll -1$ so that $S_0:=S_{K_-}(M)\subset B^-(M)$ lies inside $\{\ct<c_0/2\}$~\cite[Prop.~4.4(1)]{CS20}, and set $S_0(M_r):=S_{K_-}(M_r)\subset\{\ct_r<3c_0/4\}$. These surfaces depend continuously on $M_r$ by~\cite[Thms.~1.1 and~1.2]{CS20} (or are obtained by the deformation of~\cite[Lem.~6.2]{BS09}). By~\eqref{eq:exp-triv}, the maps $\Phi_r:=\exp^+_{S_0(M_r)}\colon S\times(0,\pi/2)\to M_r$ are homeomorphisms onto their images that send $\{p_j\}\times(0,\pi/2)$ onto $L_{j,r}$. For all large $r$, the sets $\Sigma_r$, $\Sigma$, and $\CC(M_r)$ lie in the image of a compact slab $S\times[\delta_1,\pi/2-\delta_1]$. Each timelike geodesic $t\mapsto\Phi_r(x,t)$ meets $\Sigma_r$ and $\Sigma$ at unique times $t_r(x),t_\infty(x)\in[\delta_1,\pi/2-\delta_1]$, and $t_r\to t_\infty$ uniformly on $S$ by Hausdorff convergence. We set $\Psi_r(\Phi_\infty(x,t_\infty(x))):=\Phi_r(x,t_r(x))$. This defines marked homeomorphisms $\Psi_r\colon(\Sigma,P)\to(\Sigma_r,P)$ that fix $P$ pointwise and converge uniformly to $\id_\Sigma$.

\emph{Step 2 (Uniform bounds in charts).}
By Theorem~\ref{thm:strict-sp}, $\Sigma$ is strictly spacelike everywhere. Cover $\Sigma$ by finitely many open charts $\{U_a\}$ consisting of regular affine Klein charts on $M\setminus\Sing$ and particle Klein wedges $W_{\theta_j}$ around each $p_j\in L_j$. On each chart, $\Sigma_r$ and $\Sigma$ are convex graphs with $f_r\to f$ uniformly. We claim that they are uniformly strictly spacelike, that is, $c_1 g_{\Euc}\le g_r\le C_1 g_{\Euc}$. On a regular chart, supporting planes to $\Sigma_r$ with $\|p_r\|\to 1$ would subconverge to a lightlike supporting plane to $\Sigma$, contradicting Theorem~\ref{thm:strict-sp}.

On a particle wedge $W_{\theta_j}$, shift coordinates so that $f_r(0)=0$, and suppose that $z_r=u_r e_{\alpha_r}\to 0$ with $\alpha_r\to\alpha_*$, and that $p_r\in\partial f_r(z_r)$ converge to a unit vector $p_\infty=e_{\alpha_0}$. By Harnack's inequality on $\Sigma_r$ (Proposition~\ref{prop:gb-particle}(3), $\theta_j<\pi$), $f_r\ge 0$ on $W_{\theta_j}$. The inequality $0=f_r(0)\ge f_r(z_r)-p_r\cdot z_r$ then gives $p_r\cdot e_{\alpha_r}\ge 0$ and $|\alpha_0-\alpha_*|\le\pi/2$. For small $\eps>0$, set $\alpha_\eps:=\alpha_0-\eps$ if $\alpha_0\ge\alpha_*$ and $\alpha_\eps:=\alpha_0+\eps$ if $\alpha_0<\alpha_*$. Thus $\alpha_\eps$ moves from $\alpha_0$ toward $\alpha_*$ and lies in the universal-cover Euclidean convex sector of width $\pi-\eps$ centered at $\alpha_*$. By convexity of $f_r$, $f_r(se_{\alpha_\eps})\ge f_r(z_r)+p_r\cdot(se_{\alpha_\eps}-z_r)$. Letting $r\to\infty$, dividing by $s$, and letting $s\downarrow 0$ and then $\eps\downarrow 0$, we obtain $g(\alpha_0)\ge 1$, which contradicts Theorem~\ref{thm:strict-sp}.

\emph{Step 3 (Convergence of distances).}
For the upper bound, let $\gamma\colon[0,1]\to\Sigma$ be a constant-speed Lipschitz curve ($\|\gamma'\|_d=L>0$ almost everywhere; the case $L=0$ is trivial) and set $E_P:=\gamma^{-1}(P)$. At every Lebesgue density point $t\in E_P$, $\gamma'(t)=0$, so $\Leb^1(E_P)=0$. Given $\eta>0$, cover $E_P$ by finitely many open intervals whose union $U_\eta\subset[0,1]$ has total length less than $\eta$. The compact complement $[0,1]\setminus U_\eta$ maps into $\Sigma\setminus P$, and its image is covered by finitely many regular Klein charts from Step~2. In each chart we lift $\gamma$ to $\gamma_r(t):=(c(t),f_r(c(t)))$. By Lemma~\ref{lem:klein-len}(1), $\len_{\Sigma_r}(\gamma_r|_{[0,1]\setminus U_\eta})\to\len_\Sigma(\gamma|_{[0,1]\setminus U_\eta})$. Since $c_1 g_{\Euc}\le g_r\le C_1 g_{\Euc}$, we can join the endpoints of the finitely many intervals of $U_\eta$, and the points $\Psi_r(\gamma(0)),\Psi_r(\gamma(1))$, by curves on $\Sigma_r$ of total $d_{\Sigma_r}$-length $O(\eta)+o(1)$. Letting $r\to\infty$ and then $\eta\downarrow 0$, we see that $\limsup_r d_{\Sigma_r}(\Psi_r(p),\Psi_r(q))\le d_\Sigma(p,q)$ uniformly on $\Sigma\times\Sigma$.

For the lower bound, let $\gamma_r\colon[0,1]\to\Sigma_r$ be constant-speed $d_{\Sigma_r}$-shortest paths ($\len_{\Sigma_r}(\gamma_r)\le D^*$). By Arzel\`a--Ascoli and $c_1 g_{\Euc}\le g_r\le C_1 g_{\Euc}$, we may assume that they converge uniformly in the slab $S\times[\delta_1,\pi/2-\delta_1]$ to a Lipschitz curve $\gamma_\infty\colon[0,1]\to\Sigma$, with $d\nu_r(t):=\|\gamma'_r(t)\|_{M_r}\,dt\rightharpoonup^*\nu=g_\nu(t)\,dt+\nu^s$. At almost every $t_0\in(0,1)$, either $t_0$ is a density point of $E_P:=\gamma_\infty^{-1}(P)$, and then $\gamma'_\infty(t_0)=0\le g_\nu(t_0)$, or $\gamma_\infty(t_0)\in M\setminus\Sing$. In the second case, Lemma~\ref{lem:klein-len}(2) on a small regular Klein chart around $\gamma_\infty(t_0)$ gives $g_\nu(t_0)\ge\|\gamma'_\infty(t_0)\|_M$. Integrating over $[0,1]$, we find $d_\Sigma(\gamma_\infty(0),\gamma_\infty(1))\le\len_\Sigma(\gamma_\infty)\le\liminf_r\len_{\Sigma_r}(\gamma_r)$. The two bounds on the compact space $\Sigma\times\Sigma$ prove part~(1).

\emph{Step 4 (The marking).}
Let $\iota_r\colon(S,d_r)\to(\Sigma_r,d_{\Sigma_r})$ be the marked isometries relative to $P$ (or $P\cup V$). In the $P\cup V$ case with distinct limits $q_{a,r}\to q_a\in\Sigma$, we first modify $\Psi_r$. Since $\Psi_r(q_k)\to q_k$ and $q_{k,r}\to q_k$ for each $v_k\in V$, there is a small ambient isotopy $\eta_r\to\id$ supported in disjoint $o(1)$-balls around $V$ that sends $\Psi_r(q_k)\mapsto q_{k,r}$. The map $\widetilde\Psi_r:=\eta_r\circ\Psi_r$ fixes $P\cup V$ pointwise, converges uniformly to $\id_\Sigma$, and satisfies $\widetilde\Psi_r^*d_{\Sigma_r}\to d_\Sigma$ uniformly. If only $P$ is marked, let $\widetilde\Psi_r:=\Psi_r$. Set $\kappa_r:=\widetilde\Psi_r^{-1}\circ\iota_r\colon S\to\Sigma$. By Arzel\`a--Ascoli, a subsequence of $\kappa_r$ converges uniformly to an orientation-preserving isometry $\kappa\colon(S,d)\to(\Sigma,d_\Sigma)$ fixing $P$ (or $P\cup V$). The maps $\kappa^{-1}\circ\kappa_r$ fix $P$ (or $P\cup V$) and converge uniformly to $\id_S$. For large $r$ they are isotopic to $\id_S$ relative to $P$ (or $P\cup V$) by the Baer--Epstein theorem~\cite{FM12}.
\end{proof}

\subsection{Properness and the proof of Corollary~\ref{cor:poly}}\label{sec:brouwer-proper}

\begin{proposition}\label{prop:proper}
Fix $h_L\in\Teich_{S,n,\theta}$. Let $(M_r,\Sigma_r,[\zeta_r])\in\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$ be a sequence whose induced metrics $d_r:=I_{h_L}(M_r,\Sigma_r,[\zeta_r])$ converge in $\mathcal{D}(S,P,>\theta;V)$ to $d\in\mathcal{D}(S,P,>\theta;V)$. Then $(M_r,\Sigma_r,[\zeta_r])$ has a convergent subsequence in $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$.
\end{proposition}

\begin{proof}
\emph{Step P1 (Collar lemma, after~\cite[Thm.~3.1]{DP07}).}
We verify that for every $m\in\Teich_{S,n,\theta}$, every $p_j\in P$, and every complete embedded geodesic $\ell\subset S\setminus P$ (simple closed geodesic or leaf of $\lambda\in\ML_{S,n}$),
\begin{equation}\label{eq:collar}
\cosh d_m(\ell,p_j)\ge\frac{1}{\sin(\theta_j/2)},
\qquad
\text{that is,}
\qquad
d_m(\ell,p_j)\ge v_j:=\arccosh\!\left(\frac{1}{\sin(\theta_j/2)}\right)>0.
\end{equation}
Suppose first that $\ell$ is a simple closed geodesic in $S\setminus P$, and extend $\ell$ to a pants decomposition $\mathcal{P}$ of $(S,P)$. If $p_j$ does not lie in a pair of pants $Y$ adjacent to $\ell$, any shortest path from $p_j$ to $\ell$ first crosses a boundary geodesic $\ell'\subset\partial Y$, and this reduces the claim to the adjacent case. Let $Y$ contain $p_j$ with $\ell\subset\partial Y$ and set $d_1:=d_m(\ell,p_j)$. We cut $Y$ along its shortest orthogonal seams into two congruent hyperbolic polygons. At $p_j$ the polygon has angle $A:=\theta_j/2<\pi/2$, adjacent to the perpendicular of length $d_1$ from $p_j$ to $\ell$. Its shape depends on $Y$:
\begin{itemize}
\item if $Y$ has two boundary geodesics $\ell,\ell'$ and one cone point $p_j$, the polygon is a pentagon $(d_1,\ell,c,\ell',d_2)$ with angles $(\pi/2,\pi/2,\pi/2,\pi/2,A)$;
\item if $Y$ has one boundary geodesic $\ell$ and two cone points $p_j,p_i$, it is a quadrilateral $(d_1,\ell,d_2,[p_j,p_i])$ with angles $(\pi/2,\pi/2,B,A)$, where $B:=\theta_i/2<\pi/2$.
\end{itemize}
Let $\sigma\colon[0,L]\to\Hy^2$ be the side leaving $p_j$ ($\sigma=d_2$ in the pentagon, $\sigma=[p_j,p_i]$ in the quadrilateral), and set $f(t):=d_{\Hy^2}(\sigma(t),\ell)>0$. At $t=0$, $\sigma$ meets $d_1\perp\ell$ at angle $A<\pi/2$, so $f'(0^+)=-\cos A<0$. At $t=L$, we have $f'(L^-)=\cos B>0$ in the quadrilateral, and $f'(L^-)=\cosh(\len c)/\cosh f(L)>0$ in the pentagon (since $\sigma\perp\ell'$ while $\ell',\ell\perp c$). Thus $f$ attains a strict interior minimum in $(0,L)$. The segment realizing it is a common perpendicular between $\sigma$ and $\ell$, so $\sigma$ and $\ell$ are ultra-parallel.

In $\R^{2,1}$, we normalize $\ell$ to have spacelike unit normal $N_\ell=(0,0,1)$ and put $p_j=(\cosh d_1,0,\sinh d_1)$. The normal to $\sigma$ is then $N_{\mathrm{top}}=(\sin A\sinh d_1,\cos A,\sin A\cosh d_1)$. Since $\sigma$ and $\ell$ are ultra-parallel, $\sin(\theta_j/2)\cosh d_1=\langle N_{\mathrm{top}},N_\ell\rangle_{2,1}=\cosh d_{\Hy^2}(\sigma,\ell)>1$, that is, $\cosh d_m(\ell,p_j)>1/\sin(\theta_j/2)$. Simple closed geodesics are dense in $\ML_{S,n}$, so~\eqref{eq:collar} holds for every lamination leaf.

\emph{Step P2 (Length monotonicity).}
Let $m_{f,r}\in\Teich_{S,n,\theta}$ be the induced hyperbolic cone-metric on $\partial_-\CC(M_r)$, and let $\gamma\subset S\setminus P$ be any essential non-peripheral simple closed curve. We compare the length of $\gamma$ on $\Sigma_r$ with its length on $\partial_-\CC(M_r)$. Fix small $\eps\in(0,\frac{1}{2}\inf_{\Sigma_r}\ct_r)$ and set $\Sigma_{r,-\eps}:=\{y\in I^-(\Sigma_r):d(y,\Sigma_r)=\eps\}$. This is a closed future-convex spacelike Cauchy surface strictly inside $B^-(M_r)=I^-(\partial_-\CC(M_r))$. By~\cite[Thm.~1.1 and Prop.~4.6]{CS20}, $B^-(M_r)$ is foliated by smooth strictly future-convex constant-curvature $K$-surfaces $\{S_K\}_{K\in(-\infty,-1)}$ orthogonal to all $L_j$, and $S_K\to\partial_-\CC(M_r)$ in the Hausdorff topology as $K\uparrow -1$. By~\cite[Prop.~3.6 and Lem.~3.11]{CS20}, the principal curvatures of each leaf $S_K$ are bounded by a constant $\Lambda(K)<\infty$, and both tend to $\sqrt{-1-K}$ at each $p_j$. For sufficiently small $s_0(K)\in(0,\arctan(1/\Lambda(K)))$, the past normal exponential map $\psi^K_{-s}(x):=\exp_x(-sn_K(x))$ embeds $S_K\times[0,s_0(K)]$ smoothly, fixes every $L_j$ pointwise, and contracts horizontal lengths: $I^K_s=I_K((\cos s\,E-\sin s\,B_K)\cdot,(\cos s\,E-\sin s\,B_K)\cdot)\le\cos^2(s)I_K\le I_K$.

Choose $K_{\min}<K_0(\eps)<-1$ with $S_{K_{\min}}\subset I^-(\Sigma_{r,-\eps})\subset I^-(S_{K_0(\eps)})$~\cite[Prop.~4.4(1)]{CS20}. Let $K\in[K_0(\eps),-1)$. Since $[K_{\min},K]$ is compact and $K'\mapsto S_{K'}$ is continuous~\cite[Rem.~4.8]{CS20}, there are finitely many leaves $S_{K_0}\succ S_{K_1}\succ\dots\succ S_{K_N}$ ($K_0=K$, $K_N=K_{\min}$) such that each $S_{K_{i+1}}$ lies in the embedded past normal collar $S_{K_i}\times(0,s_0(K_i))$. Set $\Sigma^{(i)}:=\partial_-(J^+(\Sigma_{r,-\eps})\cap J^+(S_{K_i}))$, so that $\Sigma^{(0)}=S_K$ and $\Sigma^{(N)}=\Sigma_{r,-\eps}$. For each $i=0,\dots,N-1$, let $\Phi_i\colon\Sigma^{(i)}\setminus P\to\Sigma^{(i+1)}\setminus P$ be the map equal to $\id$ on $\Sigma^{(i)}\cap\Sigma^{(i+1)}$ and to $\psi^{K_i}_{-s_i(x)}(x)$ on $\Sigma^{(i)}\setminus\Sigma^{(i+1)}\subset S_{K_i}\setminus P$. It is a homeomorphism that preserves free homotopy classes in $S\setminus P$ and is locally Lipschitz off $P$. Since $I^{K_i}_{s_i}(c',c')-(s'_i)^2\le I_{K_i}(c',c')$, it satisfies $\|(\Phi_i\circ c)'\|_{\Sigma^{(i+1)}}\le\|c'\|_{\Sigma^{(i)}}$ almost everywhere. Hence $\ell_{\Sigma_{r,-\eps}}(\gamma)=\ell_{\Sigma^{(N)}}(\gamma)\le\dots\le\ell_{\Sigma^{(0)}}(\gamma)=\ell_{I_K}(\gamma)$. We let $K\uparrow -1$ and apply Proposition~\ref{prop:metric-conv}(1) to $S_K\to\partial_-\CC(M_r)$ in the fixed spacetime $M_r$, which gives $\ell_{\Sigma_{r,-\eps}}(\gamma)\le\ell_{m_{f,r}}(\gamma)$. Letting $\eps\downarrow 0$ and applying Proposition~\ref{prop:metric-conv}(1) to $\Sigma_{r,-\eps}\to\Sigma_r$, we conclude that
\begin{equation}\label{eq:len-mono}
\ell_{d_r}(\gamma)\le\ell_{m_{f,r}}(\gamma)
\qquad(\forall\text{ essential non-peripheral simple closed curve }\gamma\subset S\setminus P).
\end{equation}

\emph{Step P3 (The metrics $m_{f,r}$ stay in a compact set).}
If $(g,n)=(0,3)$, $\Teich_{S^2,3,\theta}=\{h_L\}$ is a point, so $h_{R,r}=h_L$ and there is nothing to prove in Steps~P3 and~P4. Assume $3g-3+n\ge 1$ and fix a reference metric $h_0\in\Teich_{S,n,\theta}$. By Lemma~\ref{lem:punct-len} (with $Q=P$) and~\eqref{eq:len-mono}, there are $C_0>0$ and $r_*$ such that for all $r\ge r_*$ and every essential non-peripheral simple closed curve $\gamma\subset S\setminus P$,
\begin{equation}\label{eq:milnor-svarc}
\ell_{h_0}(\gamma)\le C_0\,\ell_{d_r}(\gamma)\le C_0\,\ell_{m_{f,r}}(\gamma).
\end{equation}
We show that $B_{\mathrm{lower}}(h_0,C_0):=\{m\in\Teich_{S,n,\theta}:\ell_{h_0}(\gamma)\le C_0\ell_m(\gamma)\ \forall\gamma\}$ is compact in $\Teich_{S,n,\theta}$. To begin with,~\eqref{eq:milnor-svarc} gives $\sys_{np}(m_{f,r})\ge C_0^{-1}\sys_{np}(h_0)=:\eps_0>0$.

Next we find a pants decomposition whose length is bounded by a Bers constant $L_B(g,n,\theta)$ independent of $\eps_0$ (compare~\cite[Thm.~4.1]{DP07}). Every $(S,m)$ has area $A_0=-2\pi\chi(S,\theta)$ and collar radius $v_0:=\min_j v_j$. Write $\theta_{\min}:=\min_j\theta_j>0$ and $\theta_{\max}:=\max_j\theta_j\in(0,\pi)$. We cut $S$ inductively along simple closed geodesics of length at most $L_{j-1}$. Consider a remaining subsurface $Y$ with $3g(Y)-3+b(Y)+n(Y)\ge 1$. By~\cite[Thm.~3.1]{DP07}, the half-collars $C(\beta)$ of width $w(\beta):=\arcsinh(\cos(\theta_{\max}/2)/\sinh(\ell_\beta/2))$ around the boundary components $\beta\subset\partial Y$ and the disks $B_{v_0}(p_j)$ around $p_j\in Y\cap P$ are pairwise disjoint and embedded in $Y$. Each outer boundary $\partial_{\mathrm{out}}C(\beta)$ has length $\ell_\beta\cosh w(\beta)=\ell_\beta\sqrt{\sinh^2(\ell_\beta/2)+\cos^2(\theta_{\max}/2)}/\sinh(\ell_\beta/2)\in(2\cos(\theta_{\max}/2),2+L_{j-1})$, while $\len(\partial B_{v_0}(p_j))=\theta_j\sinh v_0\in[\theta_{\min}\sinh v_0,\pi\sinh v_0]$.

Let $U_0:=\bigcup_{\beta\subset\partial Y}C(\beta)\cup\bigcup_{p_j\in Y\cap P}B_{v_0}(p_j)$. We expand the $R$-neighborhood of $U_0$ inside $Y$, or of an embedded ball $B_R(x)$ when $b(Y)=n(Y)=0$. The area of each expanding collar is at least $\min(2\cos(\theta_{\max}/2),\theta_{\min}\sinh v_0)\sinh R$ (or $2\pi(\cosh R-1)$ when $U_0=\emptyset$) and at most $A_0$. A collar therefore touches itself or another collar at some radius $R_*\le R_0(A_0,\theta)$ independent of $\eps_0$. The touching arc of length $2R_*$ (traversed once or twice) and boundary arcs of $\partial U_0$ together form a closed curve, and we obtain an essential non-peripheral simple closed geodesic $\alpha\subset Y\setminus P$ of length at most $4R_0+2(2+L_{j-1})+2\pi\sinh v_0$. After $N=3g-3+n$ repetitions we have a pants decomposition $\mathcal{P}_r=\{\alpha_{1,r},\dots,\alpha_{N,r}\}$ with $\eps_0\le\ell_{m_{f,r}}(\alpha_{i,r})\le L_B(g,n,\theta)$.

By~\eqref{eq:milnor-svarc}, $\ell_{h_0}(\alpha_{i,r})\le C_0 L_B$. Since $(S,h_0)$ has finitely many simple closed geodesics of length at most $C_0 L_B$, we may pass to a subsequence for which the pants decomposition $\mathcal{P}=\{\alpha_1,\dots,\alpha_N\}$ does not depend on $r$. Consider Fenchel--Nielsen coordinates $(\ell_1,\dots,\ell_N,\tau_1,\dots,\tau_N)$ on $\Teich_{S,n,\theta}$ adapted to $\mathcal{P}$~\cite[Lem.~3.22]{CS20}. Suppose that $|\tau_i(m_{f,r})|\to\infty$, let $k_r:=\lfloor\tau_i(m_{f,r})/\ell_{m_{f,r}}(\alpha_i)\rfloor$, and untwist a dual curve $\beta_i$ to $\beta_{i,r}:=T_{\alpha_i}^{-k_r}(\beta_i)$. Then $\ell_{m_{f,r}}(\beta_{i,r})\le C_2(\eps_0,L_B,\theta)$ while $\ell_{h_0}(\beta_{i,r})\to\infty$, which contradicts~\eqref{eq:milnor-svarc}. Thus $\{m_{f,r}\}$ is precompact in $\Teich_{S,n,\theta}$.

\emph{Step P4 (Convergence of $M_r$).}
By~\cite[Lems.~5.10 and~7.1]{BS09}, for every simple closed curve $\gamma\subset S\setminus P$, $\lambda_{f,r}(\gamma)\le\ell_{m_{f,r}}(\gamma)+\ell_{h_L}(\gamma)$ is uniformly bounded. Hence $\{\lambda_{f,r}\}$ is precompact in $\ML_{S,n}$. The earthquake map is jointly continuous~\cite[Prop.~3.1, Cor.~3.2, and Lems.~5.10 and~6.4]{BS09}. After passing to a subsequence we have $h_{R,r}=E^r(\lambda_{f,r})(m_{f,r})\to h_R\in\Teich_{S,n,\theta}$, that is, $M_r\to M=M(h_L,h_R)$ in $\GH_{S,n,\theta}$.

\emph{Step P5 (Lower bound $\inf_{\Sigma_r}\ct_r\ge c_0>0$).}
Suppose for contradiction that along a subsequence $s_r:=\inf_{\Sigma_r}\ct_r\to 0$ while $M_r\to M$. By~\cite[Lem.~9.1]{BS09}, the metric on $I^-(\partial_+\CC(M_r))$ ($s=\ct_r\in(0,\pi/2)$) splits as
\begin{equation}\label{eq:ct-split}
g_{M_r}=-ds^2+g_{L_s,r},
\qquad
g_{L_s,r}=\sin^2(s)\,m_{p,r}+\cos^2(s)\,d\phi_r^2,
\end{equation}
where $d\phi_r$ is the transverse measure of the bending lamination $\lambda_{p,r}$ on $\partial_+\CC(M_r)$. Let $c\colon[0,1]\to\partial_+\CC(M_r)\setminus P$ be a curve of $m_{p,r}$-length $L$ and $\lambda_{p,r}$-measure $W:=\int_c d\phi_r$. The function $s(u):=e^{2Lu}(s(0)+2\int_0^u e^{-2Lv}\,d\mu(v))$, smoothed when $\mu$ has atoms, satisfies $ds=2Ls\,du+2\,d\mu>\sqrt{\sin^2(s)(L\,du)^2+\cos^2(s)\,d\mu^2}$, so it lifts $c$ to a strictly future timelike curve. Suppose that $p_1,p_2\in\Sigma_r$ project to the endpoints of $c$ and that $e^{2L}(\ct_r(p_1)+2W)<\pi/2$. Since $\Sigma_r$ is achronal, $p_2\notin I^+(p_1)$, and this gives the Gr\"onwall bound
\begin{equation}\label{eq:gronwall}
\ct_r(p_2)\le e^{2L}\bigl(\ct_r(p_1)+2W\bigr).
\end{equation}

\emph{Case 1 ($M$ is Fuchsian: $h_L=h_R$, $\lambda_p=0$, including all $(g,n)=(0,3)$).}
Here $W_r(c)\to 0$ uniformly for all curves of length at most $D_0+1:=\diam_{h_L}(S)+1$. Pick $p'_r\in\Sigma_r\setminus P$ with $\ct_r(p'_r)<s_r+1/r\to 0$. By~\eqref{eq:gronwall}, applied from $p'_r$ to every $q\in\Sigma_r\setminus P$, we have $s_{\max,r}:=\sup_{\Sigma_r}\ct_r\to 0$. By~\eqref{eq:ct-split}, $g_{\Sigma_r}\le\sin^2(s_{\max,r})m_{p,r}+d\phi_r^2$ with $\lambda_{p,r}\to 0$, so $\diam_{d_r}(S)\to 0$. This contradicts $\diam_d(S)>0$.

\emph{Case 2 ($M$ is non-Fuchsian: $\lambda_p\ne 0$, $3g-3+n\ge 1$).}
Let $s_0:=\inf_{r\ge r_*}\sys_{np}(S\setminus P,d_r)>0$ from Lemma~\ref{lem:punct-len} ($Q=P$). Since $\partial_-\CC(M)\cap\partial_+\CC(M)=\emptyset$, the number $r_0:=\frac{1}{2}(\max_{\partial_-\CC(M)}\ct+\pi/2)$ is less than $\pi/2$, and $\Sigma_r\subset I^-(L_{r_0}(M_r))$ for large $r$. Pick $p'_r\in\Sigma_r\setminus P$ with $\ct_r(p'_r)<s_r+1/r\to 0$, project $p'_r$ along the $\ct_r$-gradient flow to $x_r\in L_{r_0}(M_r)\setminus P$, and pass to a subsequence $x_r\to x_*\in L_{r_0}(M)$. Let $o_*:=\pi_0(x_*)\in\partial_{\mathrm{past}}M$ and let $F_*:=\pi_0^{-1}(o_*)\subset L_{r_0}(M)$ be its fiber. This fiber is either a leaf $\ell$ of $\lambda_p$ or the closure of a flat stratum bounded by leaves of $\lambda_p$. In either case, $F_*$ contains a complete leaf $\ell\subset\supp(\lambda_p)$ with $d_{m_p}(\ell,P)\ge v_0>0$ by Step~P1, and $d\phi|_{F_*}\equiv 0$.

We may assume that $x_*\in F_*\setminus P$. Indeed, if $x_*=p_j\in P$, then by Step~P1 the flat collar $B_{v_0/2}(p_j)\subset F_*$ is disjoint from $\supp(\lambda_{p,r})$ for all $r$. A radial path from $x_r$ to a point $x'_r\in\partial B_{v_0/4}(p_j)$ has length at most $v_0/2$ and $W_r=0$, so~\eqref{eq:gronwall} gives $\ct_r(\pi_r^{-1}(x'_r))\le e^{v_0}\ct_r(p'_r)\to 0$. We replace $x_r$ by $x'_r$ and pass to a subsequence, and the new limit point $x'_*$ lies in $F_*\setminus P$.

Let $\alpha_*\subset F_*\setminus P$ be a curve of $m_p$-length $L$ starting at $x_*$, and fix $s_1\in(0,r_0)$. Let $\alpha_r^{(s_1)}$ be a piecewise $d_{L_{s_1}(M_r)}$-shortest path across a fine partition of $\alpha_*$ starting at $x_r$. Since $L_{s_1}(M_r)\to L_{s_1}(M)$ in marked metric and $d\phi|_{F_*}\equiv 0$, we have $\len_{g_{L_{s_1},r}}(\alpha_r^{(s_1)})\le\sin(s_1)L+e_r(s_1)$ with $e_r(s_1)\to 0$ as $r\to\infty$. By~\eqref{eq:ct-split}, $W_r(\alpha_r^{(s_1)})\le\tan(s_1)L+e_r(s_1)/\cos(s_1)$ and $L_r(\alpha_r^{(s_1)})\le L+e_r(s_1)/\sin(s_1)$. Choose a diagonal sequence $s_1=s_1(r)\downarrow 0$ with $e_r(s_1(r))/\sin(s_1(r))\to 0$ and set $\alpha_r:=\alpha_r^{(s_1(r))}$. Then $W_r(\alpha_r)\to 0$ and $\limsup_{r\to\infty}L_r(\alpha_r)\le L$, and by~\eqref{eq:gronwall} $\sup_{y\in\alpha_*}\ct_r(\pi_r^{-1}(y))\to 0$.

If $\ell$ is closed, take $\gamma:=\ell\subset F_*\setminus P$. Then $\sup_\gamma\ct_r\to 0$ and $W_r(\gamma)\to 0$, and by~\eqref{eq:ct-split} $\len_{d_r}(\pi_r^{-1}(\gamma))\le\sin(\sup_\gamma\ct_r)\len_{m_{p,r}}(\gamma)+W_r(\gamma)\to 0$. This contradicts $\sys_{np}(S\setminus P,d_r)\ge s_0>0$.

If $\ell$ is non-closed, let $\ell'\subset\cl(\ell)$ be a minimal non-closed sublamination. Neither $\ell'$ nor $\ell$ carries atoms of $\lambda_p$. Pick $z_0\in\ell'$ and a short geodesic arc $\tau_0\subset S\setminus P$ orthogonal to $\ell'$ at $z_0$ such that
\[
\len_{m_p}(\tau_0)+\lambda_p(\tau_0)<\frac{s_0}{16}
\]
and every leaf of $\cl(\ell)$ crossing $\tau_0$ meets $\tau_0$ at an angle $\varphi\in(\pi/2-\theta_{\min}/4,\pi/2+\theta_{\min}/4)$. Since $\ell$ accumulates on $z_0$, we can pick three consecutive intersections $u_0,u_1,u_2\in\ell\cap\tau_0$ along $\ell$. Set $I_1:=[u_0,u_1]_\ell$ and $I_2:=[u_1,u_2]_\ell$ (interiors disjoint from $\tau_0$), and form the simple closed curves $\gamma_1:=I_1*[u_1,u_0]_{\tau_0}$ and $\gamma_2:=I_2*[u_2,u_1]_{\tau_0}$ in $S\setminus P$. Neither $\gamma_i$ bounds a disk $B\subset S\setminus P$, since Gauss--Bonnet on a hyperbolic geodesic bigon with interior angles $\alpha_1,\alpha_2>0$ gives $\Area(B)=-(\alpha_1+\alpha_2)<0$. If $\gamma_1$ or $\gamma_2$ is non-peripheral in $S\setminus P$, take $\gamma$ to be that curve.

Otherwise, $\gamma_1$ and $\gamma_2$ bound embedded once-punctured disks $B_1,B_2\subset S$ enclosing cone points $p_{j_1},p_{j_2}\in P$. If $I_i$ crossed $\tau_0$ in the same direction at its endpoints, the two interior angles of $B_i$ would be $\varphi_1$ and $2\pi-\varphi_2$, and Gauss--Bonnet would give
\[
\Area_{m_p}(B_i)=2\pi-\theta_{j_i}-(\varphi_1+2\pi-\varphi_2)=(\varphi_2-\varphi_1)-\theta_{j_i}<\frac{\theta_{\min}}{2}-\theta_{j_i}\le-\frac{\theta_{j_i}}{2}<0,
\]
which is impossible. Hence both $I_1$ and $I_2$ cross $\tau_0$ in opposite directions at their endpoints. At $u_1$, $B_1$ lies on one side ($+$) of $\tau_0$ and $B_2$ lies on the opposite side ($-$), with $\Int(I_1),\Int(I_2)$ disjoint from $\tau_0$, $(\tau_0\setminus[u_0,u_1])\cap B_1=\emptyset$, and $(\tau_0\setminus[u_1,u_2])\cap B_2=\emptyset$. Thus $\Int(B_1)\cap\Int(B_2)=\emptyset$, so $p_{j_1}\ne p_{j_2}$ (already impossible if $n=1$), and $B_1\cup B_2$ is an embedded closed topological disk enclosing $\{p_{j_1},p_{j_2}\}$. If $[u_0,u_1]_{\tau_0}$ and $[u_1,u_2]_{\tau_0}$ overlap along a non-trivial subarc, then $\partial(B_1\cup B_2)=I_1\cup I_2\cup[u_0,u_2]_{\tau_0}$ is already a simple closed curve $\gamma\subset S\setminus P$. If instead $B_1\cap B_2=\{u_1\}$, we push $\partial(B_1\cup B_2)$ off $u_1$ by a small $\eps>0$ to obtain a simple closed curve $\gamma\subset S\setminus P$. Since $3g-3+n\ge 1$, the complement of $B_1\cup B_2$ is neither a disk nor a once-punctured disk, so $\gamma$ is essential and non-peripheral in $S\setminus P$.

In every case,~\eqref{eq:ct-split} gives $\len_{d_r}(\pi_r^{-1}(I_1))+\len_{d_r}(\pi_r^{-1}(I_2))\to 0$ and $\limsup_r\len_{d_r}(\pi_r^{-1}(\gamma))\le 2(\len_{m_p}(\tau_0)+\lambda_p(\tau_0))+\eps<s_0/4$. This contradicts $\sys_{np}(S\setminus P,d_r)\ge s_0$, and therefore $\inf_{\Sigma_r}\ct_r\ge c_0>0$ uniformly.

\emph{Step P6 (The limit surface).}
By Step~P5, all $\Sigma_r$ stay in the compact slab $\{c_0\le\ct_r\le\pi/2\}$ of $M_r\to M$. After passing to a subsequence in the trivialization~\eqref{eq:exp-triv}, $\Sigma_r$ converges in the Hausdorff topology to a closed achronal locally future-convex Cauchy surface $\Sigma\subset M$, which is strictly spacelike by Theorem~\ref{thm:strict-sp}. The vertex sets $K_r$ converge along a further subsequence to $K=\{p_1(t_1),\dots,p_n(t_n),x_1,\dots,x_m\}\subset\Sigma\subset J^-(\partial_-\CC(M))$. By Proposition~\ref{prop:metric-conv}(1), the limit points $q_a:=\lim_{r\to\infty}q_{a,r}\in K$ satisfy $d_\Sigma(q_a,q_b)=\lim_{r\to\infty}d_{\Sigma_r}(q_{a,r},q_{b,r})=\lim_{r\to\infty}d_r(q_a,q_b)=d(q_a,q_b)>0$ for all $a\ne b$, so the points of $K$ are pairwise distinct. By Proposition~\ref{prop:metric-conv}(2), $(\Sigma,d_\Sigma)$ is marked isometric to $(S,d)$ relative to $P\cup V$. The map $C^+(\cdot)$ is Hausdorff continuous on finite subsets of $J^-(\partial_-\CC(M))$ (Proposition~\ref{prop:hull}(3)), and hence $\Sigma=\Sigma(K)=\partial_- C^+(K)$. Every vertex remains strictly extreme by~\eqref{eq:ext-crit}, since $\alpha_j(d)>\theta_j$ and $\beta_k(d)>2\pi$. Finally, Step~4 of Proposition~\ref{prop:metric-conv} gives $[\zeta_r]\to[\zeta]$ in $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:poly}]
By Propositions~\ref{prop:troyanov} and~\ref{prop:hull}, $\mathcal{P}^{\ext}_{h_L}(S,P,\theta;V)$ and $\mathcal{D}(S,P,>\theta;V)$ are topological manifolds without boundary of the same dimension $6g-6+3n+3m$, $\mathcal{P}^{\ext}_{h_L}\ne\emptyset$, and $\mathcal{D}$ is connected and contractible. The map $I_{h_L}\colon\mathcal{P}^{\ext}_{h_L}\to\mathcal{D}$ is continuous by Proposition~\ref{prop:metric-conv} and proper by Proposition~\ref{prop:proper}. It is also injective. To see this, consider two configurations with the same induced metric and lift their marked isometry to $\widetilde{S^\circ}$. Theorem~\ref{thm:bv-rigidity} gives $\varphi_2=\varphi_1 R_0$, with $R_0=\pm I$ when $\bar\rho_{R,1}=\bar\rho_{R,2}$, so $K_1=K_2$ and $[\zeta_1]=[\zeta_2]$. By Brouwer's Invariance of Domain, $I_{h_L}(\mathcal{P}^{\ext}_{h_L})$ is open and closed in the connected space $\mathcal{D}$, and $I_{h_L}$ is a homeomorphism.

It remains to prove part~(2). Let $\Sigma\subset M(h_L,h_R)$ be any future-convex spacelike Cauchy surface marked isometric to $d\in\mathcal{D}(S,P,>\theta;V)$ relative to $P$. We compare it with $I_{h_L}^{-1}(d)$ by means of Theorem~\ref{thm:bv-rigidity} and conclude that $h_R$ and $\Sigma$ coincide with those of $I_{h_L}^{-1}(d)$.
\end{proof}
\space
\section{Proofs of Theorem~\ref{thm:main1} and Corollary~\ref{cor:dual}}\label{sec:main}

\subsection{Polyhedral approximation}\label{sec:main-approx}

\begin{proposition}\label{prop:poly-approx}
Let $d\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$. Then there exist finite sets $V'_k\subset S\setminus P$ and polyhedral cone-metrics $d_k\in\mathcal{D}(S,P,>\theta;V'_k)$, with $\alpha_j(d_k)>\theta_j$ at every $p_j\in P$ and $\beta_v(d_k)>2\pi$ at every $v\in V'_k$, that converge uniformly to $d$ on $S\times S$, with $P$ fixed pointwise:
\[
\sup_{x,y\in S}\bigl|d_k(x,y)-d(x,y)\bigr|\longrightarrow 0.
\]
\end{proposition}

\begin{proof}
Write $P_<:=\{p_j\in P:\alpha_j(d)<2\pi\}$, and let $\omega$ be the curvature measure of $(S,d)$. On $S\setminus P$ it is at most $-dA_d$, and $\omega(\{p_j\})=2\pi-\alpha_j(d)$. In particular, $\omega\le 0$ on $S\setminus P_<$.

We use the following facts about surfaces of bounded integral curvature~\cite{AZ67}. Sector angles at a point are additive, and the total angle at $v$ is $2\pi-\omega(\{v\})$. If a disk $Y$ is, near a point $v\in\partial Y$, a sector of angle $s$ bounded by two shortest paths, then the angle between these paths in $(Y,d_Y)$ is $\min(s,\pi)$. At an interior point of a shortest path both sectors are at least $\pi$, so no point of $P_<$ is an interior point of a shortest path. The left and right turns of an open shortest path are non-positive measures, and their sum is the restriction of $\omega$. Finally, a closed disk $Y$ with finitely many corners, of interior angles $s_i$, and with sides of turn $\tau_Y$ satisfies the Gauss--Bonnet formula $\omega(\Int Y)+\tau_Y(\text{open sides})+\sum_i(\pi-s_i)=2\pi$.

\emph{Step 1 (Decomposition into triangles).}
Let $\eps>0$ be small; in particular, $3\eps$ is less than the distance between any two points of $P_<$. By~\cite[Thm.~1.2]{CR22} (see also~\cite[Ch.~III, Thm.~2]{AZ67}), $S$ is a union of finitely many non-overlapping closed disks $T_1,\dots,T_N$ of diameter at most $\eps$ such that every $\partial T_i$ is a Jordan curve formed by three shortest paths of $(S,d)$ and every $T_i$ is convex relative to its boundary. The last property means that, in a suitable disk $U$ containing $T_i$ in its interior, no subarc of $\partial T_i$ is longer than a curve of $U\setminus\Int T_i$ homotopic to it there with fixed endpoints. It implies that any two points of $T_i$ are joined by a shortest path of $S$ contained in $T_i$. Hence $d_{T_i}=d|_{T_i}$. It also implies that short subarcs of $\partial T_i$ are shortest in $S\setminus\Int T_i$, so that
\begin{equation}\label{eq:ext-angle}
\text{the sector of }S\setminus\Int T_i\text{ at every }v\in\partial T_i\text{ has angle at least }\pi.
\end{equation}
Adjacent triangles may share only part of a side. If $p_j\in P_<$ lies on $\partial T_i$, then $p_j$ is a corner of $T_i$, and by~\eqref{eq:ext-angle} the angle of $T_i$ at $p_j$ is at most $\alpha_j(d)-\pi<\pi$. In particular, this occurs only if $\alpha_j(d)\ge\pi$.

Let $\mathcal{V}$ consist of the corners of all $T_i$ and of all points that lie in at least three of the disks $T_i$. This set is finite. Indeed, if three of the disks have $m$ common points, then joining these points to one interior point of each disk embeds the complete bipartite graph $K_{3,m}$ in $S$, and Euler's formula gives $m\le 4g+2$. Every point of $\partial T_i$ belongs to another $T_{i'}$. Near a point of $\partial T_i\setminus\mathcal{V}$ exactly two disks are present, and their boundaries coincide there. Hence $\bigcup_i\partial T_i$ is a finite graph with vertex set $\mathcal{V}$, and each of its edges is a common boundary arc of exactly two of the disks.

We call $T_i$ \emph{special} if $\Int T_i$ contains a point of $P_<$, and \emph{ordinary} otherwise. A special triangle contains exactly one point of $P_<$, and there are at most $n$ special triangles.

\emph{Step 2 ($\CAT(-1)$ disks).}
The surface $(S\setminus P_<,d)$ is locally $\CAT(-1)$, also at the points $p_j$ with $\alpha_j(d)\ge 2\pi$, since $\omega(\{p_j\})\le 0$ there~\cite{AZ67}. 

(A)~\emph{Let $Y$ be a closed disk with a length metric $d_Y$, let $p\in\partial Y$, and let $Y\setminus\{p\}$ be locally $\CAT(-1)$. Suppose that near $p$ the boundary $\partial Y$ consists of two $d_Y$-shortest paths from $p$, which bound a sector of angle less than $\pi$. Then $(Y,d_Y)$ is globally $\CAT(-1)$, and $p$ is not an interior point of any $d_Y$-shortest path.} The two branches at $p$ of a path through $p$ make an angle less than $\pi$ in $Y$, so the path can be shortened. This proves the last statement. For small $\delta>0$, take a $d_Y$-shortest path between the points at distance $\delta$ from $p$ on the two sides, and let $\sigma_\delta$ be its subarc from the last point on the first side to the next point on the second side. Then $\sigma_\delta$ avoids $p$ and has length at most $2\delta$. It cuts $Y$ into two disks. Let $Q_\delta$ be the one that does not contain $p$. Replacing excursions outside $Q_\delta$ by subarcs of $\sigma_\delta$ does not increase length, so $d_{Q_\delta}=d_Y|_{Q_\delta}$. Since short shortest paths in $Y\setminus\{p\}$ are locally unique, $Q_\delta$ is locally convex in $Y\setminus\{p\}$ and hence locally $\CAT(-1)$. It is also compact and simply connected, and Cartan--Hadamard~\cite[Thm.~II.4.1]{BH99} shows that it is globally $\CAT(-1)$. Every geodesic triangle in $Y\setminus\{p\}$ lies in $Q_\delta$ for small $\delta$, and completion~\cite[Cor.~II.3.11]{BH99} gives the claim for $Y$.

The local $\CAT(-1)$ property at $p_j$ with $\alpha_j(d)\ge 2\pi$ can also be seen as follows. By Gauss--Bonnet, shortest paths from $p_j$ in a small disk are unique, and their directions depend continuously on the endpoint, as shown below for special triangles. Hence we can choose an even number of shortest paths of equal length from $p_j$ that bound sectors of equal angle less than $\pi$. In each closed sector, a shortest path between the endpoints of its two sides cuts off a disk at $p_j$. By Gauss--Bonnet its angles have sum less than $\pi$, and~(A) shows that it is $\CAT(-1)$. Gluing half of these disks successively along their sides~\cite[Thm.~II.11.1]{BH99} gives a neighborhood of $p_j$ in a half with angle $\alpha_j(d)/2\ge\pi$ at $p_j$. The two sides of this half form a local geodesic, so the two halves can be glued along them.

\emph{Ordinary triangles.} Let $T$ be ordinary. Since $T$ is convex in $S$ and shortest paths in small balls of $S\setminus P_<$ are unique, $T\setminus P_<$ is locally $\CAT(-1)$. By Cartan--Hadamard if $T\cap P_<=\emptyset$, and by~(A) if a corner of $T$ is in $P_<$, $(T,d_T)$ is globally $\CAT(-1)$. The angle of $T$ at each corner is less than $\pi$: otherwise two sides together would form a local geodesic of $T$, hence the unique $d_T$-shortest path between its endpoints, and would coincide with the third side.

\emph{Special triangles.} Let $T$ be special and $p=p_j\in P_<\cap\Int T$. Shortest paths in $T$ from $p$ to a given point $y$ are unique. Otherwise, two of them would contain arcs that have only their endpoints $a,b$ in common and bound a disk $Y\subset T$, where $a$ is closer to $p$. By Gauss--Bonnet, the sum of the angles of $Y$ at $a$ and $b$ is at most $\omega(\Int Y)$. This is negative if $p\notin\Int Y$, which is impossible. If $p\in\Int Y$, then the angle of $Y$ at $a$ is at least $2\pi$, because we may assume that the two paths agree from $p$ to $a$, and this common part, which lies in $\Int Y$ except for $a$, divides the angle into two sectors of angle at least $\pi$. This is also impossible, since $\omega(\Int Y)\le\omega(\{p\})=2\pi-\alpha_j(d)<2\pi$.

Let $q$ be a point of $\partial T$ nearest to $p$. For $y\in\partial T$ let $\varphi(y)$ be the angle of the sector swept from $[p,q]$ to $[p,y]$ as the endpoint moves along $\partial T$ from $q$ to $y$ in the positive direction. This function is non-decreasing from $0$ to $\alpha_j(d)$. We show that it is continuous. Let $y,y'\in\partial T$ be close, let $s$ be the angle of the sector between $[p,y]$ and $[p,y']$ on the side of the short arc $yy'$, and suppose $s>0$. A shortest path in $T$ from $y$ to $y'$ has length at most that of the arc $yy'$, so it stays away from $p$. Together with the short arc $yy'$ it forms a loop of small diameter, which is contractible in $T\setminus\{p\}$. If the path leaves the sector across one of $[p,y]$, $[p,y']$, it returns across the same one, and the excursion can be replaced by a subarc of $[p,y]$ or $[p,y']$. Thus we may choose the shortest path in this sector. After removal of common segments, it bounds together with $[p,y]$ and $[p,y']$ a disk $Y$ with three corners and with angle $s$ at $p$. By Gauss--Bonnet the sum of the three angles is less than $\pi$. Since the other two angles are less than $\pi$, $Y\setminus\{p\}$ is locally convex and hence locally $\CAT(-1)$, and $Y$ is globally $\CAT(-1)$ by~(A). It follows that $s$ is at most the comparison angle at $p$, which tends to $0$ with the length of the arc $yy'$, since $d(p,\partial T)>0$. This proves continuity.

By continuity there is a $y\in\partial T$ with $\varphi(y)=\alpha_j(d)/2<\pi$. Let $z$ be the first point of $[p,y]$ on $\partial T$. The paths $[p,q]$ and $[p,z]$ meet only at $p$, and they cut $T$ into two disks $D_1$ and $D_2$ with angle $\alpha_j(d)/2$ at $p$. By local uniqueness of shortest paths, $D_l\setminus\{p\}$ is locally convex in $T\setminus\{p\}$ and hence locally $\CAT(-1)$. By~(A), both $(D_l,d_{D_l})$ are globally $\CAT(-1)$. The boundary of $D_l$ is formed by $m_l$ shortest paths, where $m_1+m_2\le 9$, and it has length at most $5\eps$. A shortest path in $T$ from a point of $D_l$ to $p$ has length at most $\eps$ and meets $\partial D_l$. Two points of $\partial D_l$ are joined by an arc of $\partial D_l$ of length at most $\frac{5}{2}\eps$, so $\diam(D_l,d_{D_l})\le 5\eps$.

(B)~\emph{Let $(D,d_D)$ be a globally $\CAT(-1)$ closed disk whose boundary is formed by $m$ $d_D$-shortest paths. Then $m\ge 3$, and $D$ is a union of at most $m-2$ non-overlapping closed disks, each convex in $D$ and bounded by three $d_D$-shortest paths.} Shortest paths in $D$ are unique, so two of them meet in a connected set. This gives $m\ge 3$ and the case $m=3$. Let $m\ge 4$, let $v_1,v_2,v_3$ be consecutive corners, and let $c$ be the shortest path from $v_1$ to $v_3$. If $v_2\in c$, then $[v_1,v_2]\cup[v_2,v_3]=c$ is a shortest path, and $D$ has a boundary formed by $m-1$ shortest paths. Otherwise $c\cap[v_1,v_2]=[v_1,u_1]$ and $c\cap[v_2,v_3]=[u_3,v_3]$, and the shortest paths between $u_1$, $v_2$ and $u_3$ bound a disk $\Delta$. The closures $E_1,\dots,E_r$ of the other components of $D\setminus c$ are disks, each bounded by a subarc of $c$ and a subarc of the boundary arc from $v_3$ to $v_1$ that does not contain $v_2$. This arc consists of $m-2$ sides, and $c$ meets each of them in a connected set. The boundary arcs of two consecutive disks $E_i$ share at most one side, and those of other pairs share none. If $E_i$ is bounded by $m_i$ shortest paths, then $\sum_i(m_i-1)\le(m-2)+(r-1)$, so $m_i\le m-1$ and $\sum_i(m_i-2)\le m-3$. A shortest path of $D$ that leaves $\Delta$ or $E_i$ and returns does so through $c$. By uniqueness $\Delta$ and all $E_i$ are convex in $D$, and hence globally $\CAT(-1)$. Induction on $m$ completes the proof.

Applying~(B) to $D_1$ and $D_2$ decomposes every special triangle into at most five triangles. Let $\mathcal{T}_\eps$ be the collection of all ordinary triangles and of all triangles obtained in this way from the special ones, and let $\Verts(\mathcal{T}_\eps)$ be the finite set consisting of $\mathcal{V}$, the corners of the triangles of $\mathcal{T}_\eps$, and the points where three or more of them meet. Every $Y\in\mathcal{T}_\eps$ is globally $\CAT(-1)$ for $d_Y$, its sides are $d_Y$-shortest, and its angles are less than $\pi$ by the argument given for ordinary triangles. A $d_{D_l}$-shortest path is locally shortest in $S$ away from $p$, since $D_l\setminus\{p\}$ is locally convex in $T\setminus\{p\}$ and $T$ is convex in $S$. If it starts at $p$, it is shortest in $S$: by uniqueness, the shortest path in $T$ from $p$ to a point of $D_l$ does not cross $[p,q]$ or $[p,z]$. Hence the facts on sector angles apply to the sides of all $Y\in\mathcal{T}_\eps$. By~(A), every point of $P_<$ is a corner of each triangle of $\mathcal{T}_\eps$ that contains it.

\emph{Comparison surface.}
Replace each $Y\in\mathcal{T}_\eps$ by its hyperbolic ($K=-1$) comparison triangle $\bar Y$. These triangles are non-degenerate: if one side of $Y$ were as long as the other two together, these two would form a $d_Y$-shortest path and would coincide with the first side. Glue them along the same boundary arcs, which have the same lengths in $Y$ and in $\bar Y$. The sides are subdivided by the points of $\Verts(\mathcal{T}_\eps)$ on them. This gives a hyperbolic cone-surface $(\bar S_\eps,\bar d_\eps)$ and an orientation-preserving homeomorphism $h_\eps\colon S\to\bar S_\eps$ that maps each $Y$ to $\bar Y$ and preserves arc length on $\partial Y$. All cone points of $\bar S_\eps$ belong to $h_\eps(\Verts(\mathcal{T}_\eps))$. We identify $v$ with $h_\eps(v)$ and estimate the angles of $\bar d_\eps$ as in~\cite[Lem.~5.10]{Lab22}. By angle comparison, the angle of $\bar Y$ at a corner is at least the angle of $Y$. At a point in an open side of $Y$ the angle of $\bar Y$ is $\pi$, and the sector of $Y$ is at least $\pi$.

At $p_j\in P_<$ all sectors are corners, so $\alpha_j(\bar d_\eps)\ge\alpha_j(d)\ge\theta_j$. Now let $v\in S\setminus P_<$, and let $k$ be the number of sectors at $v$ that belong to open sides of triangles of $\mathcal{T}_\eps$. If $k=0$, then the angle of $\bar d_\eps$ at $v$ is at least the total angle of $d$ at $v$, which is at least $2\pi$. If $k\ge 2$, then it is at least $k\pi\ge 2\pi$. If $k=1$, let $v$ lie in an open side of $Y$, and let $D\supset Y$ be the ordinary triangle $Y$ itself or the disk $D_l$ containing $Y$. If $v\in\Int D$, then the side is a local geodesic of $S$ at $v$, and the sectors on its other side have total angle at least $\pi$. If $v\in\partial D$, then the sectors outside $D$ have total angle at least $\pi$, by~\eqref{eq:ext-angle} if $v$ lies on the boundary of the ordinary or special triangle containing $D$, and because $v$ is an interior point of the shortest path $[p,q]$ or $[p,z]$ otherwise. All these sectors are corners, so their angles do not decrease, and the angle of $\bar d_\eps$ at $v$ is again at least $2\pi$. In particular, $\alpha_j(\bar d_\eps)\ge 2\pi>\theta_j$ if $p_j\in P\setminus P_<$, whether or not $p_j$ is in $\Verts(\mathcal{T}_\eps)$.

\emph{Step 3 (The distance estimate).}
For an ordinary triangle $T$ with angles $\alpha,\beta,\lambda$ let $\delta_0(T):=\alpha+\beta+\lambda-\pi$. By Gauss--Bonnet,
\[
-\delta_0(T)=-\omega(\Int T)-\tau_T(\text{open sides of }T)\ge 0.
\]
We sum over all ordinary triangles. The interiors are disjoint. An edge of the graph $\bigcup_i\partial T_i$ lies on the boundary of two triangles, whose turns along it are non-positive and have sum $\omega$. At $v\in\mathcal{V}\setminus P_<$ let $s_1,\dots,s_k$ be the angles of the triangles $T_i$ that contain $v$ in an open side. These contribute at most $\sum_i(s_i-\pi)$, and $\sum_i(s_i-\pi)\le-\omega(\{v\})$. This is clear for $k=0$ and for $k\ge 2$, and it follows from~\eqref{eq:ext-angle} for $k=1$. No point of $P_<$ lies in an open side. Hence
\begin{equation}\label{eq:excess-sum}
\begin{split}
\sum_{T\ \text{ordinary}}\bigl(-\delta_0(T)\bigr)
&\le-\omega(S\setminus P_<)=-2\pi\chi(S)+\sum_{p_j\in P_<}\bigl(2\pi-\alpha_j(d)\bigr)\\
&\le 2\pi(2g-2)+\sum_{j=1}^n(2\pi-\theta_j)=\Area(h_L).
\end{split}
\end{equation}
Let $T$ be ordinary, let $A,B\in\partial T$, and let $A',B'$ be the corresponding points of $\partial\bar T$. Then
\begin{equation}\label{eq:tri-comp}
0\le d_{\Hy^2}(A',B')-d_T(A,B)\le-\delta_0(T)\sinh(\eps)
\end{equation}
(cf.~\cite[Lems.~5.11, 5.13, and~5.14]{Lab22}). The first inequality is the $\CAT(-1)$ inequality, and both sides vanish if $A$ and $B$ are on one side of $T$. Otherwise, let $A$ and $B$ lie on the sides from the corner $O$, at distances $a,b\le\eps$ from $O$. Let $\alpha\le\alpha'$ be the angles of $T$ and $\bar T$ at $O$. By $\CAT(-1)$ monotonicity, the comparison angle at $O$ of the triangle $OAB$ lies in $[\alpha,\alpha']$. The third side of a hyperbolic triangle with fixed sides $a,b$ changes with the enclosed angle at rate at most $\sinh(\min(a,b))$. Since no angle decreases and the angle sum of $\bar T$ is less than $\pi$, we have $\alpha'-\alpha\le-\delta_0(T)$, and~\eqref{eq:tri-comp} follows.

For special triangles we use two cruder bounds. If $T$ is special and $A,B\in\partial T$, then $\bar d_\eps(h_\eps(A),h_\eps(B))\le\frac{3}{2}\eps$, since $h_\eps$ preserves the length of $\partial T$, which is at most $3\eps$. Moreover, $h_\eps(T)$ has $\bar d_\eps$-diameter at most $25\eps$, since it is connected and consists of at most five comparison triangles of diameter at most $5\eps$. If $T$ is ordinary, then $h_\eps(T)=\bar T$ has diameter at most $\eps$.

\emph{Upper bound.} Let $x,y\in S$, and let $\gamma\colon[0,L]\to(S,d)$ be a unit-speed shortest path from $x$ to $y$. We decompose $\gamma$ so that each triangle $T_i$ is used at most once. Put $t_0:=0$. If $t_{l-1}<L$ is defined, choose $T_{i_l}$ such that $\gamma(t)\in T_{i_l}$ for a sequence $t\downarrow t_{l-1}$, and let $t_l:=\max\gamma^{-1}(T_{i_l})>t_{l-1}$. Since $\gamma$ does not return to $T_{i_l}$ after $t_l$, the triangles $T_{i_1},T_{i_2},\dots$ are pairwise distinct, and the procedure ends with $t_M=L$ for some $M\le N$. Since $T_{i_l}$ is closed, it contains $\gamma(t_{l-1})$ and $\gamma(t_l)$. For $1<l<M$ these two points also belong to $T_{i_{l-1}}$ and $T_{i_{l+1}}$, respectively, so they are on $\partial T_{i_l}$. By convexity of $T_{i_l}$, their distance in $T_{i_l}$ is $t_l-t_{l-1}$, although $\gamma$ may leave $T_{i_l}$ in between. By~\eqref{eq:tri-comp},
\[
\bar d_\eps\bigl(h_\eps(\gamma(t_{l-1})),h_\eps(\gamma(t_l))\bigr)\le(t_l-t_{l-1})-\delta_0(T_{i_l})\sinh(\eps)
\]
if $T_{i_l}$ is ordinary and $1<l<M$. If it is special, the left side is at most $\frac{3}{2}\eps$, and this occurs at most $n$ times. The intervals $l=1$ and $l=M$ contribute at most $25\eps$ each. We sum over $l$ and use~\eqref{eq:excess-sum}.

\emph{Lower bound.} Let $\bar\gamma$ be a $\bar d_\eps$-shortest path from $h_\eps(x)$ to $h_\eps(y)$. Near each of its points it consists of at most two straight segments, so it is a finite concatenation of segments, each contained in one comparison triangle $\bar Y$ and, except for the first and the last, with both endpoints on $\partial\bar Y$ (see~\cite[Fact~5.15]{Lab22}). By the $\CAT(-1)$ inequality in $Y$, a segment with endpoints $A',B'\in\partial\bar Y$ has length at least $d_Y(A,B)\ge d(A,B)$. The first and the last segment lie in triangles $\bar Y$ for which $Y$ has $d$-diameter at most $\eps$. Together with the upper bound this gives
\begin{equation}\label{eq:poly-bound}
-2\eps\le\bar d_\eps\bigl(h_\eps(x),h_\eps(y)\bigr)-d(x,y)\le\bigl(50+\tfrac{3}{2}n\bigr)\eps+\Area(h_L)\sinh(\eps)
\qquad(\forall\,x,y\in S).
\end{equation}

\emph{Step 4 (Perturbation of the angles at $P$).}
Set $\eps_k:=1/k$ for large $k$ and $d_k^{\mathrm{raw}}:=h_{\eps_k}^*\bar d_{\eps_k}$. This is a metric on $S$ itself, so no change of marking occurs, and $P$ is fixed pointwise. The perturbed metrics $d_k$ below are pulled back to $S$ by the same homeomorphism $h_{\eps_k}$. Every $v\in\Verts(\mathcal{T}_{\eps_k})\setminus P$ with $\beta_v(d_k^{\mathrm{raw}})=2\pi$ is a smooth hyperbolic point. We discard all such vertices and are left with $V'_k:=\{v\in\Verts(\mathcal{T}_{\eps_k})\setminus P:\beta_v(d_k^{\mathrm{raw}})>2\pi\}$, which may be empty. Let $c_k\in\Teich(S,P\cup V'_k)$ be the marked conformal structure of $d_k^{\mathrm{raw}}$. We keep $c_k$ and all $\beta_v>2\pi$ fixed and replace the angles at $P$ by $\alpha_{j,k}:=\alpha_j(d_k^{\mathrm{raw}})+\eta_k>\theta_j$ with $\eta_k\downarrow 0$. If $\eta_k$ is small enough, then $(\alpha_{1,k},\dots,\alpha_{n,k},(\beta_v)_{v\in V'_k})\in\Delta_{\theta,|V'_k|}$, and $\sup_{x,y\in S}|d_k(x,y)-d_k^{\mathrm{raw}}(x,y)|<1/k$ by Proposition~\ref{prop:troyanov}(2). Together with~\eqref{eq:poly-bound}, this shows that $d_k\in\mathcal{D}(S,P,>\theta;V'_k)$ and $\|d_k-d\|_\infty\to 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main1}}\label{sec:main-thm1}
Fix $h_L\in\Teich_{S,n,\theta}$ and $d\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$.

\begin{proof}[Proof of Theorem~\ref{thm:main1}(1)]
Uniqueness is Theorem~\ref{thm:bv-rigidity}; the sets $G(p_j)\subset\Hy^2$ are compact by Theorem~\ref{thm:strict-sp}. For the statement on orthogonality, we use warped coordinates~\eqref{eq:warped} around $p_j=L_j(t_j)$. There $d(X(t,r,\alpha),H_{t_j})=|t-t_j|=|g(\alpha)|r+o(r)$ and $d_\Sigma(p_j,X(t,r,\alpha))=r\sqrt{1-g(\alpha)^2}+o(r)$. The condition $\lim_{y\to p_j,\,y\in\Sigma}d(y,H_{t_j})/d_\Sigma(p_j,y)=0$ of~\cite[Def.~2.3]{CS20} holds if and only if $g\equiv 0$. By Propositions~\ref{prop:gb-particle}(3) and~\ref{prop:bic-perim}(2), this is equivalent to $\alpha_j(d)=\theta_j$.

For existence, let $d_k\in\mathcal{D}(S,P,>\theta;V'_k)$ be the polyhedral metrics given by Proposition~\ref{prop:poly-approx}, which converge uniformly to $d$. By Corollary~\ref{cor:poly}, for each $k$ there exist a unique $h_{R,k}\in\Teich_{S,n,\theta}$ and a unique future-convex Cauchy surface $\Sigma_k\subset M(h_L,h_{R,k})$ marked isometric to $(S,d_k)$ relative to $P$. Steps~P2--P5 of Proposition~\ref{prop:proper} use only the uniform convergence $d_k\to d$ relative to $P$, and they apply when the vertex set $V$ varies with $k$. Along a subsequence we have $h_{R,k}\to h_R\in\Teich_{S,n,\theta}$ and $\inf_{\Sigma_k}\ct_k\ge c_0>0$, and $\Sigma_k$ converges in the Hausdorff topology to a closed achronal locally future-convex Cauchy surface $\Sigma\subset M(h_L,h_R)$. By Proposition~\ref{prop:metric-conv}, $\Sigma$ is strictly spacelike everywhere and marked isometric to $(S,d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}(2)]
To prove continuity of $\Psi_d^+$, let $h_{L,r}\to h_L$ in $\Teich_{S,n,\theta}$, and let $h_{R,r}:=\Psi_d^+(h_{L,r})$ with unique future-convex realizations $\Sigma_r\subset M(h_{L,r},h_{R,r})$ of $(S,d)$. We apply Steps~P2--P4 of Proposition~\ref{prop:proper} with constant $d_r\equiv d$ and precompact $\{h_{L,r}\}$, so that $\lambda_{f,r}(\gamma)\le\ell_{m_{f,r}}(\gamma)+\ell_{h_{L,r}}(\gamma)$ is uniformly bounded. This shows that $\{h_{R,r}\}$ is precompact in $\Teich_{S,n,\theta}$. Let $h_R^*$ be a cluster point of $\{h_{R,r}\}$. By Step~P5 and Proposition~\ref{prop:metric-conv}, $(S,d)$ has a future-convex realization in $M(h_L,h_R^*)$, and $h_R^*=\Psi_d^+(h_L)$ by Theorem~\ref{thm:bv-rigidity}. Hence $h_{R,r}\to\Psi_d^+(h_L)$, and $\Psi_d^+$ is continuous.

To identify the inverse, embed $S\subset\R^3$ symmetrically across the plane $\{z=0\}$ with all $n$ points $p_1,\dots,p_n\in P$ on the equator $S\cap\{z=0\}$. Reflection across $\{z=0\}$ defines an orientation-reversing involutive diffeomorphism $r\colon(S,P)\to(S,P)$ fixing every $p_j\in P$ ($r^2=\id$), so such maps exist. Now let $r$ be any map with these properties. It induces a continuous involution $r^*\colon\Teich_{S,n,\theta}\to\Teich_{S,n,\theta}$ sending $\rho\mapsto R\rho(r_*\cdot)R$ ($R=E_2=\mathrm{diag}(1,-1)$). We use the ambient isometries of Section~\ref{sec:local-conv}, which all preserve particle cone angles.
\begin{itemize}
\item The map $\iota(X)=X^{-1}$ reverses time orientation and exchanges future- and past-convexity. It preserves surface orientation and the marked metric $d$, and it swaps $(h_L,h_R)\mapsto(h_R,h_L)$. Hence $\Psi_d^-(\Psi_d^+(h_L))=h_L$ and $\Psi_d^+(\Psi_d^-(h_L))=h_L$, that is, $(\Psi_d^+)^{-1}=\Psi_d^-$.
\item The map $(\sigma\circ\iota)(X)=RX^{-1}R$ preserves time orientation and future-convexity, reverses surface orientation, and sends $(h_L,h_R)\mapsto(r^*h_R,r^*h_L)$. After precomposition with $r$ we have $\Psi_{r^*d}^+(r^*h_R)=r^*h_L$, and hence $(\Psi_d^+)^{-1}=\Psi_d^-=r^*\circ\Psi_{r^*d}^+\circ r^*$.
\end{itemize}
Since $\Psi_{r^*d}^+$ and $r^*$ are continuous, $\Psi_d^+$ is a homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}(3)]
Suppose $\psi\in\Isom^+(S,P;\theta,d)$ lies in the kernel of the map into $\Mod^+(S,P;\theta)$, so $\psi$ fixes $P$ pointwise and is isotopic to $\id_S$ relative to $P$. Fix $h_0\in\Teich_{S,n,\theta}$ and let $\iota_0\colon(S,P,d)\to(\Sigma,P_\Sigma,d_\Sigma)\subset M(h_0,h_R)$ be the unique marked realization from part~(1). Both $\iota_0$ and $\iota_0\circ\psi$ are marked $(h_0,h_R)$-realizations of $(S,P,d)$. By Theorem~\ref{thm:bv-rigidity} (with $R_0=\pm I$, since $\bar\rho_{R,1}=\bar\rho_{R,2}$), $\iota_0\circ\psi=\iota_0$ as maps, so $\psi=\id_S$. Thus $\Isom^+(S,P;\theta,d)$ injects into $\Mod^+(S,P;\theta)$, and the same argument gives $\Isom^+(S,P,h_L)\hookrightarrow\Mod^+(S,P;\theta)$.

A class $[f]\in\Mod^+(S,P;\theta)$ determines a pair of compatible markings of $(h_L,d)$ preserving $p_j\mapsto\theta_j$ up to the diagonal action of $\Mod^+(S,P;\theta)$. By part~(1) it specifies a unique oriented unmarked realization pair $(M,\Sigma)$ up to $\Isom_0(\AdS^3)$. Two classes $[f],[f']\in\Mod^+(S,P;\theta)$ determine the same oriented unmarked realization pair preserving $p_j\mapsto\theta_j$ up to $\Isom_0(\AdS^3)$ if and only if $[f']=[\phi\circ f\circ\psi]$ for some $\phi\in\Isom^+(S,P,h_L)$ and $\psi\in\Isom^+(S,P;\theta,d)$. This is the stated bijection with double cosets.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:dual}}\label{sec:main-dual}
Fix $h_L\in\Teich_{S,n,\theta}$ and $d^*\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)$.

\begin{proof}[Proof of Corollary~\ref{cor:dual}]
\emph{Part 1 (Existence and uniqueness of $K$).}
By Theorem~\ref{thm:main1}(1)--(2) applied to $\Psi_{d^*}^-$, there exist a unique $h_R\in\Teich_{S,n,\theta}$ and a unique past-convex spacelike Cauchy surface $\Sigma^*\subset M:=M(h_L,h_R)$ marked isometric to $(S,d^*)$. Define the closed geodesically convex subset
\[
K:=\bigl\{y\in J^-(\partial_+\CC(M)):d(y,\Sigma^*)\le\pi/2\bigr\}\subset M.
\]
By~\cite[Lem.~9.1]{BS09}, every $x\in\Sigma^*\subset J^+(\partial_+\CC(M))$ has $d(\partial_-\CC(M),x)<\pi/2$, so every $y\in\CC(M)\subset J^+(\partial_-\CC(M))$ satisfies $d(y,\Sigma^*)<\pi/2$. Hence $\CC(M)\subset K\subset J^-(\partial_+\CC(M))$ with $\partial_+ K=\partial_+\CC(M)$. The past normal exponential map of $\Sigma^*$ on $[0,\pi/2)$ is a homeomorphism onto $I^-(\Sigma^*)$~\cite[Lem.~4.3(3) and Prop.~2.6]{BS09}. Since every $x\in\Sigma^*$ satisfies $d(\partial_+\CC(M),x)<\pi/2$, every past normal geodesic $\exp_x(tv)$ ($v\in N^1_{-,x}(\Sigma^*)$) enters $K$ before $t=\pi/2$ and remains in $K$ up to $t=\pi/2$. This means that $\Sigma^*$ can be recovered from $K$ by
\[
\Sigma^*=\Bigl\{x\in J^+(\partial_+\CC(M)):\sup_{y\in K\cap J^-(x)}d(y,x)=\frac{\pi}{2}\Bigr\},
\]
and this remains valid if $\partial_- K\cap M=\emptyset$. Uniqueness of past-convex realizations follows by applying Theorem~\ref{thm:bv-rigidity} to $\sigma(\cdot)\circ r$. This map sends $(h_L,h_R,d^*)\mapsto(r^*h_L,r^*h_R,r^*d^*)$, turns past-convex surfaces into future-convex ones, and restores orientation-preserving markings.

It remains to show that $K$ is unique. Let $K'\subset J^-(\partial_+\CC(M))$ be any closed geodesically convex subset containing $\CC(M)$ with $\partial_+ K'=\partial_+\CC(M)$ whose polar dual is $\Sigma^*$. Every $y\in K'$ satisfies $d(y,x)\le\sup_{z\in K'\cap J^-(x)}d(z,x)=\pi/2$ for all $x\in\Sigma^*\cap J^+(y)$, so $d(y,\Sigma^*)\le\pi/2$. This shows that $K'\subset K$.

For the reverse inclusion, suppose for contradiction that $y_0\in K\setminus K'$. Since $\CC(M)\subset K'$ and $K\subset J^-(\partial_+\CC(M))$, we have $y_0\in B^-(M)\setminus K'$. Because $K'$ is geodesically convex and contains $\partial_+\CC(M)$, every future timelike segment from $z\in K'$ to $\partial_+\CC(M)$ lies in $K'$, and the set $K'_+:=K'\cup J^+(\partial_+\CC(M))$ is closed and locally future-convex in $M$. Exhaust $B^-(M)$ by smooth future-convex constant-curvature leaves $S_{-k}\subset B^-(M)$~\cite[Prop.~4.4(1)]{CS20}, and set $K'_k:=K'\cap J^+(S_{-k})$ and $K^+_k:=K'_+\cap J^+(S_{-k})$. Fix $k_0$ so large that $y_0\in I^+(S_{-k_0})$. For every $k\ge k_0$, the past boundary $\Sigma'_k:=\partial_- K^+_k$ is a compact future-convex Cauchy surface in $J^+(S_{-k})\cap J^-(\partial_-\CC(M))$ with $y_0\in I^-(\Sigma'_k)$. It is strictly spacelike by Theorem~\ref{thm:strict-sp}. Since $S_{-k}\cap J^+(y_0)=\emptyset$, the compact non-empty set $\Sigma'_k\cap J^+(y_0)=\partial_- K'\cap J^+(y_0)$ is independent of $k\ge k_0$.

Let $z_*\in\partial_- K'\cap\Sigma'_k$ be a point where $z\mapsto d(y_0,z)$ attains its maximum over $\Sigma'_{k_0}\cap J^+(y_0)$. Then $\delta_*:=d(y_0,z_*)\in(0,\pi/2)$, because $\Sigma'_{k_0}\subset J^-(\partial_+\CC(M))$ and $d(y_0,\partial_+\CC(M))<\pi/2$. Moreover, $\Sigma'_k$ has a unique supporting plane $\Pi=T_{z_*}S_{\delta_*}(y_0)$ at $z_*$, and it is orthogonal to $[y_0,z_*]$ (with $y_0\in L_j$ and $\Pi=H_{t(z_*)}$ if $z_*\in L_j$, as in Proposition~\ref{prop:hull}(2)). Let $n_\Pi\in N^1_{+,z_*}(\Sigma'_k)$ be the future unit normal to $\Pi$ at $z_*$, and set $\gamma(s):=\exp_{z_*}(sn_\Pi)$. By~\cite[Lem.~4.3(3) and Prop.~2.6]{BS09}, for each $k\ge k_0$ and every $s\in[0,\pi/2)$ with $\gamma(s)\in M$ we have $\sup_{z\in K'_k\cap J^-(\gamma(s))}d(z,\gamma(s))=d(\Sigma'_k,\gamma(s))=s$. Since $K'=\bigcup_{k\ge k_0}K'_k$, letting $k\to\infty$ gives $\sup_{z\in K'\cap J^-(\gamma(s))}d(z,\gamma(s))=s<\pi/2$, so $\gamma(s)\notin\Sigma^*$ for all $s\in[0,\pi/2)$ with $\gamma(s)\in M$. Thus $\gamma([0,\pi/2))$ stays in $I^-(\Sigma^*)\cap J^+(y_0)$, which lies in the compact set $J^+(y_0)\cap J^-(\Sigma^*)\subset M$, and the limit $w_*:=\lim_{s\uparrow\pi/2}\gamma(s)$ exists in $M\cap J^-(\Sigma^*)$. Extend a future causal curve from $w_*$ to $\Sigma^*$ at some $x_*\in\Sigma^*\cap J^+(w_*)$, and concatenate it with $[y_0,z_*]$ and $\gamma([0,\pi/2])$. The resulting curve shows that $d(y_0,\Sigma^*)\ge d(y_0,x_*)\ge\delta_*+\pi/2>\pi/2$, which contradicts $y_0\in K$. Hence $K'=K$, and $(h_R,K)$ is unique.

\emph{Part 2 ($\Sigma^*\cap\CC(M)=\emptyset\iff(\Sigma^*)^*\subset M$).}
For $(\Rightarrow)$, suppose $\Sigma^*\cap\CC(M)=\emptyset$, so that the compact surface $\Sigma^*$ lies in $B^+(M)=I^+(\partial_+\CC(M))$. By~\cite[Thm.~1.1 and Cor.~4.7]{CS20}, the smooth strictly past-convex constant-curvature $K^*$-surfaces exhaust $B^+(M)$. Hence some smooth $K_0^*$-surface $S_{K_0^*}^*\subset B^+(M)$ lies strictly in the past of $\Sigma^*$ ($\Sigma^*\subset I^+(S_{K_0^*}^*)$). By~\cite[Prop.~2.7]{CS20}, its polar dual $S_{K_0}:=(S_{K_0^*}^*)^*$ is a compact smooth future-convex $K_0$-surface strictly inside $B^-(M)\subset M$. Every $w\in S_{K_0}$ satisfies $d(w,S_{K_0^*}^*)=\pi/2$ and therefore $d(w,\Sigma^*)>\pi/2$. Consequently, no point $y\in J^-(S_{K_0})$ can have $d(y,\Sigma^*)\le\pi/2$, and the past normal flow $\exp^-_{\Sigma^*}(N^1_-(\Sigma^*)\times[0,\pi/2))$ stays in the compact slab $\cl(I^+(S_{K_0})\cap I^-(\Sigma^*))\subset M$ ($\ct\ge\min_{S_{K_0}}\ct>0$). Hence $\exp_x(\frac{\pi}{2}v)\in I^+(S_{K_0})\subset M$ for every $v\in N^1_{-,x}(\Sigma^*)$. The surface $\Sigma:=(\Sigma^*)^*=\partial_- K\subset I^+(S_{K_0})\cap B^-(M)$ is a closed achronal locally future-convex Cauchy surface strictly inside $M$, supported at $y=\exp_x(\frac{\pi}{2}v)$ by the plane dual to $x\in\Sigma^*$. It is strictly spacelike everywhere by Theorem~\ref{thm:strict-sp}, and its future dual $\{\exp_y(\frac{\pi}{2}n):y\in\Sigma,\ n\in N^1_{+,y}(\Sigma)\}$ is $\Sigma^*$. Indeed, reversing the past normals of $\Sigma^*$ shows that the future dual contains $\Sigma^*$ and that $d(\Sigma,x)=\pi/2$ for every $x\in\Sigma^*$. Conversely, let $y\in\Sigma$ and $n\in N^1_{+,y}(\Sigma)$. By~\cite[Lem.~4.3(3) and Prop.~2.6]{BS09}, $d(\Sigma,\exp_y(sn))=s$ for $s<\pi/2$, so $\exp_y(sn)$ does not reach $\Sigma^*$ before $s=\pi/2$ and stays in the compact set $J^+(y)\cap J^-(\Sigma^*)$. Hence $w:=\exp_y(\frac{\pi}{2}n)$ exists in $J^-(\Sigma^*)$. If $w\notin\Sigma^*$, then $d(y,\Sigma^*)>\pi/2$, which contradicts $y\in K$.

For $(\Leftarrow)$, suppose $p\in\Sigma^*\cap\CC(M)$. Any supporting plane $\Pi$ to $\Sigma^*$ at $p$ with past unit normal $v\in N^1_{-,p}(\Sigma^*)$ also supports $\partial_+\CC(M)$ at $p$. By the time-reversed~\cite[Lem.~1.6(1)]{BS09} and~\cite[Lem.~9.1]{BS09}, the maximal past geodesic $\exp_p(tv)$ has length $\pi/2$ in $M$, reaching $\partial_{\mathrm{past}}M$ at $t=\pi/2$. Hence $\exp_p(\frac{\pi}{2}v)\notin M$ and $(\Sigma^*)^*\not\subset M$.

\emph{Part 3 (Complete geodesics in $\Sigma^*\setminus\Sing$).}
We show that $\Sigma^*$ meets $\CC(M)$ if and only if it contains a complete immersed ambient spacelike geodesic of $M\setminus\Sing$. If $\Sigma^*\cap\CC(M)\ne\emptyset$, pick $p\in\Sigma^*\cap\partial_+\CC(M)$ and a supporting plane $\Pi$ to $\Sigma^*$ (and hence to $\partial_+\CC(M)$) at $p$. Either $p$ lies on a bending leaf $\ell\subset\partial_+\CC(M)\setminus P$, and then $\ell\subset\Pi\cap J^-(\Sigma^*)$ lies in $\Sigma^*$, or $p$ lies in a flat stratum $F\subset\partial_+\CC(M)$ with $\cl(F)\subset\Sigma^*$. In the second case, $\cl(F)$ contains a complete immersed ambient spacelike geodesic $\ell\subset M\setminus\Sing$. When $\lambda_p\ne 0$ we can take a boundary leaf of $F$. When $M$ is Fuchsian we can take almost any geodesic in $H_0\setminus P$, since only countably many rays from $x\in H_0\setminus P$ meet $P$.

Conversely, let $\Sigma^*\cap\CC(M)=\emptyset$ and suppose for contradiction that $\ell\colon\R\to\Sigma^*\setminus\Sing$ is a unit-speed complete immersed ambient spacelike geodesic. Let $S_{K_0^*}^*\subset B^+(M)$ lie strictly in the past of $\Sigma^*$ as in Part~2. Then $f(x):=\sin(d(x,S_{K_0^*}^*))\in[\sin\delta_1,1)$ on the compact surface $\Sigma^*$ (using $d<\pi/2$ from~\cite[Lem.~4.5]{BS09}). Pick $s_k\in\R$ with $f(\ell(s_k))\to M_0:=\sup_\R f(\ell(s))\in[\sin\delta_1,1)$, and pass to a subsequence with $\ell(s_k)\to z_0\in\Sigma^*$. Let $y_0\in S_{K_0^*}^*$ realize $d(z_0,S_{K_0^*}^*)=:\delta_0=\arcsin M_0$, and set $\ell_k(s):=\ell(s_k+s)$.

\emph{Case A ($z_0\in\Sigma^*\setminus\Sing$, or $z_0\in L_j$ and $y_0\in L_j$).}
Let $\Pi$ be the supporting plane to $S_{K_0^*}^*$ at $y_0$. When $z_0,y_0\in L_j$, $\Pi=H_{t(y_0)}$ is $R_{\theta_j}$-invariant since $S_{K_0^*}^*$ is orthogonal to $L_j$. By Theorem~\ref{thm:strict-sp}, there exists $\delta>0$ such that for all large $k$, $\ell_k([-\delta,\delta])\subset\Sigma^*\setminus\Sing$ stays in a small neighborhood of $z_0$ where $h_k(s):=\sin(d(\ell_k(s),\Pi))$ is smooth and solves $h_k''=h_k$. Since the past-convex surface $S_{K_0^*}^*$ lies in $J^-(\Pi)$, we have $h_k(s)\le f(\ell_k(s))\le M_0$. Averaging at $\pm\delta$ gives
\[
M_0\ge\frac{h_k(\delta)+h_k(-\delta)}{2}=h_k(0)\cosh\delta\longrightarrow M_0\cosh\delta>M_0,
\]
a contradiction.

\emph{Case B ($z_0\in L_j$ and $y_0\notin L_j$).}
Center Klein coordinates on $W_{\theta_j}$ at $z_0=I$, where $\Sigma^*=\{z_3=-u\le 0\}$ with $u\ge 0$ by Proposition~\ref{prop:gb-particle}(3). For each large $k$, the Klein line $\ell_k$ misses $L_j$ at Euclidean radius $d_k\to 0$, attained at angle $\alpha_k$. The two points $Q_k^\pm\in\ell_k$ at angles $\alpha_k\pm\theta_j/2$ lie at radius $d_k/\cos(\theta_j/2)\to 0$ in $W_{\theta_j}$ and represent the same point $(r,\alpha\bmod\theta_j)$ in $W_{\theta_j}$, so $z_3(Q_k^-)=z_3(Q_k^+)$. Since $\ell_k$ is a Euclidean line in Klein coordinates, $z_3\equiv c_k\to 0$ is constant along $\ell_k\cap W_{\theta_j}$. In the limit we find a ray $\alpha_*$ with $u(re_{\alpha_*})=0$ for all $r\in[0,r_0]$. Convexity of $u\ge 0$ on the open sector $\{\alpha\in(\alpha_*,\alpha_*+\theta_j)\}$ of width $\theta_j<\pi$ implies $u\equiv 0$ on the horizontal disk $B_{r_1}(z_0)\subset H_{t(z_0)}\subset\Sigma^*$ ($r_1:=r_0\cos(\theta_j/2)$).

The maximizing geodesic $[y_0,z_0]$ meets $L_j$ at $z_0=I$ with radial rapidity $R>0$ along some angle $\alpha_0\in\R/\theta_j\Z$. Since $\theta_j<\pi$, every $x=X(0,r,\alpha)\in B_{r_1}(z_0)\setminus\{z_0\}$ has a lift $\tilde\alpha\equiv\alpha\pmod{\theta_j}$ with $\cos(\tilde\alpha-\alpha_0)\ge\cos(\theta_j/2)>0$. It follows that
\[
-\langle x,y_0\rangle_{2,2}=\cos\delta_0\cosh r-\sin\delta_0\sinh R\sinh r\cos(\tilde\alpha-\alpha_0)<\cos\delta_0
\]
for all $r\in(0,r_2]$. We evaluate this at the limit point $x_*:=\lim_k\ell_k(r_2/2)\in B_{r_1}(z_0)\cap\{r=r_2/2\}$. Then $M_0\ge\lim_k f(\ell_k(r_2/2))=f(x_*)\ge\sin d(x_*,y_0)>\sin\delta_0=M_0$, a contradiction.

\emph{Part 4 (Cones, caps, and the cases (a)--(c)).}
Suppose that $\Sigma\subset M$. At each $p_j^*=L_j(t_j)\in\Sigma^*\cap L_j$, Propositions~\ref{prop:gb-particle}(3) and~\ref{prop:bic-perim}(2) identify $N^1_{-,p_j^*}(\Sigma^*)$ with $D_-(p_j^*)/R_{\theta_j}$, which has area $\alpha_j(d^*)-\theta_j$. If $\alpha_j(d^*)=\theta_j$, then $D_-(p_j^*)=\{-L'_j(t_j)\}$, so $\Sigma$ passes through $q_j:=L_j(t_j-\pi/2)$. Since $\Sigma^*$ is the future dual of $\Sigma$ (Part~2), the map $n\mapsto\exp_{q_j}(\frac{\pi}{2}n)$ sends the future unit normals of $\Sigma$ at $q_j$ into $\Sigma^*\cap H_{t_j}$. Suppose that $\Sigma^*$ contains a horizontal disk centered at $L_j(t_j)$. At an interior point $x\ne L_j(t_j)$ of the disk, the past unit normal of $\Sigma^*$ is that of $H_{t_j}$, and its geodesic reaches $q_j$ at time $\pi/2$. The reversed geodesic is normal to $\Sigma$ at $q_j$ and is not tangent to $L_j$, so $\Sigma$ is not orthogonal to $L_j$ at $q_j$. Conversely, if $\Sigma$ is not orthogonal to $L_j$ at $q_j$, then its tangent cone $\{t=rg(\alpha)\}$ there satisfies $m:=\min g>0$ by Proposition~\ref{prop:gb-particle}(3). Every $p\in\D$ with $\|p\|\le m$ satisfies $p\cdot e_\alpha\le g(\alpha)$ for all $\alpha$ and is therefore a normal of $\Sigma$ at $q_j$. The images of these normals form the horizontal disk of radius $\arctanh m$ centered at $L_j(t_j)$, which lies in $\Sigma^*$. If $\alpha_j(d^*)>\theta_j$, every $v\in N^1_{-,p_j^*}(\Sigma^*)$ satisfies $\langle\exp_{p_j^*}(\frac{\pi}{2}v),p_j^*\rangle_{2,2}=0$. Pushing $N^1_{-,p_j^*}(\Sigma^*)$ to the past by $\pi/2$ maps $D_-(p_j^*)/R_{\theta_j}$ isometrically onto a totally geodesic horizontal hyperbolic cap $F_j\subset H_{t_j-\pi/2}$ orthogonal to $L_j$ at $L_j(t_j-\pi/2)$. The cap has cone angle $\theta_j$ and hyperbolic area $\Area_{\Hy^2}(F_j)=\Area_{\Hy^2}(D_-(p_j^*))=\alpha_j(d^*)-\theta_j>0$.

We now show that $\Sigma\subset M$ in the cases (a)--(c).
\begin{itemize}
\item[(a)] Suppose for contradiction that $\Sigma^*\cap\CC(M)\ne\emptyset$. By Part~3, $\Sigma^*\setminus\Sing$ contains a complete ambient spacelike geodesic $\ell$. By assumption, $d^*$ is locally $\CAT(-1-c_0)$ near $p:=\ell(0)$ for some $c_0>0$. Center a regular Klein chart, so small that it meets $\Sigma^*$ inside this neighborhood, at $p=I$ with supporting plane $\Pi=\{z_3=0\}$ containing $\ell=\{(z_1,0,0)\}$ on $[-2a,2a]$. In this chart $\Sigma^*$ is a concave graph $z_3=-u(z_1,z_2)\le 0$ with $u\ge 0$ convex on $B_{3a}(0)$ and $u(z_1,0)\equiv 0$. For every $z_1\in(-2a,2a)$, $u(\cdot,0)\equiv 0$ implies $(0,q_2^+(z_1))\in\partial u(z_1,0)$, where $q_2^+(z_1):=\lim_{z_2\downarrow 0}u(z_1,z_2)/z_2\ge 0$. By convexity $u(z'_1,z_2)\ge q_2^+(z_1)z_2$, and hence $q_2^+(z'_1)\ge q_2^+(z_1)$ for all $z_1,z'_1\in(-2a,2a)$. This means that $q_2^+(z_1)\equiv q_*$ is constant.

Set $b_1:=a$. The function $\tilde u(z_1,z_2):=u(z_1,z_2)-q_*z_2\ge 0$ is convex on $[-a,a]\times[0,b_1]\subset B_{2a}(0)$ with $\tilde u(z_1,0)\equiv 0$, and $\tilde u(z_1,z_2)/z_2\downarrow 0$ monotonically as $z_2\downarrow 0$. By Dini's theorem, $m(b):=\max_{z_1\in[-a,a]}\tilde u(z_1,b)/b\to 0$ as $b\downarrow 0$. On the open rectangle $U_b:=(-a/2,a/2)\times(b/4,b/2)$ ($\Leb^2(U_b)=ab/4$), every $(z_1,z_2)\in\overline U_b$ and $(\tilde q_1,\tilde q_2)\in\partial\tilde u(z_1,z_2)$ satisfy $|\tilde q_1|\le\frac{2}{a}m(b)b$ and $0\le\tilde q_2\le 2m(b)$, so $\Leb^2(\partial u(\overline U_b))=\Leb^2(\partial\tilde u(\overline U_b))\le\frac{32}{a^2}m(b)^2\Leb^2(U_b)$.

The mollifications $u_k:=u*\rho_k\to u$ define smooth strictly spacelike concave graphs on $\overline B_{2a}(0)$. By Lemma~\ref{lem:klein-len}, their intrinsic path metrics $d_k$ on $\overline B_{2a}(0)$ converge uniformly to $d^*_{\overline B_{2a}(0)}$, which coincides locally with $d^*$ on $B_{2a}(0)$. By~\eqref{eq:unif-sp}, there exists $c_1>0$ such that $dA_{d^*}\ge c_1^2\,d\Leb^2$ on $B_{2a}(0)$. Each $d_k$ has $\omega^+_{d_k}\equiv 0$ and uniformly bounded total curvature variation $-\omega_{d_k}=(1+\det A_k)\,dA_{d_k}$, and $(\det A_k)\,dA_{d_k}=\frac{\lambda_k^2}{\sqrt{\det g_k}}\det(D^2 u_k)\,dz_1\,dz_2\le C_0\det(D^2 u_k)\,dz_1\,dz_2$ by~\eqref{eq:ii-klein}. We use weak-* convergence of curvature and area measures of surfaces of bounded integral curvature~\cite{AZ67} and weak-* upper semicontinuity of Monge--Amp\`ere measures on the compact set $\overline U_b$. These give
\[
\begin{aligned}
c_0 c_1^2\,\Leb^2(U_b)
&\le(-\omega_{d^*}-\Area_{d^*})(U_b)
\le\liminf_{k\to\infty}(-\omega_{d_k}-\Area_{d_k})(U_b)\\
&\le C_0\,\Leb^2\bigl(\partial u(\overline U_b)\bigr)
\le\frac{32C_0 m(b)^2}{a^2}\,\Leb^2(U_b),
\end{aligned}
\]
which contradicts $m(b)\to 0$ as $b\downarrow 0$. Hence $\Sigma^*\cap\CC(M)=\emptyset$ and $\Sigma\subset M$.
\item[(b)] If $\Sigma^*$ is strictly polyhedral, then $d_{\mathrm{timelike}}(\Sigma^*,\partial_+\CC(M))>0$~\cite[\S3.4.5]{Pro25}. Hence $\Sigma^*\cap\CC(M)=\emptyset$ and $\Sigma\subset M$.
\item[(c)] If $h_R=h_L$, then $\CC(M)=H_0$ is a single horizontal slice. If $\Sigma^*$ met $H_0$ at $p$, any supporting plane to $\Sigma^*$ at $p$ would contain $H_0$ on its past side while passing through $p\in H_0$. This would imply $\Sigma^*=H_0$ and $d^*=h_L$.
\end{itemize}
Finally, suppose that $\Sigma^*\cap\CC(M)\ne\emptyset$. By Part~2, $(\Sigma^*)^*$ meets $\partial_{\mathrm{past}}M$. A future-convex Cauchy surface $\Sigma'\subset M(h_L,h'_R)$ realizing the dual metric $d^*$ would have a past-convex dual $(\Sigma')^*\subset M(h_L,h'_R)$ marked isometric to $(S,d^*)$. By uniqueness we would have $h'_R=h_R$, $(\Sigma')^*=\Sigma^*$, and $\Sigma'=((\Sigma')^*)^*=(\Sigma^*)^*$, which contradicts $\Sigma'\subset M(h_L,h_R)$.
\end{proof}
\space
\section{Pairs of metrics}\label{sec:paired}

In this section we prove Theorem~\ref{thm:main2}. The main step is an estimate that keeps the spacetimes in the degree argument in a compact set.

\subsection{A distance estimate in \texorpdfstring{$\AdS^3$}{AdS3}}\label{sec:paired-proj}

\begin{lemma}\label{lem:proj-loc}
Let $\Delta\subset\AdS^3=\SL_2(\R)$ be a complete past-convex spacelike surface, let $z\in I^-(\Delta)$ have timelike distance $t:=d_{\AdS^3}(z,\Delta)\in(0,\pi/2)$ attained at $p=\pi_\Delta(z)\in\Delta$, and let $q_0\in\Delta\cap I^+(z)$ have $t_0:=d_{\AdS^3}(z,q_0)\in(0,t]$. Then
\begin{equation}\label{eq:proj-loc}
\cosh\bigl(d_\Delta(q_0,p)\bigr)\le-\langle p,q_0\rangle_{2,2}\le\frac{\cos t_0}{\cos t}.
\end{equation}
\end{lemma}

\begin{proof}
Let $N_p$ be the future unit normal to the supporting plane $\Pi_p$ of $\Delta$ at $p$ orthogonal to the maximizing geodesic from $z$ to $p$, so that $z=\cos t\,p-\sin t\,N_p$. Since $\Delta$ is past-convex, $q_0\in\Delta\subset J^-(\Pi_p)$ satisfies $\langle q_0,N_p\rangle_{2,2}\ge 0$. (At $p=I$ and $N_p=E_0$, the condition $z_3\le 0$ gives $\langle X,E_0\rangle=-\rho z_3\ge 0$.) Hence
\[
\cos t_0=-\langle z,q_0\rangle_{2,2}=-\cos t\,\langle p,q_0\rangle_{2,2}+\sin t\,\langle N_p,q_0\rangle_{2,2}\ge-\cos t\,\langle p,q_0\rangle_{2,2},
\]
which proves the second inequality of~\eqref{eq:proj-loc}. For the first inequality, intersect $\Delta$ with the totally geodesic timelike plane $P_{q_0,p}:=\Span(q_0,p,N_p)\cap\SL_2(\R)\cong\AdS^2$. The curve $\sigma_{2\mathrm{D}}:=P_{q_0,p}\cap\Delta$ is past-convex and spacelike, and it joins $q_0$ to $p$ in the future of the spacelike chord $[q_0,p]\subset P_{q_0,p}$. By~\cite[Lem.~8]{Dia13}, $d_\Delta(q_0,p)\le\len(\sigma_{2\mathrm{D}})\le\len([q_0,p])=\arccosh(-\langle p,q_0\rangle_{2,2})$, which is the first inequality of~\eqref{eq:proj-loc}.
\end{proof}

\subsection{The collar estimate}\label{sec:paired-collar}

\begin{theorem}\label{thm:diallo-part}
Assume $3g-3+n\ge 1$, and let $K\subset\Teich_{S,n,\theta}$ be compact. For every $\eps>0$, there exists $L_*=L_*(K,\eps,g,n,\theta)>0$ such that whenever $M\in\GH_{S,n,\theta}$ has upper convex-core boundary metric $m_p\in K$ and bending lamination $\lambda_p\in\ML_{S,n}$ with $\ell_{m_p}(\lambda_p)\ge L_*$, the lower convex-core boundary metric $m_f$ satisfies
\begin{equation}\label{eq:diallo-bound}
\ell_{m_f}(\lambda_p)\le\eps\,\ell_{m_p}(\lambda_p).
\end{equation}
Consequently, if both $m_f,m_p\in K$, then $(h_L,h_R)$ lies in a compact subset of $\Teich_{S,n,\theta}\times\Teich_{S,n,\theta}$.
\end{theorem}

\begin{proof}
Weighted simple closed curves are dense in $\ML_{S,n}$~\cite{FM12} (cf.~\cite[Lem.~3.23]{CS20}), and $(m_p,\lambda_p)\mapsto m_f$ is jointly continuous~\cite[Prop.~3.1, Cor.~3.2, Prop.~5.9, and Lem.~5.10]{BS09}. It therefore suffices to prove~\eqref{eq:diallo-bound} when $\lambda_p=wc$ for a simple closed $m_p$-geodesic $c\subset\partial_+\CC(M)\setminus P$ ($w>0$), with $L_*$ independent of $(c,w)$. Here the curves $w_kc_k$ that approximate $\lambda_p$ are rescaled such that $\ell_{m_p}(w_kc_k)=\ell_{m_p}(\lambda_p)$, so that they satisfy the same lower bound for the length. This detail, the count in Step~1 and some details of Steps~3 and~4 were first given in~\cite[Remark~9.4 and Lemma~10.8]{TomR}.

The proof follows the strategy of~\cite{Dia13}. For most points $x\in c$ we show that the past normal geodesic from $x$ stays in $\CC(M)$ for a time close to $\pi/2$. In the timelike annulus below $c$, the curve at this distance from $c$ is short, and this bounds the length of $c$ on $\partial_-\CC(M)$. The particles are avoided because Steps~2 and~3 take place in the past normal collars of balls of $\partial_+\CC(M)$ that are centered on $c$, have a fixed radius $r_0$, and do not meet $P$.

\emph{Step 1 (Choice of constants; disjointness of chords).}
Given $\eps>0$, choose $\eps'\in(0,\pi/4)$ so that $c_\eps:=\sin\eps'=\cos(\pi/2-\eps')\le\eps/2$. Set $v_j:=\arccosh(1/\sin(\theta_j/2))$ and $v_0:=\min_jv_j>0$ (Proposition~\ref{prop:proper}, Step~P1), $s_K:=\inf_{m\in K}\sys_{np}(m)>0$ (since $K$ is compact), and
\[
r_0:=\min\!\left(\frac{v_0}{2},\;\frac{s_K}{4},\;\frac{1}{2}\right)>0.
\]
We claim that for every $m_p\in K$ and every $x\in c$, the open $m_p$-ball $B_{r_0}(x)\subset\partial_+\CC(M)\setminus P$ is embedded, disjoint from $P$, and isometric to $B_{r_0}^{\Hy^2}(0)$. To see this, suppose that the claim is false. Then two different radii of length less than $r_0$ end at the same point. They form a loop at $x$ of length less than $2r_0$, which is not contractible in $S\setminus P$, since by the Gauss--Bonnet formula two geodesic arcs do not bound a hyperbolic disc. All such loops have distance at least $v_0-r_0>0$ from $P$, and there is a shortest one. It is a geodesic loop, and it is simple, since otherwise one could remove a subloop or shorten the rest. If it is non-peripheral in $S\setminus P$, its length is at least $s_K\ge 4r_0>2r_0$. If it is peripheral around $p_j\in P$, its length is at least $2\arcsinh(\sinh v_j\sin(\theta_j/2))=2\arcsinh(\cos(\theta_j/2))$, and we show that this is larger than $2r_0$ for all $\theta_j\in(0,\pi)$. Write $u:=\cos(\theta_j/2)\in(0,1)$. For $u\le 0.7616$ we have $\sinh(2\arcsinh u)=2u\sqrt{1+u^2}>u/\sqrt{1-u^2}=\sinh v_j$ (as $4(1-u^4)>1$), so $2\arcsinh u>v_j\ge 2r_0$. For $u>0.7616$ we have $2\arcsinh u>1.404>1\ge 2r_0$. Both cases are impossible, which proves the claim.

Since $c$ is a compact simple closed geodesic in $(S\setminus P,m_p)$, $c\cap B_{r_0}(x)$ consists of finitely many chords $D_0,D_1,\dots,D_N$. Their complete geodesic extensions in $\Hy^2$ are pairwise disjoint. To prove this, note that any two chords $D_i,D_j$ meeting $B_{r_0}(x)$ contain points $a_i\in D_i$, $a_j\in D_j$ with $d_{\Hy^2}(a_i,a_j)<2r_0\le v_0$. Suppose that their complete extensions met at some $q\in\Hy^2$. By convexity of $z\mapsto d_{\Hy^2}(z,D_i)$, every point of the closed hyperbolic triangle $\Delta(a_i,a_j,q)$ would be at distance less than $2r_0\le v_0$ from $D_i$. Since $d_{m_p}(c,P)\ge v_0$ everywhere on $S$, developing $\Delta(a_i,a_j,q)$ into $(S,m_p)$ from $[a_i,a_j]\subset B_{r_0}(x)$ would avoid $P$ and give a self-intersection of $c$ in $S\setminus P$, a contradiction.

Bending $\Hy^2$ along the pairwise disjoint geodesics $D_0,\dots,D_N$ with weight $w$ produces a complete past-convex pleated surface $\Delta_{\mathrm{full}}:=B(\Hy^2)\subset\AdS^3=\SL_2(\R)$. By~\cite[Lems.~4.3(3) and~9.1]{BS09}, the past normal exponential collar
\[
W:=\exp^-\!\Bigl(N^1_-\bigl(B_{r_0}(x)\bigr)\times[0,\pi/2)\Bigr)\subset M\setminus\Sing
\]
is embedded, simply connected, smooth, and globally isometric to $\widetilde W:=\exp^-(N^1_-(\Delta)\times[0,\pi/2))\subset\SL_2(\R)$, where $\Delta:=B(B_{r_0}^{\Hy^2}(0))\subset\Delta_{\mathrm{full}}$. We normalize $\Delta$ so that $x=I$, the middle supporting plane $\Pi_x=H_0=\{\langle X,E_0\rangle_{2,2}=0\}$ bisects the dihedral angle $w$ along $D_0$, the leaf $D_0\subset c$ passes through $I$ along $E_2$, and the orthogonal timelike plane is $P_\perp(x):=\{\langle X,E_2\rangle_{2,2}=0\}=\Span(I,E_0,E_1)\cap\SL_2(\R)\cong\AdS^2$. Let $z=\cos t\,p-\sin t\,N_p\in\widetilde W$ with $t\in[0,\pi/2)$. Past-convexity gives $\langle I,N_p\rangle_{2,2}\ge 0$, and achronality gives $\langle p,I\rangle_{2,2}\le -1$. Hence $\langle z,I\rangle_{2,2}\le-\cos t<0$, and $\widetilde W$ lies strictly inside the single affine Klein chart $\{x_0=\frac{1}{2}\tr X>0\}$.

We work with two scales $\gamma_0<\alpha_0$ and a bending threshold $A$, defined by
\[
\alpha_0:=\min\!\left(\frac{r_0}{4},\;\frac{c_\eps}{4},\;\frac{1}{4}\right)>0,
\qquad
A:=\ln\!\left(\frac{64}{c_\eps\alpha_0}\right)>4,
\]
\[
\gamma_0:=\min\!\left(\frac{\alpha_0}{8},\;\frac{c_\eps}{16}\,e^{-8A}\,\min\bigl(1,\tanh(r_0/4)\bigr)\right)>0.
\]
These choices give $\frac{1}{2}c_\eps e^A=\frac{32}{\alpha_0}\ge 128$, $\frac{16}{c_\eps e^A}=\frac{\alpha_0}{4}\le\frac{1}{16}$, and $\frac{1}{4}c_\eps e^A=\frac{16}{\alpha_0}$. 
For $x\in c$ and $a>0$, let $g_x^l(a)$ and $g_x^r(a)$ be the $m_p$-geodesic segments of length $a$ that start at $x$ orthogonally to $c$, to the left and to the right of $c$, and let $n_l^a(x)$ and $n_r^a(x)$ be the numbers of their intersection points with $c$, including $x$. Let $s_0:=\gamma_0/4$, let $A_S:=-2\pi\chi(S,\theta)$ be the area of $m_p$, and put $\beta_0:=\frac{\eps s_0}{8A_S}$. We claim that
\begin{equation}\label{eq:diallo-meas}
\ell_{m_p}\Bigl(\bigl\{x\in c:\min\bigl(n_l^{s_0}(x),\,n_r^{s_0}(x)\bigr)\le\beta_0\,\ell_{m_p}(c)\bigr\}\Bigr)
\le\frac{\eps}{2}\,\ell_{m_p}(c).
\end{equation}
Let $k_0:=\beta_0\ell_{m_p}(c)$, let $c'\subset c$ be the set of all $x$ with $n_r^{s_0}(x)\le k_0$, and let $F\colon c'\times[0,s_0]\to S$ send $(x,t)$ to the point at distance $t$ from $x$ on $g_x^r(s_0)$. For the metric $dt^2+\cosh^2t\,dx^2$ the map $F$ is a local isometry. We show, as in the proof of~\cite[Lemma~10.8]{TomR}, that a point $q\in S$ has at most $2k_0$ preimages. Let $(x_1,t_1),\dots,(x_k,t_k)$ be different preimages with $t_i>0$, and let $\tilde q$ be a lift of $q$ to the universal cover of $S\setminus P$. The points $(x,0)$ form a null set. The preimages belong to $k$ different lifts $D_1,\dots,D_k$ of $c$, because two perpendiculars from $\tilde q$ to the same lift would bound a triangle with two right angles, and $\tilde q$ has the distance $t_i\le s_0$ from $D_i$. Since $2s_0<r_0$, all feet of the perpendiculars from $\tilde q$ to the $D_i$ lie in a lift of the ball $B_{r_0}(x_1)$, which is isometric to a disc of $\Hy^2$, and as shown above the $D_i$ extend to pairwise disjoint complete geodesics of $\Hy^2$. Let $H_i$ be the open half-plane bounded by $D_i$ that does not contain $\tilde q$. Any two of the $H_i$ are nested or disjoint. Seen from $\tilde q$, the half-plane $H_i$ has the angle $2\arccos(\tanh t_i)>2\pi/3$, because $t_i\le s_0<\frac1{16}$. Hence no three of them are pairwise disjoint, and by Dilworth's theorem at least $k/2$ of them form a chain $H_1\supset H_2\supset\dots\supset H_j$, after renumbering. The perpendicular from its foot $x_j$ on $D_j$ to $\tilde q$ is a part of $g^r_{x_j}(s_0)$ and crosses $D_1,\dots,D_{j-1}$. Therefore $j\le n_r^{s_0}(x_j)\le k_0$ and $k\le2k_0$. It follows that $s_0\,\ell_{m_p}(c')\le\int_{c'\times[0,s_0]}\cosh t\,dt\,dx\le2k_0A_S$, that is, $\ell_{m_p}(c')\le\frac\eps4\ell_{m_p}(c)$. The same estimate holds on the left, and~\eqref{eq:diallo-meas} follows.
Finally set $L_*:=\frac{2A}{\beta_0}>0$. The constants are chosen in the order $\eps$, $\eps'$, $r_0$, $\alpha_0$, $A$, $\gamma_0$, $\beta_0$, $L_*$, each depending only on those before it.

\emph{Step 2 (Crossing the bending lines).}
Let $x\in c$ have middle supporting plane $\Pi_x=H_0$. At $s=0$ the initial plaque $\Pi_0$ immediately to the right of $D_0$ jumps by $\varphi_0=\varphi_0^{2\mathrm{D}}=w/2$, with $a_0=0$ and $\Psi_0=0$. We follow the 2D curve $\tilde c_\perp(s):=P_\perp(x)\cap\Delta$ ($s\ge 0$ unit arclength, $\tilde c_\perp(0)=I$, $\tilde c'_\perp(0^+)=\cosh(w/2)E_1-\sinh(w/2)E_0$) across the subsequent leaves $D_1,\dots,D_k$, which it crosses at $0<s_1<\dots<s_k\le\gamma_0$ with weights $\varphi_i=w>0$. On the plaque $\Pi_{i-1}$ immediately before $D_i$, let $N_{i-1}$ be the future unit normal, $v_i$ the unit tangent of $D_i$, and $w_i^-\in T_{p_i}\Pi_{i-1}$ the forward unit normal. The past-convex boost across $D_i$ gives $N_i=\cosh\varphi_i\,N_{i-1}-\sinh\varphi_i\,w_i^-$ and $w_i^+=-\sinh\varphi_i\,N_{i-1}+\cosh\varphi_i\,w_i^-$. Set $a_i:=\langle N_i,E_2\rangle_{2,2}$ and $b_i^\pm:=\langle w_i^\pm,E_2\rangle_{2,2}$. Let $\psi_i^\pm$ be the intrinsic angle in $\Pi_{i-1}$ (respectively $\Pi_i$) between $\tilde c'_\perp(s_i^\pm)$ and $w_i^\pm$. Let $\Psi_i$ be the intrinsic angle in $B_{r_0}^{\Hy^2}(0)$ between $\tilde c'_\perp(s_i^+)$ and the $D_0$-orthogonal Fermi foliation $(u,s_{\Fermi})$, in which the metric is $ds_{\Fermi}^2+\cosh^2(s_{\Fermi})\,du^2$ and $s_{\Fermi}:=d_{\Hy^2}(\cdot,D_0)$.

Since $p_i,\tilde c'_\perp(s_i^\pm)\in P_\perp(x)$ ($\perp E_2$) and $(N_{i-1},w_i^-,v_i)$ is orthonormal in $T_{p_i}\AdS^3$, we have $\langle v_i,E_2\rangle=\sqrt{1+a_{i-1}^2-(b_i^-)^2}$ and $b_i^-=-\sin\psi_i^-\sqrt{1+a_{i-1}^2}$. This leads to a version of Snell's law,
\begin{equation}\label{eq:snell}
\tan\psi_i^+=-\frac{b_i^+}{\langle v_i,E_2\rangle}
=\cosh\varphi_i\,\tan\psi_i^-+\sinh\varphi_i\,\frac{a_{i-1}}{\langle v_i,E_2\rangle}.
\end{equation}
Across each flat plaque $\Pi_{i-1}$, Clairaut's equation $\cosh(s_{\Fermi})\sin\Psi=\mathrm{const}$ implies that $|\Psi|$ is non-increasing as $s_{\Fermi}$ increases. The complete extensions $D_i$ and $D_0$ are disjoint in $\Hy^2$ by Step~1, so $\cosh(d_{\Hy^2}(p_i,D_0))\cos(\text{tilt})=\cosh(d_{\Hy^2}(D_i,D_0))\ge 1$. Therefore $|\text{tilt}|\le\arcsin(\tanh\gamma_0)<\gamma_0$ and $|\psi_i^-|\le|\Psi_{i-1}|+\gamma_0$.

Set $Z_i:=|a_i|+|\Psi_i|+\gamma_0$, with $Z_0=\gamma_0$. Assume inductively that $Z_{i-1}\le 1/4$; then $|\tan\psi_i^-|\le 2|\psi_i^-|$, $\langle v_i,E_2\rangle\ge 1/2$, and $\sqrt{1+a_{i-1}^2}\le\sqrt{2}$. Write $\xi:=|a_{i-1}|$ and $\eta:=|\Psi_{i-1}|+\gamma_0$, so that $|\psi_i^-|\le\eta$. By~\eqref{eq:snell} and $|\psi_i^+-\psi_i^-|\le|\tan\psi_i^+-\tan\psi_i^-|$,
\[
Z_i\le(\cosh\varphi_i+2\sinh\varphi_i)\xi+\bigl(1+2(\cosh\varphi_i-1)+\sqrt{2}\sinh\varphi_i\bigr)\eta\le e^{2\varphi_i}Z_{i-1},
\]
since $e^{2\varphi}-(\cosh\varphi+2\sinh\varphi)=\frac{1}{2}e^{-\varphi}(e^\varphi-1)^2(2e^\varphi+1)\ge 0$ and $2e^\varphi-1\le e^{2\varphi}$ for $\varphi\ge 0$. By induction, whenever $\Phi_{\ext}(s_k):=\sum_{i=1}^k\varphi_i\le 4A$,
\begin{equation}\label{eq:lyapunov}
|a_k|+|\Psi_k|+\gamma_0=Z_k\le e^{2\Phi_{\ext}(s_k)}\gamma_0\le e^{8A}\gamma_0\le\frac{c_\eps}{16}\min\bigl(1,\tanh(r_0/4)\bigr)<\frac{1}{16}.
\end{equation}
The same bound holds for every intermediate 3D supporting normal $N_0(\tilde\varphi)=\cosh\tilde\varphi\,N_{i-1}-\sinh\tilde\varphi\,w_i^-$ ($\tilde\varphi\in[0,\varphi_i]$) at a corner $s_i$. The 2D unit normals in $P_\perp(x)$ are $n_\perp(s_i^-)=N_{i-1}^\perp/\sqrt{1+a_{i-1}^2}$ and $n_\perp(s_i^+)=N_i^\perp/\sqrt{1+a_i^2}$. We expand $\cosh^2(\varphi_i^{2\mathrm{D}})-1$ using $a_i-\cosh\varphi_i\,a_{i-1}=-\sinh\varphi_i\,b_i^-$ and obtain
\begin{equation}\label{eq:3d-2d}
\sinh\bigl(\varphi_i^{2\mathrm{D}}\bigr)=\frac{\cos\psi_i^-}{\sqrt{1+a_i^2}}\,\sinh(\varphi_i).
\end{equation}
By~\eqref{eq:lyapunov}, $\cos\psi_i^-/\sqrt{1+a_i^2}>3/4$, so $\varphi_i^{2\mathrm{D}}\ge\frac{3}{4}\varphi_i$ for every $i=1,\dots,k$.

\emph{Step 3 (The bound $t_y:=\len(\tau_x\cap\CC(M))\ge\pi/2-\eps'$).}
We take $\Pi_x$ to be the middle supporting plane bisecting $w$ along $D_0$, and let $\tau_x$ be the past-directed unit-speed timelike geodesic from $x$ orthogonal to $\Pi_x$. We first locate a point $s_*$ up to which the total bending is at least $A$.
\begin{itemize}
\item If $w\ge 2A$, then at every $x\in c$ the initial jump at $s=0$ already satisfies $\varphi_0^{2\mathrm{D}}=w/2\ge A$, and we take $s_*=0$, where $a_0=0$.
\item If $0<w<2A$, then $w\ell_{m_p}(c)\ge L_*$ implies $\beta_0 w\ell_{m_p}(c)\ge 2A$. Call $x\in c$ \emph{good} if $\min(n_l^{\gamma_0/4}(x),n_r^{\gamma_0/4}(x))>\beta_0\ell_{m_p}(c)$. By~\eqref{eq:diallo-meas}, the set of points that are not good has $m_p$-length at most $\frac{\eps}{2}\ell_{m_p}(c)$. Let $x$ be good. Suppose that the total 2D bending across $[0,\gamma_0]$ is less than $A$ on one side. Since $\varphi_i^{2\mathrm{D}}\ge\frac34\varphi_i$ as long as~\eqref{eq:lyapunov} holds, induction over the crossings gives $\Phi_{\ext}<\frac43A+w<4A$, so that~\eqref{eq:lyapunov} holds on $[0,\gamma_0]$. Since $|\Psi(s)|<1/16$ by~\eqref{eq:lyapunov}, in Fermi coordinates $(u,s_{\Fermi})$ from $D_0$ the arc $\tilde c_\perp([0,\gamma_0])$ stays in $|u|<s_{\Fermi}/10$ and crosses all $n_{l/r}^{\gamma_0/4}(x)-1$ leaves met by $g_x^{l/r}(\gamma_0/4)$ beyond $D_0$. Including the initial $w/2$ jump along $D_0$, the total 2D bending across $[0,\gamma_0]$ on this side is at least
\[
\frac{w}{2}+\frac{3}{4}\bigl(n_{l/r}^{\gamma_0/4}(x)-1\bigr)w=\frac{3}{4}\,n_{l/r}^{\gamma_0/4}(x)\,w-\frac{w}{4}>\frac{3}{2}A-\frac{1}{2}A=A.
\]
This is a contradiction. Hence on both sides there is a first crossing $s_*\in[0,\gamma_0]$ where $\Phi^{2\mathrm{D}}(s_*):=\frac{w}{2}+\sum_{i=1}^k\varphi_i^{2\mathrm{D}}\ge A$. The external 3D bending up to this point is $\Phi_{\ext}(s_*)\le\frac{4}{3}A+w<4A$, so~\eqref{eq:lyapunov} holds on $[0,s_*]$.
\end{itemize}

Fix any such $x\in c$ (every $x\in c$ if $w\ge 2A$, and every good $x\in c$ if $0<w<2A$). By the time-reversed version of~\cite[Lem.~1.6(1)]{BS09} the maximal past geodesic $\tau_x$ in $M$ has length $\pi/2$. It is therefore the past part of an inextendible timelike curve, and it meets the Cauchy surface $\partial_-\CC(M)$ in exactly one point $y=\tau_x(t_y)$, with $0\le t_y<\pi/2$. Suppose for contradiction that $t_y\le\pi/2-\eps'$. Let $Q$ be a supporting plane to $\partial_-\CC(M)$ at $y$, and let $Q_\perp:=Q\cap P_\perp(x)$ have future unit normal $N_{Q_\perp}\in T_y P_\perp(x)$ tilted by $\beta\ge 0$ from $-\tau'_x(t_y)$, that is, $\cosh\beta=\langle N_{Q_\perp},\tau'_x(t_y)\rangle_{2,2}$. Choose the side ($\pm s$) on which $H'(0^-)=-\tanh\beta\in(-1,0]$, where
\[
H(s):=-\frac{\langle N_{Q_\perp},\tilde c_\perp(s)\rangle_{2,2}}{\cosh\beta},
\qquad
G(s):=-\frac{\langle N_{Q_\perp},n_\perp(s)\rangle_{2,2}}{\cosh\beta}.
\]
Before the jump at $s=0$ we have $H(0)=\sin t_y\in[0,1)$, $G(0^-)=\cos t_y\ge c_\eps$, and $H'(0^-)=-\tanh\beta\in(-1,0]$. On flat pieces $H''=H$ and $G'=0$. Let $G_-:=G-H'$ and $G_+:=G+H'$. Across each 2D bending angle $\varphi_i^{2\mathrm{D}}>0$ (starting with $\varphi_0^{2\mathrm{D}}=w/2$ at $s=0$) they satisfy $G_-(s_i^+)=e^{+\varphi_i^{2\mathrm{D}}}G_-(s_i^-)$ and $G_+(s_i^+)=e^{-\varphi_i^{2\mathrm{D}}}G_+(s_i^-)$, and initially $G_-(0^-)\ge c_\eps$ and $G_+(0^-)\in(-1,1]$.

Suppose first that $t_y=0$, so that $y=x$. Then $H(0)=0$ and $G(0^-)=1$, and the jump at $s=0$ gives $H'(0^+)<0$, since $w>0$. Hence $H(s)<0$ for small $s>0$. On the other hand, $\tilde c_\perp(s)\in\partial_+\CC(M)\subset J^+(\partial_-\CC(M))$, and close to $y$ the set $J^+(\partial_-\CC(M))$ lies in the future of its supporting plane $Q$, where $H\ge0$. This is a contradiction, and we may assume $t_y>0$.

We first show that $H$ has a zero before $\alpha_0$. While $H\ge 0$ on $[0,\alpha_0]$, we have $G_-'=-H$ and $G_+'=H$ on flat pieces, and $H$ cannot reach $2$. Indeed, while $H\le 2$, we have $G_+(s)\le 1+2\alpha_0<3/2$ and $G_-(s)\ge(c_\eps-2\alpha_0)e^{\Phi^{2\mathrm{D}}(s)}\ge\frac{1}{2}c_\eps e^{\Phi^{2\mathrm{D}}(s)}$ (since $\alpha_0\le c_\eps/4$), so $H'(s)=\frac{1}{2}(G_+-G_-)\le 1-\frac{1}{4}c_\eps e^{\Phi^{2\mathrm{D}}(s)}$. On $[s_*,\alpha_0]$ (where $\Phi^{2\mathrm{D}}(s)\ge A$ and $s_*\le\gamma_0\le\alpha_0/8$),
\[
H'(s)\le 1-\frac{1}{4}c_\eps e^A=1-\frac{16}{\alpha_0}\le-\frac{15}{\alpha_0}.
\]
Thus $H$ has a first zero $s'_1\in(0,\alpha_0)$. There $H'(s'_1{}^-)<0$: if $H(s'_1)=H'(s'_1{}^-)=0$, then $H''=H$ would imply $H\equiv 0$ on the flat piece ending at $s'_1$, contradicting $H>0$ on $[0,s'_1)$. If $s'_1$ is a corner with the bending angle $\varphi$, then $G_->0$ and $G_+<G_-$ before it, and $H'(s'_1{}^+)=\frac12(e^{-\varphi}G_+-e^{\varphi}G_-)<0$ as well. Hence $H(s_2)<0$ at $s_2:=s'_1+\eta$ for small $\eta>0$.

Next we bound $H'$ from above and $G$ from below on $[0,\min(s_*,s'_1)]$. Set $\Phi_k:=\sum_{i=1}^k\varphi_i^{2\mathrm{D}}\le\Phi_{\ext}(s_*)<4A$ ($\Phi_0:=0$). We prove by induction on $k\ge 0$ that $H'(s)\le 2\gamma_0<c_\eps/8$ on $[0,\min(s_*,s'_1)]$ and that $G(n_0(\varphi))\ge c_\eps-2\gamma_0\sinh(\Phi_k+\varphi)>\frac{15}{16}c_\eps$ at every crossing $s_{k+1}$ and every intermediate corner supporting normal $n_0(\varphi)$ ($\varphi\in[0,\varphi_{k+1}^{2\mathrm{D}}]$). At $s=0$ ($\varphi\in[0,w/2]$), the inequalities $H'(0^-)\le 0$ and $G(0^-)\ge c_\eps$ give $H'(0^+)\le 0$ and $G(n_0(\varphi))=\cosh\varphi\,G(0^-)-\sinh\varphi\,H'(0^-)\ge c_\eps$. On flat pieces inside $[0,\min(s_*,s'_1)]$, $G'=0$ and $H''=H\in[0,2]$. These pieces increase $H'$ by at most $2s_*\le 2\gamma_0\le\frac{c_\eps}{8}e^{-8A}<\frac{c_\eps}{8}$, and $H(s)\le H(0)+2\gamma_0 s_*<1+2\gamma_0^2<\frac{9}{8}$ on $[0,\min(s_*,s'_1)]$. At the crossing $s_{k+1}$ ($\varphi\in[0,\varphi_{k+1}^{2\mathrm{D}}]$) we use $H'(s_{k+1}^-)\le 2\gamma_0<\frac{1}{8}G(s_{k+1}^-)$, $\cosh\varphi\ge 1$, $\cosh\Phi_k\ge 1$, and $2\gamma_0\sinh(4A)<\frac{c_\eps}{16}e^{-4A}<\frac{c_\eps}{16}$ to obtain
\begin{equation}\label{eq:G-telescoping}
\begin{split}
H'(s_{k+1}^+)-H'(s_{k+1}^-)
&=(\cosh\varphi_{k+1}^{2\mathrm{D}}-1)H'(s_{k+1}^-)-\sinh\varphi_{k+1}^{2\mathrm{D}}\,G(s_{k+1}^-)<0,\\
G\bigl(n_0(\varphi)\bigr)
&=\cosh\varphi\,G(s_{k+1}^-)-\sinh\varphi\,H'(s_{k+1}^-)\\
&\ge\cosh\varphi\bigl(c_\eps-2\gamma_0\sinh\Phi_k\bigr)-2\gamma_0\sinh\varphi
\ge c_\eps-2\gamma_0\sinh(\Phi_k+\varphi)>\frac{15}{16}\,c_\eps.
\end{split}
\end{equation}

Let $\Omega_2\subset P_\perp(x)$ be the closed 2D region bounded by $\tau_x([0,t_y])$, $\tilde c_\perp([0,s'_1])$, and $\sigma:=[y,\tilde c_\perp(s'_1)]\subset Q_\perp$. For any $z\in\Omega_2$, set $p:=\pi_{\Delta_{\mathrm{full}}}(z)\in\Delta_{\mathrm{full}}$ and $t:=d_{\AdS^3}(z,\Delta_{\mathrm{full}})$. We show that $p$ is close to $x$. The 2D past normal ray $R_*$ to $\tilde c_\perp$ at $s_*$ (after the jump at $s_*$) splits $\Omega_2$ into two zones (if $s'_1\le s_*$, Zone~2 is empty):
\begin{itemize}
\item \emph{Zone 1 ($z$ on the left of $R_*$).} Past normal rays that start beyond $s'_1$ do not enter $\Omega_2$. Indeed, beyond $s'_1$ we have $H<0$ and $H'<0$, and $G$ stays positive, since it is constant on flat pieces and increases at the corners. Hence $-\langle N_{Q_\perp},\cos t\,q-\sin t\,n\rangle_{2,2}/\cosh\beta=\cos t\,H(q)-\sin t\,G(n)<0$ on such a ray, whereas this function is nonnegative on $\Omega_2$. Let $q_0\in\tilde c_\perp([0,\min(s_*,s'_1)])$ be the 2D closest point to $z$, at 2D distance $t_0$ along a 2D supporting normal $n_0$. Push $z$ along its 2D past normal ray from $q_0$ down to $z'=\cos t'_0\,q_0-\sin t'_0\,n_0\in Q_\perp$ ($0\le t_0\le t'_0$). Then $0=-\langle N_{Q_\perp},z'\rangle_{2,2}/\cosh\beta=\cos t'_0\,H(q_0)-\sin t'_0\,G(n_0)$, and by $H(q_0)<\frac{9}{8}$ and~\eqref{eq:G-telescoping}
\begin{equation}\label{eq:zone1}
\tan t_0\le\tan t'_0=\frac{H(q_0)}{G(n_0)}<\frac{6}{5c_\eps}<\frac{3}{2c_\eps}.
\end{equation}
Let $N_0$ be the 3D supporting normal to $\Delta_{\mathrm{full}}$ at $q_0$ projecting to $n_0$, with $\mu_0:=\langle N_0,E_2\rangle_{2,2}$. By~\eqref{eq:lyapunov}, $|\mu_0|\le\frac{c_\eps}{16}\min(1,\tanh(r_0/4))$. Since $\langle z,E_2\rangle_{2,2}=0$ and $\Delta_{\mathrm{full}}\subset J^-(N_0^\perp)$, we have $\sin t\le\langle z,N_0\rangle_{2,2}=\sqrt{1+\mu_0^2}\sin t_0$. Together with~\eqref{eq:zone1} this gives
\[
\frac{\cos^2 t}{\cos^2 t_0}\ge 1-\mu_0^2\tan^2 t_0\ge 1-\frac{9}{1024}\tanh^2\!\left(\frac{r_0}{4}\right)>\frac{1}{\cosh^2(r_0/4)}.
\]
Thus $t<\pi/2$ and $\cos t_0/\cos t<\cosh(r_0/4)$. By Lemma~\ref{lem:proj-loc}, $d_\Delta(q_0,p)<r_0/4$, so $d_\Delta(x,p)\le s_*+r_0/4\le\gamma_0+r_0/4<r_0/2$.
\item \emph{Zone 2 ($z$ on the right of $R_*$, when $s_*<s'_1$).} Let $\Pi_*=N_*^\perp$ be the 3D supporting plane to $\Delta_{\mathrm{full}}$ at $p_*:=\tilde c_\perp(s_*)$ immediately after the jump at $s_*$, with $a_*:=\langle N_*,E_2\rangle_{2,2}$ ($|a_*|<1/16$ by~\eqref{eq:lyapunov}). Then $\Delta_{\mathrm{full}}\subset J^-(\Pi_*)$ and $t\le d_{\AdS^3}(z,\Pi_*)$. Follow the past normal ray to $\Pi_*\cap P_\perp(x)$ down to $[z_*,Q_\perp\cap\Pi_*]\subset Q_\perp$, where $z_*:=Q_\perp\cap R_*=\cos t_*\,p_*-\sin t_*\,n_\perp(s_*^+)$. Along $Q_\perp$, the function $u\mapsto\sin d_{\AdS^3}(z(u),\Pi_*)$ solves $f''=f$ with $f(U)=0$, so it decreases strictly from $z_*$ to $Q_\perp\cap\Pi_*$. This gives
\begin{equation}\label{eq:zone2}
\sin t\le\sin d_{\AdS^3}(z,\Pi_*)\le\sin d_{\AdS^3}(z_*,\Pi_*)=\langle z_*,N_*\rangle_{2,2}=\sqrt{1+a_*^2}\,\sin t_*.
\end{equation}
Since $G_+(0^-)\ge -1$ and $G_+'=H\ge 0$ on flat pieces, we have $G_+(s_*^+)\ge -1$. On the other hand, $G_-(s_*^+)\ge\frac{1}{2}c_\eps e^A=\frac{32}{\alpha_0}\ge 128$, so $G(s_*^+)=\frac{1}{2}(G_-(s_*^+)+G_+(s_*^+))\ge\frac{1}{4}G_-(s_*^+)$. From $0=-\langle N_{Q_\perp},z_*\rangle_{2,2}/\cosh\beta=\cos t_*\,H(s_*)-\sin t_*\,G(s_*^+)$ we obtain
\[
\tan t_*=\frac{H(s_*)}{G(s_*^+)}\le\frac{2}{\frac{1}{4}G_-(s_*^+)}\le\frac{16}{c_\eps e^A}=\frac{\alpha_0}{4}\le\frac{1}{16}.
\]
With $\sqrt{1+a_*^2}<\sqrt{1+1/256}<1.002$,~\eqref{eq:zone2} gives $\sin t<1.002\,\frac{\alpha_0}{4}<\frac{1}{15}$ (so $t<\pi/2$) and $\arccosh(1/\cos t)<\frac{\alpha_0}{3}$. Pick $q_0\in\tilde c_\perp([s_*,s'_1])\cap I^+(z)$. By Lemma~\ref{lem:proj-loc}, $d_\Delta(q_0,p)<\frac{\alpha_0}{3}$, so $d_\Delta(x,p)\le s'_1+\frac{\alpha_0}{3}<\frac{4}{3}\alpha_0\le\frac{r_0}{3}<\frac{r_0}{2}$.
\end{itemize}

In both zones, $d_\Delta(x,\pi_{\Delta_{\mathrm{full}}}(z))<r_0/2<r_0$. The closed region $\Omega_2$ lies strictly inside $\widetilde W\cong W\subset M\setminus\Sing$, and since $\widetilde W$ is open in $J^-(\Delta_{\mathrm{full}})$ and $\Omega_2$ is compact, the same holds for small $\eta>0$ for the region $\Omega_2(s_2)$ bounded by $\tau_x([0,t_y])$, $\tilde c_\perp([0,s_2])$, and $[y,\tilde c_\perp(s_2)]$. Inside the single affine Klein chart $\{x_0>0\}\supset\widetilde W$ from Step~1, $H(X)=x_0(X)L(z_1,z_3)$ has the same sign as the affine linear function $L(z_1,z_3)$ on $P_\perp(x)\cap\widetilde W$. In these coordinates $\Omega_2(s_2)$ is a convex set, since $\tilde c_\perp$ is past-convex and the other two sides are segments, and the set $J^+(\partial_-\CC(M))$ is locally convex. Let $\Omega_3$ be the connected component of $J^+(\partial_-\CC(M))\cap\Omega_2(s_2)$ that contains the connected set $\tau_x([0,t_y])\cup\tilde c_\perp([0,s_2])$. It is compact, connected and locally convex, and hence convex by the theorem of Tietze and Nakajima. It is supported by $\{L\ge 0\}$ near $y$ and hence, being convex, everywhere, so $L\ge 0$ on $\Omega_3$. However, $\tilde c_\perp(s_2)\in\Omega_3$ has $H(s_2)<0$, a contradiction. Hence $t_y=\len(\tau_x\cap\CC(M))\ge\pi/2-\eps'$.

\emph{Step 4 (Conclusion).}
By~\cite[Lem.~4.3(3)]{BS09}, the past normal exponential map from $\partial_+\CC(M)$ sends $P\times(0,\pi/2)$ onto $\Sing\cap I^-(\partial_+\CC(M))$. Consider the totally geodesic timelike annulus $A(c):=\exp^-(c\times[0,\pi/2))$, taken orthogonal to the parallel middle supporting plane along $c$, with metric $-dt^2+\cos^2 t\,ds^2$. Since $c\cap P=\emptyset$, it is disjoint from $\Sing$. Let $B\subset c$ be the set of points that are not good ($B=\emptyset$ if $w\ge 2A$), and let $B_-:=c\setminus B$. By Step~3, $B$ has length at most $\frac{\eps}{2}\ell_{m_p}(c)$. Parameterize $c$ by arclength $s$, and let $t(s)$ be the length of $\tau_x\cap\CC(M)$ at the point $x=c(s)$. On $B_-$ we have $t(s)\ge\pi/2-\eps'$, so $\cos t(s)\le\frac{\eps}{2}$. Each of the timelike geodesics $\tau_x$, $x\in c$, meets the Cauchy surface $\partial_-\CC(M)$ exactly once, as shown in Step~3. Put $\eta(s):=\int_0^{t(s)}\frac{d\tau}{\cos\tau}$. The metric of $A(c)$ is $\cos^2t\,(-d\eta^2+ds^2)$, and no timelike curve meets the Cauchy surface $\partial_-\CC(M)$ twice. Hence $|\eta(s)-\eta(s')|\le|s-s'|$ on the universal cover of $A(c)$. Therefore $t$ is a Lipschitz function, and $|t'|\le\cos t$ almost everywhere. Hence $A(c)\cap\partial_-\CC(M)$ is a graph over $c$ and a closed curve isotopic to $c$ in $S\setminus P$. Its speed is $\sqrt{\cos^2t-t'^2}\le\cos t$, and therefore
\[
\ell_{m_f}(c)\le\int_{B_-}\cos t(s)\,ds+\int_B 1\,ds\le\frac{\eps}{2}\ell_{m_p}(c)+\frac{\eps}{2}\ell_{m_p}(c)=\eps\,\ell_{m_p}(c).
\]
Multiplying by $w$ gives~\eqref{eq:diallo-bound}.

Finally, suppose that both $m_f$ and $m_p$ lie in $K$. By Step~P3 of Proposition~\ref{prop:proper}, there is a constant $C_K>1$ with $\ell_{m_p}(\lambda)/\ell_{m_f}(\lambda)\le C_K$ for all $\lambda\in\ML_{S,n}$. Applying~\eqref{eq:diallo-bound} with $\eps:=1/(2C_K)$, we find $\ell_{m_p}(\lambda_p)<L_*$. Hence $\lambda_p$ lies in a compact subset of $\ML_{S,n}$, and $(h_L,h_R)=(E^r(\lambda_p)(m_p),E^l(\lambda_p)(m_p))$ lies in a compact subset of $\Teich_{S,n,\theta}\times\Teich_{S,n,\theta}$.
\end{proof}

\subsection{Smoothness and degree}\label{sec:paired-deg}
We now compute the degree at the pair of constant curvatures $K=-2$. In this subsection and in Section~\ref{sec:paired-thm2}, scalar multiples such as $\frac{1}{2}h_0$ and $\frac{1}{2-2t}h_0$ denote Riemannian metric tensor scalings. Distances therefore scale by $1/\sqrt{2}$ and $1/\sqrt{2-2t}$, and the curvatures are $K=-2$ and $K(t)=-(2-2t)$.

\begin{lemma}\label{lem:deg-one}
Assume $3g-3+n\ge 1$. Fix $h_0\in\Teich_{S,n,\theta}$ with conformal class $c_0=[h_0]$, let $\Phi_{c_0}\colon\Teich_{S,n,\theta}\to\QD^{c_0}(S)\cong\C^{3g-3+n}\cong\R^{6g-6+2n}$ be the homeomorphism of~\cite[Prop.~5.9]{CS20} given by the Hopf differential, and define
\[
G_0(x):=\Phi_{c_0}\Bigl(\Psi_{\frac{1}{2}h_0}^+\bigl(\Psi_{\frac{1}{2}h_0}^+(\Phi_{c_0}^{-1}(x))\bigr)\Bigr)-x
\qquad\bigl(x\in\QD^{c_0}(S)\bigr).
\]
Then:
\begin{enumerate}[label=(\arabic*)]
\item $x=0=\Phi_{c_0}(h_0)$ is the unique zero of $G_0$ on $\QD^{c_0}(S)$.
\item $G_0$ is $C^1$ in a neighborhood of $0$ with differential $d(G_0)_0=-2\,\id$. Moreover, $\Psi_{\frac{1}{2}h_0}^+$ is $C^1$ near $h_0$. If $T_{h_0}\Teich_{S,n,\theta}$ is identified with the space $\mathcal{H}(h_0)$ of transverse-traceless tensors, and $\mathcal{H}(h_0)$ with $\QD^{c_0}(S)$ by $\dot g\mapsto\dot g^{(2,0)}$, then its differential at $h_0$ is multiplication by $+i$ on $\QD^{c_0}(S)$.
\item For every open ball $B_R(0)\subset\QD^{c_0}(S)$ ($R>0$), the Brouwer degree is
\[
\deg\bigl(G_0,\,B_R(0),\,0\bigr)=\sgn\det(-2\,\id)=(-1)^{6g-6+2n}=+1.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Theorem~\ref{thm:main1}(2), $G_0(\Phi_{c_0}(h_L))=0$ holds if and only if $\Psi_{\frac{1}{2}h_0}^+(h_R)=h_L$ where $h_R=\Psi_{\frac{1}{2}h_0}^+(h_L)$. Equivalently, $M(h_L,h_R)$ contains both a future-convex Cauchy surface $\Sigma_+$ isometric to $\frac{1}{2}h_0$ ($K\equiv -2$) and a past-convex Cauchy surface $\Sigma_-$ isometric to $\frac{1}{2}h_0$ ($K^*\equiv -2$). By~\cite[Lem.~5.6 and Thm.~5.8]{CS20} ($\alpha=\pi/2$, $K=-2$), there exists a unique $h'_1\in\Teich_{S,n,\theta}$ with $L^1_{e^{i\pi/2}}(h_0,h'_1)=h_L$ whose spacetime $N=\varphi_{-2}(h_0,h'_1)$ has left metric $h_L$ and contains a smooth future-convex $K=-2$ surface $S_{-2}$ orthogonal to all $L_j$ with $I=\frac{1}{2}h_0$. By Theorem~\ref{thm:bv-rigidity}, $M(h_L,h_R)=N$ and $\Sigma_+=S_{-2}$ is smooth. By symmetry, $\Sigma_-$ is smooth and orthogonal to all $L_j$. By uniqueness of smooth constant-$K$ foliations~\cite[Thm.~1.1 and Lem.~3.13]{CS20} and polar duality~\cite[Prop.~2.7]{CS20}, $\Sigma_-=(\Sigma_+)^*$, so $\Sigma_+$ has $I=\frac{1}{2}h_0$ and $\III=\frac{1}{2}h_0$. By~\cite[Thm.~1.2 and Lem.~5.6]{CS20} ($\alpha=\pi/2$, $\cos^2(\pi/4)=\sin^2(\pi/4)=1/2$), $M=\varphi_{-2}(h_0,h_0)$ has $h_L=L^1_{e^{i\pi/2}}(h_0,h_0)=h_0$ and $h_R=L^1_{e^{-i\pi/2}}(h_0,h_0)=h_0$. Hence $x=0$ is the unique zero of $G_0$.

(2)--(3) We first differentiate the Hopf differential. The cone angles $\theta$ are fixed on $\Teich_{S,n,\theta}$, so near $(h_0,h_0)$ the harmonic-map tension field $\tau(c,g,u)=\tr_c\nabla du$ acts smoothly in $(c,g,u)$ between fixed weighted $b$-spaces (as in~\cite[Thm.~3.15]{CS20}). Its linearization in $u$ at $(h_0,h_0,\id)$ is the invertible Jacobi operator $\Delta_{h_0}+\operatorname{Ric}_{h_0}=\Delta_{h_0}-1$, where $\Delta_{h_0}=\tr_{h_0}\nabla^2$ is the connection Laplacian and $K_{h_0}\equiv -1$. By the Banach-space implicit function theorem at $u=\id$, $(c,g)\mapsto u_{c,g}$ and hence $(c,g)\mapsto\Phi(u_{c,g})$ are smooth (in particular jointly $C^1$) in a neighborhood of $(h_0,h_0)$. We use $u^*g=2\operatorname{Re}(\Phi\,dz^2)+\sigma e\,dz\,d\bar z$~\cite[\S5.3(e)]{CS20} and $\dot g=2\operatorname{Re}(\dot g^{(2,0)})+2\dot g_{z\bar z}\,dz\,d\bar z$, with $\dot u=0$ for transverse-traceless $\dot g\in\mathcal{H}(h_0)$. The partial derivative in $g$ at $(h_0,h_0)$ is $d(\Phi_{c_0})_{h_0}(\dot g)=\dot g^{(2,0)}$, which identifies $T_{h_0}\Teich_{S,n,\theta}=\mathcal{H}(h_0)$ with $\QD^{c_0}(S)$. Differentiating $\Phi(u_{c,c})\equiv 0$ then gives $d\Phi_{(h_0,h_0)}(\dot c,\dot g)=(\dot g-\dot c)^{(2,0)}$.

By~\cite[Lem.~3.17(2)--(3) and Prop.~3.18]{CS20} (compare~\cite[Thm.~6.4]{Tou16}), the center $c=W(h_0,h')$ of $(h_0,h')$ is the unique solution of $\operatorname{Re}(\Phi(u_{c,h_0})+\Phi(u_{c,h'}))=0$. The $c$-derivative of the left-hand side at $(h_0,h_0,h_0)$ is a positive multiple of the Weil--Petersson metric. By the implicit function theorem (compare~\cite[Lem.~3.19]{CS20}), $h'\mapsto c=W(h_0,h')$ is $C^1$ near $h_0$. Differentiating $\Phi(u_{c,h_0})+\Phi(u_{c,h'})=0$ at $h'=h_0$ gives $(-2\dot c+\dot h')^{(2,0)}=0$, so $\dot c=\frac{1}{2}\dot h'$.

By~\cite[Lem.~5.6 and Cor.~5.12]{CS20}, for every $\alpha\in\R$ and $h'\in\Teich_{S,n,\theta}$ near $h_0$, $h_\alpha(h'):=L^1_{e^{i\alpha}}(h_0,h')=R_{c,\alpha}(h_0)$ is the unique metric solving $\Phi(u_{c,h_\alpha})=e^{i\alpha}\Phi(u_{c,h_0})$. Since $\Phi(u_{c,g})$ is jointly $C^1$ and $d(\Phi_{c_0})_{h_0}$ is invertible, the implicit function theorem shows that $h'\mapsto h_\alpha(h')$ is $C^1$ near $h_0$, and its differential at $h_0$ satisfies
\[
(\dot h_\alpha-\dot c)^{(2,0)}=e^{i\alpha}(-\dot c)^{(2,0)}
\implies
\dot h_\alpha^{(2,0)}=(1-e^{i\alpha})\dot c^{(2,0)}=\frac{1-e^{i\alpha}}{2}\,(\dot h')^{(2,0)}.
\]
For $\alpha=+\pi/2$ ($\mu_l$) and $\alpha=-\pi/2$ ($\mu_r$) we obtain the invertible differentials $(1-i)/2$ and $(1+i)/2$ on $\QD^{c_0}(S)$. By the inverse function theorem, $\Psi_{\frac{1}{2}h_0}^+=\mu_r\circ\mu_l^{-1}$ is $C^1$ near $h_0$ with
\[
d\bigl(\Psi_{\frac{1}{2}h_0}^+\bigr)_{h_0}=\text{multiplication by }\frac{1+i}{1-i}=+i
\qquad\text{on }\QD^{c_0}(S).
\]
Therefore $G_0$ is $C^1$ near $0$ with $d(G_0)_0=i^2-1=-2\,\id$ on $\QD^{c_0}(S)\cong\R^{6g-6+2n}$. Since $6g-6+2n$ is even, $\det(-2\,\id)=4^{3g-3+n}>0$, and hence $\deg(G_0,B_R(0),0)=+1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main2}}\label{sec:paired-thm2}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
Let $(d_+,d_-)\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)^2$. If $(g,n)=(0,3)$, then $\Teich_{S^2,3,\theta}=\{h_0\}$ is a single point, and $M(h_0,h_0)$ is the unique spacetime in $\GH_{S^2,3,\theta}$. By Theorem~\ref{thm:main1}(1) applied to $(h_0,d_+)$ (future-convex) and Theorem~\ref{thm:main1}(2) applied to $\Psi_{d_-}^-$ and $(h_0,d_-)$ (past-convex), both $d_+$ and $d_-$ are realized in $M(h_0,h_0)$.

Assume from now on that $3g-3+n\ge 1$.

\emph{Step 1 (Polyhedral pairs).}
Let $(d_+,d_-)\in\mathcal{D}(S,P,>\theta;V_+)\times\mathcal{D}(S,P,>\theta;V_-)$. Fix $h_0\in\Teich_{S,n,\theta}$ ($c_0=[h_0]$). We construct a path $(d_+(t),d_-(t))$ ($t\in[0,1]$) in $\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)^2$ from $(\frac{1}{2}h_0,\frac{1}{2}h_0)$ to $(d_+,d_-)$ that is continuous for uniform convergence of distances on $S\times S$. For $t\in[0,\frac{1}{2}]$, set $d_\pm(t):=\frac{1}{2-2t}h_0$, which scales $\frac{1}{2}h_0$ continuously to $h_0$. In the contractible space $\Teich(S,P\cup V_\pm)\times\overline{\Delta_{\theta,|V_\pm|}^{\adm}}$ the metric $h_0$ is represented by $(c_0,(\theta,2\pi))$. For $t\in[\frac{1}{2},1]$, we connect it linearly to $d_\pm$ in this space. By Proposition~\ref{prop:troyanov}(2) the corresponding distances depend uniformly continuously on $t$.

Define the homotopy $\widetilde H\colon[0,1]\times\QD^{c_0}(S)\to\QD^{c_0}(S)$ by
\[
\widetilde H(t,x):=\Phi_{c_0}\Bigl(\Psi_{d_-(t)}^+\bigl(\Psi_{d_+(t)}^+(\Phi_{c_0}^{-1}(x))\bigr)\Bigr)-x.
\]
If $(t_k,h_{L,k})\to(t,h_L)$, then $d_+(t_k)\to d_+(t)$ uniformly. By Steps~P2--P5 of Proposition~\ref{prop:proper}, Proposition~\ref{prop:metric-conv}, and Theorem~\ref{thm:bv-rigidity}, $\Psi_{d_+(t_k)}^+(h_{L,k})\to\Psi_{d_+(t)}^+(h_L)$ (and likewise for $d_-$). Hence $\widetilde H$ is jointly continuous on $[0,1]\times\QD^{c_0}(S)$.

Next we verify that $\widetilde H^{-1}(0)$ is compact. Suppose $\widetilde H(t_k,x_k)=0$, and set $h_{L,k}:=\Phi_{c_0}^{-1}(x_k)$ and $h_{R,k}:=\Psi_{d_+(t_k)}^+(h_{L,k})$. Then $M_k:=M(h_{L,k},h_{R,k})$ contains a future-convex Cauchy surface isometric to $d_+(t_k)$. It also contains a past-convex Cauchy surface isometric to $d_-(t_k)$, since $\Psi_{d_-(t_k)}^+(h_{R,k})=h_{L,k}$ is equivalent to $\Psi_{d_-(t_k)}^-(h_{L,k})=h_{R,k}$. After passing to a subsequence with $t_k\to t_*\in[0,1]$, we have $d_\pm(t_k)\to d_\pm(t_*)$ uniformly. We apply Steps~P2--P3 of Proposition~\ref{prop:proper} to $d_+(t_k)$ on $\partial_-\CC(M_k)$ and to $d_-(t_k)$ on $\partial_+\CC(M_k)$. For the second surface we use the time-reversing, orientation-preserving isometry $\iota(X)=X^{-1}$ sending $M(h_{L,k},h_{R,k})\mapsto M(h_{R,k},h_{L,k})$. It follows that both $\{m_{f,k}\}$ and $\{m_{p,k}\}$ lie in a compact subset $K\subset\Teich_{S,n,\theta}$. By Theorem~\ref{thm:diallo-part}, $(h_{L,k},h_{R,k})$ lies in a compact subset of $\Teich_{S,n,\theta}\times\Teich_{S,n,\theta}$, so $\{x_k\}$ is precompact in $\QD^{c_0}(S)$.

Choose $R>0$ so large that $\widetilde H^{-1}(0)\subset[0,1]\times B_R(0)$. By homotopy invariance of Brouwer degree and Lemma~\ref{lem:deg-one},
\[
\deg\bigl(\widetilde H(1,\cdot),\,B_R(0),\,0\bigr)
=\deg\bigl(\widetilde H(0,\cdot),\,B_R(0),\,0\bigr)
=\deg\bigl(G_0,\,B_R(0),\,0\bigr)=+1\ne 0.
\]
Hence there exists $x_*\in B_R(0)$ with $\widetilde H(1,x_*)=0$. Set $h_L=\Phi_{c_0}^{-1}(x_*)$ and $h_R=\Psi_{d_+}^+(h_L)$. Then $M(h_L,h_R)$ contains a future-convex Cauchy surface isometric to $d_+$ and a past-convex Cauchy surface isometric to $d_-$.

\emph{Step 2 (General pairs).}
Let $(d_+,d_-)\in\mathcal{M}_{\CAT(-1)}(S,P,\ge\theta)^2$ be arbitrary. By Proposition~\ref{prop:poly-approx}, there are polyhedral metrics $d_{+,k}\to d_+$ and $d_{-,k}\to d_-$, converging uniformly on $S\times S$. By Step~1, for each $k$ there exists $M_k=M(h_{L,k},h_{R,k})\in\GH_{S,n,\theta}$ containing a future-convex Cauchy surface $\Sigma_{+,k}$ isometric to $d_{+,k}$ and a past-convex Cauchy surface $\Sigma_{-,k}$ isometric to $d_{-,k}$. Steps~P2--P3 of Proposition~\ref{prop:proper}, applied to both $d_{+,k}$ and $d_{-,k}$ (using $\iota(X)=X^{-1}$ for $\Sigma_{-,k}$), show that $m_{f,k}$ and $m_{p,k}$ stay in a compact set $K\subset\Teich_{S,n,\theta}$. By Theorem~\ref{thm:diallo-part}, a subsequence of $M_k$ converges to some $M=M(h_L,h_R)\in\GH_{S,n,\theta}$.

We now apply Step~P5 of Proposition~\ref{prop:proper} and Proposition~\ref{prop:metric-conv} to $\Sigma_{+,k}\subset M_k$ and to the future-convex surfaces $\iota(\Sigma_{-,k})\subset\iota(M_k)=M(h_{R,k},h_{L,k})$, and then apply $\iota^{-1}=\iota$ to the limit of the latter. We obtain a future-convex Cauchy surface $\Sigma_+\subset M$ marked isometric to $(S,d_+)$ and a past-convex Cauchy surface $\Sigma_-\subset M$ marked isometric to $(S,d_-)$.
\end{proof}
\space

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AB03}
S.~B. Alexander and R.~L. Bishop, \emph{{FK}-convex functions on metric
  spaces}, Manuscripta Math. \textbf{110} (2003), 115--133.

\bibitem{Ale06}
A.~D. Alexandrov, \emph{{A.~D. Alexandrov Selected Works, Part~II}: Intrinsic
  geometry of convex surfaces}, Chapman \& Hall/CRC, Boca Raton, FL, 2006.

\bibitem{AZ67}
A.~D. Alexandrov and V.~A. Zalgaller, \emph{Intrinsic geometry of surfaces},
  Translations of Mathematical Monographs, vol.~15, American Mathematical
  Society, Providence, RI, 1967.

\bibitem{AFP00}
L.~Ambrosio, N.~Fusco, and D.~Pallara, \emph{Functions of bounded variation and
  free discontinuity problems}, Oxford Mathematical Monographs, Clarendon
  Press, Oxford, 2000.

\bibitem{BBD12}
T.~Barbot, F.~Bonsante, J.~Danciger, W.~M. Goldman, F.~Gu\'eritaud, F.~Kassel,
  K.~Krasnov, J.-M. Schlenker, and A.~Zeghib, \emph{Some open questions on
  anti-de {S}itter geometry}, 2012, arXiv:1205.6103v1.

\bibitem{BS09}
F.~Bonsante and J.-M. Schlenker, \emph{{A}d{S} manifolds with particles and
  earthquakes on singular surfaces}, Geom. Funct. Anal. \textbf{19} (2009),
  no.~1, 41--82, \nolinkurl{doi:10.1007/s00039-009-0716-9};
  arXiv:math/0609116v2.

\bibitem{BH99}
M.~R. Bridson and A.~Haefliger, \emph{Metric spaces of non-positive curvature},
  Grundlehren der mathematischen Wissenschaften, vol. 319, Springer, Berlin,
  1999.

\bibitem{CS20}
Q.~Chen and J.-M. Schlenker, \emph{Constant {G}auss curvature foliations of
  {A}d{S} spacetimes with particles}, Trans. Amer. Math. Soc. \textbf{373}
  (2020), no.~6, 4013--4049, \nolinkurl{doi:10.1090/tran/8018};
  arXiv:1610.07852v1.

\bibitem{CS25}
\bysame, \emph{Convex surfaces with prescribed induced metrics in anti-de
  {S}itter spacetimes}, Bull. Lond. Math. Soc. \textbf{57} (2025), no.~1,
  164--180, \nolinkurl{doi:10.1112/blms.13189}; arXiv:2405.01912v1.

\bibitem{CT19}
Q.~Chen and A.~Tamburelli, \emph{Constant mean curvature foliation of globally
  hyperbolic $(2+1)$-spacetimes with particles}, Geom. Dedicata \textbf{201}
  (2019), no.~1, 281--315, \nolinkurl{doi:10.1007/s10711-018-0393-7};
  arXiv:1705.03674v1.

\bibitem{CR22}
P.~Creutz and M.~Romney, \emph{Triangulating metric surfaces}, Proc. Lond.
  Math. Soc. (3) \textbf{125} (2022), no.~6, 1426--1451,
  doi:10.1112/plms.12486; arXiv:2102.06667.

\bibitem{Dia13}
B.~Diallo, \emph{Prescribing metrics on the boundary of convex cores of
  globally hyperbolic maximal compact {A}d{S} 3-manifolds}, 2013,
  arXiv:1303.7406v1; published as Appendix~A of Geom. Topol. 25 (2021),
  2827--2911.

\bibitem{DP07}
E.~B. Dryden and H.~Parlier, \emph{Collars and partitions of hyperbolic
  cone-surfaces}, Geom. Dedicata \textbf{127} (2007), no.~1, 139--149,
  \nolinkurl{doi:10.1007/s10711-007-9172-6}; arXiv:math/0405129v2 (theorem
  numbers refer to this version).

\bibitem{FM12}
B.~Farb and D.~Margalit, \emph{A primer on mapping class groups}, Princeton
  Mathematical Series, vol.~49, Princeton University Press, Princeton, NJ,
  2012.

\bibitem{Fil11}
F.~Fillastre, \emph{Fuchsian polyhedra in {L}orentzian space-forms}, Math. Ann.
  \textbf{350} (2011), no.~2, 417--453,
  \nolinkurl{doi:10.1007/s00208-010-0563-x}; arXiv:math/0702532v3.

\bibitem{Lab22}
H.~Labeni, \emph{Realizing metrics of curvature $\le -1$ on closed surfaces in
  {F}uchsian anti-de {S}itter manifolds}, J. Aust. Math. Soc. \textbf{112}
  (2022), no.~3, 312--334, \nolinkurl{doi:10.1017/S1446788720000506};
  arXiv:1912.03123v2.

\bibitem{Mes07}
G.~Mess, \emph{Lorentz spacetimes of constant curvature}, Geom. Dedicata
  \textbf{126} (2007), no.~1, 3--45, \nolinkurl{doi:10.1007/s10711-007-9155-7};
  arXiv:0706.1570.

\bibitem{Pro25}
R.~Prosanov, \emph{Polyhedral surfaces in anti-de {S}itter $(2+1)$-spacetimes},
  2025, arXiv:2510.09313v2.

\bibitem{PSS26}
R.~Prosanov, J.-M. Schlenker, and G.~A. Smith, \emph{On $(2,1)$-dimensional
  anti-de {S}itter spacetimes with convex boundary}, 2026, arXiv:2610.05506v2.

\bibitem{Roc70}
R.~T. Rockafellar, \emph{Convex analysis}, Princeton Mathematical Series,
  vol.~28, Princeton University Press, Princeton, NJ, 1970.

\bibitem{Tam18}
A.~Tamburelli, \emph{Prescribing metrics on the boundary of anti-de {S}itter
  3-manifolds}, Int. Math. Res. Not. IMRN \textbf{2018} (2018), no.~5,
  1281--1313, \nolinkurl{doi:10.1093/imrn/rnw278}; arXiv:1604.05186v3.

\bibitem{TomR}
T.~S. Tomar, \emph{The boundary of the convex core of anti-de {S}itter
  spacetimes with particles and of quasi-{F}uchsian manifolds}, 2026, Version
  3, Zenodo, \nolinkurl{doi:10.5281/zenodo.25573641}.

\bibitem{TomK}
\bysame, \emph{Compact convex anti-de {S}itter spacetimes are determined by the
  hyperbolic cone metrics on their boundary}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25677520}.

\bibitem{TomM}
\bysame, \emph{Prescribed metrics on convex {C}auchy surfaces in flat
  $(2+1)$-spacetimes with massive particles}, 2026, Version 1, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25535958}.

\bibitem{Tom26}
\bysame, \emph{Realization and global rigidity of {$\mathrm{CAT}(-1)$} {C}auchy
  surfaces in anti-de {S}itter $(2+1)$-spacetimes}, 2026, Zenodo,
  doi:10.5281/zenodo.25502648; aiXiv:2612.08231.

\bibitem{TomL}
\bysame, \emph{Rigidity of {F}uchsian convex surfaces in {M}inkowski and
  anti-de {S}itter 3-space for general metrics}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25533639}.

\bibitem{TomG}
\bysame, \emph{Simultaneous uniformization and rigidity of {$\mathrm{CAT}(0)$}
  {C}auchy surfaces in flat $(2+1)$-spacetimes}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25543880}.

\bibitem{Tou16}
J.~Toulisse, \emph{Maximal surfaces in anti-de {S}itter $3$-manifolds with
  particles}, Ann. Inst. Fourier (Grenoble) \textbf{66} (2016), no.~4,
  1409--1449, \nolinkurl{doi:10.5802/aif.3040}; arXiv:1312.2724v4.

\bibitem{Tro91}
M.~Troyanov, \emph{Prescribing curvature on compact surfaces with conical
  singularities}, Trans. Amer. Math. Soc. \textbf{324} (1991), no.~2, 793--821,
  \nolinkurl{doi:10.1090/S0002-9947-1991-1005085-9}.

\bibitem{Zaj79}
L.~Zaj\'i\v{c}ek, \emph{On the differentiation of convex functions in finite
  and infinite dimensional spaces}, Czechoslovak Math. J. \textbf{29} (1979),
  no.~3, 340--348.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}